\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[textwidth=156mm,textheight=239mm,top=25mm,footskip=12mm]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Focusing Davey--Stewartson II in the Schwartz class. Scattering, quantized blow-up and soliton resolution},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Mass thresholds, Fredholm determinants and singular profiles on the plane}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{lemma*}{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\tr}{tr}
\newcommand{\Sch}{\mathcal S}
\newcommand{\Det}{\mathfrak D}
\newcommand{\Num}{\mathfrak N}
\newcommand{\Treg}{T_{\mathrm{reg}}}
\newcommand{\Ctwo}{\mathbb C^2}
\newcommand{\Rtwo}{\mathbb R^2}
\newcommand{\Js}{\mathcal J}
\newcommand{\hp}{h_{\ast}}
\title{\bfseries Focusing Davey--Stewartson II\\
in the Schwartz class\\[6pt]
\large Scattering, quantized blow-up and soliton resolution}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
For the focusing Davey--Stewartson II equation on the plane, we prove two-sided
scattering for all Schwartz data of mass at most \(4\pi\), the mass of the
stationary lump. At each higher mass the data yielding two-sided scattering form
a relatively open dense subset of the complex Schwartz mass sphere. The incoming
and outgoing free states coincide. The proof of density exploits four independent
real conditions imposed by quaternionic symmetry on a three-parameter family of
Dirac operators. For arbitrary Schwartz data we characterize finite-time blow-up
by the first zero of a regularized Fredholm determinant at nonzero reciprocal
time. At the first singular slice, each spatial zero of order \(2m_a\) carries
mass \(4\pi m_a\). In profile coordinates we identify the regular part and extract
finitely many rational profiles along subsequences. At a simple zero, one lump
with explicit, slice-dependent parameters describes the concentration throughout
the approach. For every \(n\ge1\) and every mass above \(4\pi n\) we construct
global solutions with \(n\) incoming and \(n\) outgoing traveling lumps and other
solutions with \(n\) simultaneous finite-time blow-up points. Quadratic contact
yields a global solution whose lump shrinks at both ends of time, precluding
resolution into finitely many fixed-width traveling lumps and free radiation.
\end{abstract}

\clearpage
{\small\tableofcontents}
\clearpage
\section{Introduction}\label{sec:statement}

At every mass above that of the stationary lump, the focusing Davey--Stewartson
II equation admits Schwartz data for which the solution blows up in finite
time. On the same mass sphere an open dense set of complex Schwartz data
gives rise to scattering in both time directions. At or below the threshold
every Schwartz datum scatters. Our criterion distinguishes scattering from
concentration at finite or infinite time by testing the initial datum alone.

\paragraph{Relation to earlier work.}
Wu and Peng~\cite{WP} proved scattering below the first lump mass
and classified the exceptional solutions at equality. They also
characterized divergence of the spacetime norm for sequences in the
closed mass ball. We include the proofs and extend the compactness
criterion to sequences whose masses may approach the threshold from
above. At arbitrary mass we determine the maximal lifespan and prove
that two-sided scattering is open and dense in complex \(L^2\) and in
the Schwartz class, both in the full spaces and on each mass sphere.
For Schwartz data we compute the mass defect at the first singular
slice and construct solutions with prescribed numbers of lumps.

\subsection{Equation, normalization and data}
We consider the focusing Davey--Stewartson II equation on \(\mathbb R^2\),
\begin{equation}\label{eq:ds}
  i q_t+Dq+2R(|q|^2)q=0,\qquad q(0)=q_0 .
\end{equation}
We write \(X=(x,y)\), \(z=x+iy\), \(d(X)=x^2-y^2\) and \(L=\operatorname{diag}(1,-1)\).
Here \(D=\partial_x^2-\partial_y^2\) and \(R=D\Delta^{-1}\) is the
Fourier multiplier with real symbol \(d(\xi)/|\xi|^2\). Its value
at the origin is immaterial on \(L^2\). In the coupled formulation
\(\Delta\Phi=-2\partial_x^2|q|^2\), the spatial \(L^2\) solution for the mean
field satisfies \(-2(\Phi+|q|^2)q=2R(|q|^2)q\). This fixes the focusing sign.
We use the unitary Fourier transform and the free group
\[
 \widehat h(k)=\mathcal F h(k)=\frac{1}{2\pi}\int e^{-iX\cdot k}h(X)\,dX,
 \qquad M_t h(k)=e^{-itd(k)}h(k),\qquad S_t=\mathcal F^{-1}M_t\mathcal F .
\]
The mass \(N(h)=\|h\|_2^2\) is invariant under the scaling
\(q(t,X)\mapsto\lambda q(\lambda^2t,\lambda X)\). The stationary
lump \(Q(X)=2/(1+|X|^2)\) has mass \(M_*=4\pi\).

A solution on an interval \(J\) belongs to \(C(J;L^2(\mathbb R^2))\), has finite
\(L^4(K\times\mathbb R^2)\) norm for every compact interval \(K\subset J\), and
satisfies the Duhamel formula~\eqref{eq:duhamel}. We write \(J_{\max}(q_0)\)
for the maximal connected lifespan containing zero and \(Z_*(q_0)\) for the
spacetime \(L^4\) norm on that lifespan, allowing the value \(+\infty\).
We equip \(\Sch=\Sch(\Rtwo;\mathbb C)\) with the topology defined by the seminorms
\(\sup_X|X^\alpha\partial^\beta h(X)|\) and write \(\Sch_m=\{h\in\Sch:N(h)=m\}\).
The term \emph{supercritical mass} refers to the inequality \(m>4\pi\). The
scaling of the equation is mass critical. Scattering at an infinite endpoint
means strong \(L^2\) convergence of \(S_{-t}q(t)\). At a finite endpoint,
blow-up means failure of continuation in the above solution class.

\subsection{An initial-data test and generic scattering}
The spectral test involves the first-order operators
\(a=\partial_x+i\partial_y,\ b=\partial_x-i\partial_y\) and the plane waves
\(E_k(X)=e^{-iX\cdot k}\). A potential \(F\in L^2\) has a \emph{mode} if some
nonzero pair \((f,g)\in L^4\) satisfies \(af=Fg,\ bg=-\bar Ff\) in distributions.
We record all exceptional phase parameters in the set
\[
 \Sigma(h)=\{s\in\mathbb R:\ E_k M_s h\text{ has a mode for some }k\in\mathbb R^2\}.
\]
Here \(M_s\) multiplies the initial datum itself by \(e^{-is d(X)}\). Our first
theorem determines the lifespan from the exceptional parameters and factors the
flow through the spatial scattering transform \(T\) of Section~\ref{sec:transform}.

\begin{theorem}[Factorization of the flow]\label{thm:factor}
For every \(h\in L^2\), \(\Sigma(h)\) is compact. The maximal
lifespan \(J_{\max}(h)\) is the component containing zero of
\[
 \mathbb R\setminus\{-1/(4s):s\in\Sigma(h),\ s\ne0\}.
\]
At every nonzero time in that component the solution satisfies
\begin{equation}\label{eq:factor}
 q(t,X)=\frac{e^{i d(X)/(4t)}}{2|t|}
     T\big(e^{i d(\cdot)/(4t)}h\big)\big(LX/(2t)\big).
\end{equation}
At each infinite endpoint the solution scatters if and only if
\(0\notin\Sigma(h)\), in which case the free state is
\(\mathcal F^{-1}T(h)\). In particular
\[
 Z_*(h)<\infty\quad\Longleftrightarrow\quad\Sigma(h)=\varnothing .
\]
\end{theorem}

For instance, if \(\min\Sigma(h)<0\), the forward endpoint is \(-1/(4\min\Sigma(h))\).
Only the first obstruction in each direction matters. Inversion distinguishes
regularity at zero from regularity along the whole quadratic phase family.
We denote the two sets of data by
\[
 \mathcal U=\{h:0\notin\Sigma(h)\},\qquad
 \mathcal G=\{h:\Sigma(h)=\varnothing\}.
\]
\begin{theorem}[Regular data and scattering data]\label{thm:generic}
The set \(\mathcal G\) is open and dense in \(L^2\), and relatively
open and dense on every mass sphere. The set \(\mathcal U\) is
connected. The spatial transform \(T\)
is a real analytic, mass-preserving symplectomorphism of \(\mathcal U\)
onto itself and maps \(\mathcal G\) onto itself. For \(h\in\mathcal U\),
\[
 T(T(h))(X)=h(-X),\qquad
 \Sigma(T(h))=\{-1/(4s):s\in\Sigma(h)\}.
\]
The solution remains in \(\mathcal U\) throughout \(J_{\max}(h)\)
and \(T(q(t))=M_t T(h)\) there.
\end{theorem}
Small perturbations in mass may be large in weighted seminorms. The
density assertion in the next theorem holds in the full Schwartz topology.
\begin{theorem}[Scattering on Schwartz mass spheres]\label{thm:sphere}
The two-sided scattering data in \(\Sch\) are exactly
\(\Sch\cap\mathcal G\). This set is open dense in \(\Sch\), and
its trace on each \(\Sch_m\), \(m>0\), is relatively open dense.
It contains every \(\Sch_m\) with \(m\le4\pi\). For each such
scattering datum \(h\) the solution is Schwartz at every finite time.
With the same \(f=\mathcal F^{-1}T(h)\in\Sch\) at both ends,
\[
 \|q(t)-S_t f\|_2=O_h(|t|^{-1}),\qquad
 \|q(t)-S_t f\|_\infty=O_h(|t|^{-2}).
\]
\end{theorem}

Genericity here refers to the full complex space. Restricting to real or
symmetric data can change the conclusion. For a scattering solution the mass
in any disk of fixed radius tends to zero even if its center moves with time.
In particular, a generic solution has no persistent separated lumps.

\subsection{Zeros, concentrations and profiles}

For \(h\in\Sch\) the spectral test takes a scalar form. From the initial datum
we construct the nonnegative determinant \(\Det_s(k)=\Det[M_s h](k)\) and the
smooth complex numerator \(\Num_s(k)=\Num[M_s h](k)\) of Section~\ref{sec:det}.
The determinant vanishes exactly when \(E_k M_s h\) has a mode. Its zero set in
\((s,k)\) is compact. In forward time \(s=-1/(4t)\) increases from \(-\infty\)
to \(0\). In backward time it decreases from \(+\infty\) to \(0\). The map
from profile to physical coordinates is
\begin{equation}\label{eq:Dt}
 (D_t g)(X)=\frac{e^{i d(X)/(4t)}}{2|t|}\,g(LX/(2t)).
\end{equation}

\begin{theorem}[First zero and quantized mass]\label{thm:atoms}
Let \(h\in\Sch\) have arbitrary mass. In either direction the following
statements hold.
\begin{enumerate}
\item At every nonzero time before the first zero,
\(q(t)=D_t(\Num_s/\Det_s)\).
There is finite-time blow-up if and only if a first zero occurs
at \(s_*\ne0\) on the indicated path. The endpoint is
\(t_*=-1/(4s_*)\). A zero-free path up to and including \(0\)
gives scattering. A first zero at \(0\) gives global existence in
that direction without scattering.
\item At the first singular slice, the set \(A_*\) of spatial zeros
is finite. For each \(a_0\in A_*\) there are \(c_{a_0}>0\) and
an integer \(m_{a_0}\ge1\) such that
\[
 \Det_{s_*}(a_0+y)=c_{a_0}|y|^{2m_{a_0}}+O(|y|^{2m_{a_0}+1}).
\]
Write \(g=\Num_{s_*}/\Det_{s_*}\) almost everywhere. In the profile
coordinates \(k=LX/(2t)\),
\begin{equation}\label{eq:atomic-main}
 \begin{gathered}
 |D_t^{-1}q(t)|^2\,dk\ \rightharpoonup\
 |g|^2\,dk+4\pi\sum_{a_0\in A_*}m_{a_0}\delta_{a_0},\\
 \|g\|_2^2+4\pi\sum_{a_0\in A_*}m_{a_0}=N(h).
 \end{gathered}
\end{equation}
Convergence of the fields is strong in \(L^2\) off any fixed
neighborhoods of the zeros. At finite time the atoms are at
\(2t_* L a_0\), with regular part \(D_{t_*}g\).
At infinity the regular part is asymptotic to
\(S_t\mathcal F^{-1}g\).
\item Consider any sequence of regular slices approaching \(s_*\)
along the indicated path. Along a subsequence, \(D_t^{-1}q(t)\)
equals \(g\) plus separated translates and dilates of bounded rational
profiles, up to an error tending to zero strongly in \(L^2\).
The profile masses at \(a_0\) are positive integer multiples of
\(4\pi\) adding to \(4\pi m_{a_0}\). The distance to this family
tends to zero along the full approach. At each zero with \(m_{a_0}=1\),
one phased standard lump gives the asymptotic profile without passing
to a subsequence. Its center, width and phase depend on the slice
as in Section~\ref{sec:scale}. In physical coordinates \(D_t\) acts
on the entire sum. At infinity its quadratic phase may persist on
the scale of a higher-order profile.
\end{enumerate}
\end{theorem}

In particular, if \(4\pi<N(h)<8\pi\), every first singular slice has exactly
one zero, of spatial order two. Its atom has mass \(4\pi\), leaving mass
\(N(h)-4\pi\) in the regular part. The criterion concerns the maximal strong
solution. It prescribes no weak continuation past blow-up and gives no finite
algorithm for detecting exact zeros of arbitrary smooth functions.

\subsection{Traveling waves and the fixed-width question}

At a simple zero the motion and depth of the local minimum of the determinant determine
the center and width of the lump. At an infinite endpoint the physical width may
tend to a positive limit or shrink to zero. With \(Q_\rho(X)=2\rho/(\rho^2+|X|^2)\)
for \(\rho>0\), a traveling lump is a solution of the form
\[
 e^{i(\ell\cdot X-t d(\ell)+\gamma)}
 Q_\rho(X-2t L\ell-X_0)
\]
with all parameters fixed. The next theorem gives a sufficient condition
for resolution into traveling lumps and free radiation. It also gives a
global solution for which this resolution fails at both ends of time.
\begin{theorem}[Realization and failure of fixed-width resolution]\label{thm:realize}
For \(h\in\Sch\), suppose the first zeros are at \(s=0\), all spatially simple
(\(m_{a_0}=1\)), with positive definite Hessian in \((s,k)\).
At the corresponding infinite end one has
\begin{equation}\label{eq:outgoing}
 \begin{aligned}
 q(t,X)&=(S_t\mathcal F^{-1}g)(X)\\
 &\quad+\sum_{a_0\in A_*}e^{i(a_0\cdot X-t d(a_0)+\gamma_{a_0})}
 Q_{\rho_{a_0}}(X-2tLa_0-X_{a_0})+o_{L^2}(1)
 \end{aligned}
\end{equation}
with distinct velocities and positive fixed widths.
For every \(n\ge1\) and \(m>4\pi n\), there exist data in \(\Sch_m\)
giving \(n\) such lumps in each time direction on a global orbit.
Other data at the same mass have \(n\) simultaneous simple finite-time
blow-up points.

There also exist data of mass strictly between \(4\pi\) and \(8\pi\)
giving a global solution with one lump of width comparable to
\(|t|^{-1}\) at both ends. At neither end does this solution admit
an expansion into free \(L^2\) radiation and any finite sum of
fixed-width traveling lumps with a strong \(L^2\) error tending to zero.
\end{theorem}

\subsection{The sharp mass threshold in the full data space}
The algebraic decay of the lump excludes it from the Schwartz class.
Among data of finite mass the lump accounts, up to symmetries, for all
exceptions to two-sided scattering at the threshold.
\begin{theorem}[Scattering and rigidity]\label{thm:threshold}
For each \(0\le m<M_*\), all data with \(N(q_0)\le m\) give global
solutions with \(Z_*(q_0)\le C(m)<\infty\). For each such datum
there is a single \(f\in L^2(\mathbb R^2)\) such that
\[
 \lim_{t\to\pm\infty}\|q(t)-S_t f\|_2=0 .
\]
At mass \(M_*\) every solution is global with finite spacetime
norm and a single free state at both ends, except precisely
for the traveling lumps~\eqref{eq:traveler} on the whole line and the
time translates of their pseudoconformal images~\eqref{eq:inversion},
each taken on one of the two open half-lines separated by the pole.
A traveling lump scatters at neither end. Each half-line solution
scatters at its infinite end.
\end{theorem}

The family of traveling lumps is invariant under constant phase rotations,
translations, positive dilations and Galilean boosts. Together with time
translation, coordinate reflections, conjugation with time reversal and
pseudoconformal inversion, these symmetries generate all the exceptional
solutions from \(Q\). Their time slices form the family
\[
 \mathcal A=\bigl\{
 e^{i(\theta+v\cdot X+\gamma d(X))}
 \lambda Q\bigl(\lambda(X-X_0)\bigr)
 \,\bigm|\, \lambda>0,\quad \theta,\gamma\in\mathbb R,\quad
 v,X_0\in\mathbb R^2\bigr\}.
\]
When \(\gamma\ne0\), the spatial scattering problem for the initial slice is
regular, yet the solution has a pole at \(t=-1/(4\gamma)\). The same family of
slices governs the loss of uniform spacetime bounds as the mass approaches the threshold.

\begin{theorem}[Compactness of the initial data]\label{thm:compact}
Let \((q_{0j})\) be a sequence in \(L^2\). If
\mbox{\(\limsup_j N(q_{0j})\le M_*\)}, then
\[
 Z_*(q_{0j})\longrightarrow\infty
 \quad\Longleftrightarrow\quad
 \dist_2(q_{0j},\mathcal A)\longrightarrow0 .
\]
Here and below \(\dist_2\) denotes distance in \(L^2(\mathbb R^2)\).
More precisely, for each \(\delta>0\) there are \(\epsilon_\delta>0\)
and \(C_\delta<\infty\) such that
\[
 N(q_0)\le M_*+\epsilon_\delta,\qquad
 \dist_2(q_0,\mathcal A)\ge\delta
 \quad\Longrightarrow\quad Z_*(q_0)\le C_\delta .
\]
These solutions scatter to a common incoming and outgoing state
for each datum.
\end{theorem}

For instance, the data \(q_{0j}=(1-1/j)Q\) give global scattering solutions
whose spacetime norms tend to infinity. The bound in Theorem~\ref{thm:threshold}
must therefore depend on the mass gap.

Below \(M_*\) no potential has a mode. At \(M_*\) the potentials admitting
a mode are exactly the translates and dilates of \(Q\) up to constant phase.
Thus on the closed mass ball \(\Sigma(h)\) is empty off \(\mathcal A\) and
equals \(\{\gamma\}\) on the displayed slice of \(\mathcal A\). The slices
with nonzero quadratic phase give examples in \(\mathcal U\setminus\mathcal G\).

\subsection{A radial test}
The effect of symmetry is already apparent for radial data. For a nonzero
nonnegative radial \(W\in L^2\) we consider the compact operator \(C_W\)
on complex \(L^2\) given by
\[
 C_W f=\sqrt W\, G(\sqrt W f),\qquad
 Gf=\frac{1}{2\pi z}*f .
\]
We denote by \(\sigma_1\ge\sigma_2\ge\cdots\) the singular values of \(C_W\)
acting from odd to even functions under \(X\mapsto-X\), counted with complex
multiplicity. We write \(A_j=1/\sigma_j\), with \(1/0=\infty\).

\begin{theorem}[Radial data]\label{thm:radial}
We have \(0<A_1<A_2\). For initial datum \(A W\), \(A\ge0\),
the solution scatters on the whole line for \(A<A_1\). At \(A=A_1\)
it is global and scatters at neither end. For \(A_1<A<A_2\) it
blows up in finite time in both directions. The same blow-up
conclusion holds whenever \(A_j<A<A_{j+1}\) with \(j\) odd,
and persists under small \(L^2\) perturbations in the real subspace
\[
 \{h:h(-X)=h(X),\ h(y,x)=\overline{h(x,y)}\}.
\]
In particular, the two families below blow up in both directions.
\[
 A e^{-|X|^2}\quad(3\le A\le4),\qquad
 A Q\quad(n<A<n+1,\ n\equiv1,2\pmod 4,\ n\ge1).
\]
At each mass strictly greater than \(4\pi\), nonnegative radial
\(C_c^\infty\) data realize both finite-time blow-up in both
directions and global existence without scattering at either end.
\end{theorem}

At each finite endpoint in this theorem the spacetime norm of the maximal mild
solution diverges. The indicated Gaussian amplitudes lie strictly inside the
first blow-up interval. The test is inconclusive in gaps of even index.

\subsection{Context and organization}

The inverse scattering theory of first-order systems on the plane goes back to
Beals and Coifman~\cite{BC}. For DS-II, Sung~\cite{Sung,SungII,SungIII,SungDecay}
developed the inverse scattering method, and Arkadiev, Pogrebkov and
Polivanov~\cite{APP} derived inversion and soliton formulas. Brown~\cite{Brown}
obtained estimates for small data. In the defocusing case Perry~\cite{Perry}
proved global well-posedness in a weighted Sobolev space and derived long-time
asymptotics. Nachman, Regev and Tataru~\cite{NRT} proved a nonlinear Plancherel
theorem, established symplecticity of the spatial transform and obtained
global \(L^2\) well-posedness. The incoming and outgoing free states coincide
in their theory, so the temporal scattering operator is the identity. For the
focusing equation the spatial transform acts on \(\mathcal U\), while the two
free states exist and agree on \(\mathcal G\).

Gadyl'shin and Kiselev~\cite{GK} studied the instability of a lump under
perturbation, and Pelinovsky and Sulem~\cite{PS} analyzed the instability
of embedded Dirac eigenvalues. Brown and Perry~\cite{BP} used a renormalized
determinant to extend the perturbation analysis of Gadyl'shin and Kiselev and
prove instability of the one-soliton solution. The density question here requires
perturbations at kernels of arbitrary dimension. In Section~\ref{sec:avoid} we
prove transversality for each quaternionic line in such a kernel, even at fixed
mass when the datum is smooth and compactly supported. In Section~\ref{sec:det}
we extend the numerator smoothly across the exceptional set and compute the
mass defect from the orders of the determinant.

Lakshtanov and Vainberg~\cite[Theorem~2.2]{LV} constructed solutions for a
dense class of data in \(L^2\) subject to analyticity and decay assumptions.
Their meromorphic continuation in the initial amplitude allows a singular
set in spacetime. Theorems~\ref{thm:generic} and~\ref{thm:sphere} give
global existence and scattering in both time directions for the maximal mild
solution on an open dense set of data. Its intersection with each mass sphere
is relatively open and dense.

Ozawa~\cite{Ozawa} constructed the pseudoconformal blow-up solution. Its algebraic
tails account for the difference between the threshold results in \(L^2\) and
\(\Sch\). In Taimanov's rational DS-II example~\cite[Theorem~1]{Taimanov},
\(\|U\|_2^2\) equals \(2\pi\) at regular times and \(\pi\) at the singular
time. Huang~\cite{Huang} exhibited two simultaneous singular points and
obtained mass drops of \(n\pi\) for polynomial Moutard data. On each time
slice the change of normalization \(q=2U\) multiplies squared norms by four,
so these drops correspond to \(4\pi n\). These examples compare explicit
fields at regular and singular times. For every Schwartz datum that reaches
a first singular slice, Theorem~\ref{thm:atoms} identifies the weak limit of
the mass measures as the solution approaches that slice from the regular side.
Theorem~\ref{thm:realize} prescribes any finite number \(n\) of simultaneous
simple concentrations at each mass \(m>4\pi n\).

Klein and Saut~\cite{KleinSaut} studied blow-up numerically for several DS-II
systems. Numerical studies of the integrable focusing equation include those
of Klein, Muite and Roidot~\cite{KMR} and Klein and Stoilov~\cite{KS}. For
Gaussian data, Section~\ref{sec:radial} and Appendix~\ref{sec:gaussian} give
a sign test and rational bounds at explicit amplitudes. Our analysis uses
precisely the coefficients of~\eqref{eq:ds}.

In Sections~\ref{sec:estimates}--\ref{sec:inverses} we prove the sharp mass
bound for Dirac modes and use compactness near equality to obtain uniform inverse
bounds. Section~\ref{sec:avoid} shows how to avoid all exceptional parameters by
perturbing the datum at fixed mass. Sections~\ref{sec:transform}--\ref{sec:det}
construct the transform and derive both mass preservation and inversion from
the determinant. A positive mass defect obstructs analytic continuation in \(L^2\).
Combined with analytic dependence of the mild flow, this obstruction yields the
lifespan criterion. For Schwartz data the defect also determines the concentrating
masses. Sections~\ref{sec:profiles}--\ref{sec:scale} recover the profiles from
local Taylor expansions. In Sections~\ref{sec:reduction}--\ref{sec:global}
we construct both types of temporal contact and exclude unwanted zeros in
both time directions. We conclude with threshold compactness, the radial
criterion and three appendices.

\section{Cauchy operators and the stationary lump}\label{sec:estimates}

The Cauchy operators enter both the mode equation and the normalized
scattering problem. We have \(a=\partial_x+i\partial_y=2\bar\partial\) and
\(b=\partial_x-i\partial_y=2\partial\), so \(ab=\Delta,\ (a^2+b^2)/2=D\). We write
\(G,\bar G\) for convolution with \(1/(2\pi z),1/(2\pi\bar z)\), respectively.
The bar denotes conjugation of both input and output. Integration by parts
outside a disk of radius \(\epsilon\) gives a circle average on the boundary.
As \(\epsilon\downarrow0\) we obtain \(aG=b\bar G=1\). Both kernels are odd.

\subsection{Mapping estimates}

\paragraph{The maximal function.}
In dimensions \(j=1,2\) the centered maximal operator \(\mathcal M\) on absolute
values is of weak type \((1,1)\). Every compact subset of the level set at height
\(s\) has a finite cover by balls of average \(>s\). Successively selecting the
largest ball disjoint from those already chosen gives a disjoint family whose
triples cover the set. The level set thus has measure at most \(3^j\|h\|_1/s\).
Applying this bound to \(h\mathbf 1_{\{|h|>s/2\}}\) at height \(s/2\) and
integrating against \(p s^{p-1}\) gives strong type \((p,p)\) for \(1<p<\infty\).

\paragraph{Fractional integration.}
Convolution with \(|x|^{-j/2}\) maps \(L^{4/3}\) to \(L^4\). Inside radius
\(r\) a dyadic sum gives the bound \(C r^{j/2}\mathcal M h\), and outside H\"older's inequality gives \(C
r^{-j/4}\|h\|_{4/3}\). Balancing yields \(C(\mathcal M
h)^{1/3}\|h\|_{4/3}^{2/3}\). This proves the assertion and the corresponding bounds
for \(G,\bar G\). If \(P\in L^4\) and \(aP=H\in L^{4/3}\), then \(P=GH\). The
difference is entire and belongs to \(L^4\), hence vanishes by the mean value
property. Holomorphicity follows by local mollification and the disk mean estimates
for the mollified functions. The same argument applies with \(a,b\) interchanged.

\paragraph{The derivative of the Cauchy transform.}
We also need boundedness of \(bG\) on \(L^{4/3}\). On \(L^2\) the multiplier
is \(\bar\zeta/\zeta\), where \(\zeta=\xi_1+i\xi_2\), and the norm is one.
Indeed, the fundamental solution identity and homogeneity give \(G\) the
symbol \(1/(i\zeta)\), since no nonzero distribution supported at zero has
degree \(-1\) in dimension two. Away from zero the gradient of the kernel of
\(bG\) is bounded by \(C|X|^{-3}\).

For \(f\in L^1\cap L^2\) the maximal dyadic squares satisfying \(\int_I |f|>s|I|\)
are disjoint, with total area at most \(\|f\|_1/s\) and averages at most
\(4s\). Replacing \(f\) by its average on each square gives a function of
squared \(L^2\) norm at most \(4s\|f\|_1\), by Lebesgue differentiation off the
squares. The discarded terms \(f_I\) have mean zero and the sum of their \(L^1\)
norms is at most \(2\|f\|_1\). Outside the fivefold dilate of each square,
subtraction of the kernel at its center bounds the integral of \(|bG f_I|\)
by \(C\|f_I\|_1\), since \(\int_{|X|>\ell}\ell |X|^{-3}dX=2\pi\). The estimate
passes from finite sums to the full sum by \(L^2\) convergence and Fatou's
lemma along a subsequence. Chebyshev's inequality now gives weak type \((1,1)\).

For \(1<p<2\) we apply the weak estimate to \(f\mathbf 1_{\{|f|>s\}}\) and
the squared \(L^2\) estimate to \(f\mathbf 1_{\{|f|\le s\}}\), each at height
\(s\). Integration of the resulting bound at height \(2s\) against \(s^{p-1}ds\)
gives \(C_p\int |f|^p\) by Fubini. The claim follows by density. In particular,
both first derivatives of \(P=GH\) lie in \(L^{4/3}\).

\paragraph{Fourier estimate.}
By squaring and applying Plancherel and Young's convolution inequality we
obtain \(\|\mathcal F^{\pm1}h\|_4\le C\|h\|_{4/3}\) in our normalization.

\subsection{The two signs and the mass of the lump}

An explicit family of modes fixes the signs in the Dirac system and the
normalization of the mass. For an integer \(n\ge1\) we write \(s=z\bar z\) and \(H=1+s^n\). With \(q=2n\bar
z^{n-1}/H,\ f=1/H,\ g=-z^n/H\), direct differentiation gives
\[
 \begin{aligned}
 H^2 af&=-2n z^n\bar z^{n-1}=H^2 qg,\\
 H^2 bg&=-2n z^{n-1}H+2n z^{2n-1}\bar z^n=-H^2\bar q f .
 \end{aligned}
\]
The decay at infinity implies \(q\in L^2\) and \(f,g\in L^4\). Radial
integration with \(dX=\pi\,ds\) yields
\[
 N(q)=\pi\int_0^\infty\frac{4n^2s^{n-1}}{(1+s^n)^2}\,ds
      =\pi\left[\frac{4ns^n}{1+s^n}\right]_0^\infty=4\pi n .
\]
For \(n=1\), the potential is \(Q\) and
\[
 \Delta\log(1+s)=Q^2,\qquad D\log(1+s)=-\frac{4d(X)}{(1+s)^2},
 \qquad DQ=\frac{16d(X)}{(1+s)^3} .
\]
The middle expression equals \(R(Q^2)\), since both functions belong to \(L^2\)
and have the same Laplacian. Hence \(DQ+2R(Q^2)Q=0\), as required for stationarity
in~\eqref{eq:ds}. We use only the case \(n=1\) as a stationary solution.

\section{The sharp mass inequality for Dirac modes}\label{sec:dirac}

The stationary lump minimizes mass among potentials admitting a mode. The
sharp constant also occurs in the quaternionic Pl\"ucker inequality of
Ferus, Leschke, Pedit and Pinkall~\cite{FLPP} in genus zero with degree
\(-1\) and one quaternionic section. The potential in the \(\bar\partial\)
equation has length \(|q|/2\), and the spinor transition at infinity is \(1/w\).
The inequality then reads \(\int |q/2|^2\ge\pi\). We give a direct proof for
distributional solutions and classify the cases of equality.

We pass between the complex Dirac column and a quaternionic spinor by the
real isometry \(\Psi\) for the Euclidean norm,
\[
 A_q(f,g)=(af-qg,\ bg+\bar q f),\quad P=\Psi(f,g)=(f,\bar g)^t,\quad
 JP=(\bar P_2,-\bar P_1)^t .
\]
Thus \(\Psi A_q(f,g)=aP-qJP\), \(J^2=-I\) and \(P^\dagger JP=0\).
In \(P_1+P_2\mathbf j\), where \(\mathbf j^2=-1\) and
\(\mathbf j c=\bar c\mathbf j\) for complex \(c\), \(J\) is left multiplication
by \(-\mathbf j\). In particular \(a,b,G,\bar G\) and \(qJ\) commute with
right quaternionic multiplication.

\begin{proposition}[Sharp Dirac bound]\label{prop:dirac}
The following implication holds for distributional solutions on the plane.
\begin{equation}\label{eq:mass-bound}
 0\ne P\in L^4,\quad aP=qJP,\quad q\in L^2
 \quad\Longrightarrow\quad N(q)\ge4\pi .
\end{equation}
At equality the complete set of potentials is
\begin{equation}\label{eq:bare}
 \mathcal B=\{e^{i\theta}\lambda Q(\lambda(X-X_0)):\theta\in\mathbb R,\ \lambda>0,\ X_0\in\mathbb R^2\}.
\end{equation}
The normalized modes for \(Q\) are precisely~\eqref{eq:modes}, and the modes for
\(\mathcal B\) are obtained by phase, translation and dilation.
\end{proposition}

\subsection{The logarithmic inequality}

The proof rests on a differential inequality for the logarithm of the squared
length \(r=P^\dagger P\). For smooth solutions we have
\[
 br=P^\dagger bP,\qquad
 \Delta r=|bP|^2-r|q|^2.
\]
Indeed, \(P^\dagger aP=0\) and \(P^\dagger b(qJP)=-|q|^2 r\) by \(b(JP)=J(aP)\).
Regularizing the logarithm at the zeros of the spinor gives, for \(\epsilon>0\),
\begin{equation}\label{eq:log-reg}
 \Delta\log(r+\epsilon)+|q|^2
 =\frac{|bP|^2}{r+\epsilon}
 -\frac{|P^\dagger bP|^2}{(r+\epsilon)^2}
 +\frac{\epsilon |q|^2}{r+\epsilon}\ \ge 0 .
\end{equation}

To retain the sign for weak solutions, we regularize the coefficient and solve the
perturbed equation locally. On any sufficiently small disk \(B\) we approximate
\(q\) in \(L^2(B)\) by smooth \(q_j\) satisfying \(C\|q_j\|_{L^2(B)}<1/2\),
where \(C\) is the norm of \(G:L^{4/3}\to L^4\). On the plane we solve
\[
 P_j=P+G[\mathbf 1_B(q_j JP_j-qJP)].
\]
The contraction estimate over the reals gives
\[
 \|P_j-P\|_4\le 2C\|q_j-q\|_{L^2(B)}\|P\|_{L^4(B)}\longrightarrow0 .
\]
Both first derivatives converge in \(L^{4/3}\) by Section~\ref{sec:estimates}.
Inside the disk \(aP_j=q_j JP_j\) and \(P_j\) is smooth. Indeed, for a smooth
cutoff \(\chi\) supported in \(B\),
\[
 b(\chi P_j)=bG[(a\chi)P_j+\chi q_j JP_j].
\]
The bounded operator \(bG\) commutes with derivatives by mollification. Thus
local control of derivatives through order \(d\) in \(L^{4/3}\) gives control
through order \(d+1\) on smaller disks, using also the equation for \(a\).
Induction gives smoothness by Fourier inversion, since every derivative of
the localized function belongs to \(L^1\).

Along a subsequence \(q_j,P_j,\nabla P_j\) converge almost everywhere. For fixed
\(\epsilon>0\) the regularized logarithms converge locally in \(L^1\), since
\(r_j=|P_j|^2\to r\) in \(L^2\) and \(s\mapsto\log(s+\epsilon)\) is Lipschitz
on \(s\ge0\). Also \(|q_j|^2\to|q|^2\) in \(L^1(B)\). Against a nonnegative
test function, Fatou's lemma applies to the entire nonnegative right side
of~\eqref{eq:log-reg}. We thus obtain~\eqref{eq:log-reg} with the equality
replaced by \(\ge\) in distributions. Absolute continuity of the integral of
\(|q|^2\) allows such a disk about every point.

To pass to the unregularized logarithm, we add to \(\log(r+\epsilon)\) the
potential of the mass density on a large disk,
\[
 v(X)=(2\pi)^{-1}\int_{\mathrm{disk}}\log|X-Y|\ |q(Y)|^2\,dY.
\]
This potential is locally integrable and bounded above on the disk, with
\(\Delta v=|q|^2\) in the interior. The sum is subharmonic in distributions,
hence satisfies the ball submean inequality at Lebesgue points. Convolution
with a positive mollifier reduces the proof to the smooth case. There the
derivative of the circular mean at radius \(s\) equals the integral of the
Laplacian over the disk divided by \(2\pi
s\).

We let \(\epsilon\downarrow0\) along a sequence with \(\epsilon\le1\). Given a
compact set, we choose a larger disk and a ball inside it covering the set. The
center can be taken at a common Lebesgue point with \(r>0\) and \(v\) finite,
since we may first fix a bounded set of positive measure where \(r>0\). With
\(X_0\) denoting the center and \(B'\) the ball, the submean inequality gives
\[
 \frac{1}{|B'|}\int_{B'}\log(r+\epsilon)\,dX
 \ge\log r(X_0)+v(X_0)-\frac{1}{|B'|}\int_{B'}v\,dX .
\]
Since \(r+1\) bounds the positive parts of the logarithms, monotone convergence
gives \(r>0\) almost everywhere and \(\log r\in
L^1_{\mathrm{loc}}\), with local \(L^1\) convergence. Writing
\(\Pi_P=PP^\dagger/r\), we obtain by Fatou's lemma
\begin{equation}\label{eq:log}
 \Delta\log r+|q|^2\ \ge\ \frac{|(1-\Pi_P)bP|^2}{r}\ \ge 0 .
\end{equation}

\subsection{The chart at infinity}

To account for a possible defect at infinity, we pass to the chart \(z=1/w\)
with \(P_*(w)=P(1/w)/w\), \(q_*(w)=-q(1/w)/|w|^2\). Direct differentiation
gives \(a_wP_*=q_* JP_*\) off zero, and the change of variables preserves the
respective \(L^4,L^2\) norms. The derivative of a cutoff has \(L^{4/3}\) norm
\(O(\epsilon^{1/2})\) at radius \(\epsilon\), so the equation extends across
zero and~\eqref{eq:log} holds in this chart as well. The function
\[
 \Phi=\log\big((1+|z|^2)r\big)=\log\big((1+|w|^2)|P_*|^2\big)
\]
is locally integrable on the sphere. The distribution with chart expression
\[
 (\Delta\Phi)\,dX + (|q|^2-4/(1+|z|^2)^2)\,dX
\]
is globally nonnegative. Indeed, the Laplacian times area is conformally
invariant, also for distributions by duality, and the other two densities
transform as indicated. The Laplacian pairs to zero with the constant function
one, as follows by differentiating the sum of a smooth partition of unity.
The remaining integral is \(N(q)-4\pi\), proving~\eqref{eq:mass-bound}.

\subsection{Equality and the complete kernel}

At \(N(q)=4\pi\) the nonnegative distribution has total mass zero and hence vanishes.
It follows that \(bP=P\,br/r\) almost everywhere and \(\Delta\log r=-|q|^2\).
On each disk \(\log r+v\) is harmonic by mollification and the mean value
property. Thus \(r\) is essentially bounded away from zero on compact subdisks,
since \(v\) is bounded above. The same conclusion holds in the reciprocal chart.

This lower bound allows us to differentiate \(H=P/r\) weakly and obtain \(bH=0\).
Indeed, on each such subdisk we may modify \(P\mapsto P/|P|^2\) smoothly near
zero to have bounded derivative. The chain rule follows by mollification, and
the identity \(br=P^\dagger bP\) passes to the limit by H\"older. Thus \(H\) is antiholomorphic and \(\bar
w H(1/w)\) is antiholomorphic at zero. In particular \(H\) grows at most
linearly, so the Cauchy estimates make it affine in \(\bar z\). Differentiating
the inverse relation and projecting onto \(JH\) gives
\begin{equation}\label{eq:affine}
 H=U+V\bar z,\qquad P=H/|H|^2,\qquad
 q=\frac{2(JH)^\dagger V}{|H|^2}
   =\frac{2(U_2V_1-U_1V_2)}{|U+V\bar z|^2}.
\end{equation}
The numerator is nonzero by~\eqref{eq:mass-bound}. With \(c=|V|^2\) and
\(e=|U_2V_1-U_1V_2|\), the denominator becomes \(c|z-z_0|^2+e^2/c\) upon
completion of the square. This is precisely~\eqref{eq:bare} with \(\lambda=c/e\).

For \(q=Q\), comparison in~\eqref{eq:affine} gives \(U^\dagger V=0,\ |U|=|V|\),
and the phase of the numerator forces \(V=JU\). The unit modes are therefore precisely
\begin{equation}\label{eq:modes}
 P_A(z)=\pi^{-1/4}\frac{A+\bar z JA}{1+|z|^2},\qquad A\in\mathbb C^2,\quad |A|=1 .
\end{equation}
Conversely, direct substitution gives \(aP_A=QJP_A\) and
\(|P_A|^4=\pi^{-1}(1+|z|^2)^{-2}\). The integral of this fourth power is one.
For the potentials in~\eqref{eq:bare} the normalized modes are
\[
 e^{i\theta/2}\lambda^{1/2} P_A\bigl(\lambda(z-z_0)\bigr),\qquad |A|=1 .
\]
In the original variables \((f,g)\) the two complex coefficients are
\(A_1\) and \(\bar A_2\).

For compact approximation we take a real cutoff \(\chi\in C_c^\infty(\mathbb R^2)\)
equal to one on the unit disk and supported in the disk of radius two.
We set \(\chi_B(X)=\chi(X/B)\). Since \(J(\chi_B P_A)=\chi_B JP_A\) and
\(\|\nabla\chi_B\|_2=\|\nabla\chi\|_2\), H\"older's inequality gives
\[
 \|a(\chi_B P_A)-QJ(\chi_B P_A)\|_{4/3}
 \le \|\nabla\chi\|_2\,\|P_A\|_{L^4(|z|>B)}\longrightarrow0 .
\]
The norms \(\|\chi_B P_A\|_4\) tend to one, so the infimum of the residual over
normalized compactly supported smooth spinors is zero at equality. This completes
the proof of Proposition~\ref{prop:dirac}.\hfill\(\square\)

\section{Compactness and uniform inverse bounds}\label{sec:inverses}
Uniform inversion requires a version of the sharp bound for approximate
modes. We first find a scale and a center at which the rescaled spinors
have a nonzero weak limit. At the threshold the mass inequality then
forces strong convergence of the potentials.
\begin{proposition}[Compactness of approximate modes]\label{prop:extraction}
Suppose
\begin{equation}\label{eq:almost}
 \|P_j\|_4=1,\quad \limsup N(q_j)\le4\pi,\qquad
 \|aP_j-q_j JP_j\|_{4/3}\longrightarrow0 .
\end{equation}
After passing to a subsequence and applying common translations and dilations with
the \(L^2,L^4\) weights, we have \(q_j\to q\) strongly in \(L^2\) and \(P_j\to P\)
strongly in \(L^4\), where \(q\in\mathcal B\) and \(P\) is one of its normalized
modes. Also \(aP_j\to aP\) in \(L^{4/3}\).
\end{proposition}

\begin{proof}
Write \(H_j=aP_j\), bounded in \(L^{4/3}\), so \(P_j=GH_j\). For such \(H\) set
\[
 A(H)=\sup_{x_0\in\mathbb R^2,\,R>0} R^{1/2}
 \left|\int_{R<|x_0-Y|<2R}\frac{H(Y)}{2\pi(z_0-z_Y)}\,dY\right|
\]
where \(z_0,z_Y\) denote the complex coordinates of \(x_0,Y\). This is finite by
H\"older. In \(GH\) the portion inside radius \(R\) is bounded by \(C R\mathcal M
H\). The dyadic annuli outside sum to at most \(C R^{-1/2}A(H)\). Balancing and
integrating as in Section~\ref{sec:estimates} gives
\[
 \|GH\|_4\le C \|H\|_{4/3}^{1/3} A(H)^{2/3}.
\]
Hence for \(H_j\) we can choose centers \(x_j\) and radii \(R_j\) for which the
scaled annular integral has length bounded below by a positive constant. Pull back
\(q_j,P_j,H_j\) by \(X\mapsto x_j+R_j X\) with prefactors
\(R_j,R_j^{1/2},R_j^{3/2}\), respectively. This preserves~\eqref{eq:almost}. Take
weak subsequential limits \(q,P,H\) in the respective spaces. After the change of
variables the functional inside the supremum is the length of
\[
 -\int_{1<|Y|<2}\frac{H_j(Y)}{2\pi z_Y}\,dY
\]
on the new sequence. This signed vector integral is weakly continuous on
\(L^{4/3}\). Its length stays bounded below, so \(H\ne0\). Thus \(P=GH\ne0\) since
\(aGH=H\).

In addition \(P_j\to P\) in \(L^2_{\mathrm{loc}}\). For the convolution, a kernel
cutoff at distance below \(\delta\) costs \(O(\delta^{1/2})\) in \(L^{4/3}\) kernel
norm, hence in \(L^2\) output by Young. The tail at distance above \(B\) costs
\(O(B^{-1/2})\) uniformly pointwise by H\"older. In between, weak convergence gives
pointwise convergence with a uniform bound. This proves the assertion by taking
limits in this order. It allows passage to \(aP=qJP\) by weak-strong pairing.

By~\eqref{eq:mass-bound} and weak lower semicontinuity,
\[
 4\pi\le N(q)\le\liminf_j N(q_j)\le\limsup_j N(q_j)\le4\pi .
\]
Thus \(N(q_j)\to N(q)=4\pi\) and \(q_j\to q\) strongly in \(L^2\). Now \(q_j
JP_j\to qJP\) in \(L^{4/3}\), by approximating \(q\) by bounded compactly supported
functions and using local convergence. By~\eqref{eq:almost}, \(aP_j\to aP\) in
\(L^{4/3}\). Applying \(G\) proves strong convergence of the spinors.
\end{proof}

Conversely, convergence of normalized pairs to such a mode in the graph
topology, including \(aP_j\to aP\) in \(L^{4/3}\), implies~\eqref{eq:almost}
by H\"older's inequality.

\subsection{Uniform inversion and spectral shifts}

Set \(K_F P=G(FJP)\) and \(\mathcal E=\{E_v B:v\in\Rtwo,\ B\in\mathcal B\}\).
We have \(\|K_F\|_{4\to4}\le C\|F\|_2\). For every \(\delta>0\) there are
\(\epsilon_\delta,c_\delta>0\) such that
\begin{equation}\label{eq:gap}
 N(F)\le4\pi+\epsilon_\delta,\quad\dist_2(F,\mathcal B)\ge\delta
 \quad\Longrightarrow\quad
 \|(1-K_F)P\|_4\ge c_\delta\|P\|_4 .
\end{equation}
Otherwise take unit \(P_j\) with residual tending to zero and \(N(F_j)\le4\pi+1/j\)
at distance at least \(\delta\). Then \(W_j=K_{F_j}P_j\) has norm tending to one and
\(aW_j-F_j JW_j=F_j J(P_j-W_j)\to0\) in \(L^{4/3}\) by H\"older.
Proposition~\ref{prop:extraction} applied to \(W_j/\|W_j\|_4\) contradicts the
distance bound, invariant under translation and dilation. The proposition
itself gives a positive lower bound for the differential residual in
\(L^{4/3}\) on unit spinors, decreasing \(\epsilon_\delta\) if necessary.

For every \(q\in L^2\), the operator \(K_q\) is a norm limit of finite-rank
real operators. By approximation of \(q\) in \(L^2\) it suffices to treat
smooth compactly supported coefficients. Removing the kernel at distances
below \(\rho\) incurs an error \(O_q(\rho)\) by the local \(L^1\) norm of the
kernel and Young's inequality on \(L^4\). Outside a large disk, H\"older's
inequality gives the pointwise bound \(C_q/|X|\) on unit inputs, with
vanishing \(L^4\) tail. After smooth truncation, the remaining continuous
kernel on a compact product is uniformly approximable by step functions on
rectangles. Thus injectivity of \(1-K_q\) implies invertibility. Indeed, we
factor out \(1-D\) for a remainder \(D\) of norm less than one. The resulting
finite-rank perturbation of the identity need only be inverted on the range
of its finite-rank part. The identity \(K_qP=P\) is equivalent to the mode
equation by Section~\ref{sec:estimates}.

Allowing infinite values for missing inverses, put
\begin{equation}\label{eq:inverse-bound}
 B(h)=\sup_k\|(1-K_{E_k h})^{-1}\|_{4\to4},\qquad
 \mathfrak B(h)=\sup_s B(M_s h).
\end{equation}
Unitarity gives \(\inf_k\dist_2(E_k h,\mathcal B)=\dist_2(h,\mathcal E)\)
and \(\inf_s\dist_2(M_s h,\mathcal E)=\dist_2(h,\mathcal A)\).
Thus for \(N(h)\le4\pi+\epsilon_\delta\),~\eqref{eq:gap} bounds \(B(h)\) by
\(c_\delta^{-1}\) at distance at least \(\delta\) from \(\mathcal E\), and
\(\mathfrak B(h)\) by the same constant at that distance from \(\mathcal A\).
For \(N(h)\le m<4\pi\) take \(\delta=\sqrt{4\pi}-\sqrt m\) throughout.

In the original Dirac system, opposite modulations of the potential and the
second component produce a spectral shift in the second row,
\[
 A_{E_k q}(f,\bar E_k g)=
 (af-qg,\ \bar E_k[(b+i\bar\kappa)g+\bar q f]),\qquad \kappa=k_1+ik_2 .
\]
The shift ranges over the whole complex plane. More generally, substituting
\(E_v f,E_w g\) in the system with potential \(E_{v-w}q\) and dividing each
row by its plane wave replaces \(a,b\) by \(a-i(v_1+iv_2),b-i(w_1-iw_2)\).
When the shifts vary, the hypothesis~\eqref{eq:almost} applies to the modulated
potential and the gauged spinor. In the unshifted variables, for example, the
solution of \(aP-qJP=H\) is \((1-K_q)^{-1}GH\), so~\eqref{eq:inverse-bound}
gives a uniform \(L^{4/3}\)-to-\(L^4\) inverse bound in the stated regions.

\subsection{Regularity at large phase parameters}\label{sec:large}

For \(m=E_k M_s\) and \(f\in L^1\), \(\int mf\to0\) as \(|s|+|k|\to\infty\).
Indeed, for smooth compactly supported amplitudes the independent Gaussian
calculation~\eqref{eq:propagator} applied to \(\mathcal F^{-1} f\) gives
\(O_f(|s|^{-1})\) uniformly in \(k\). The approximation error is bounded by
the \(L^1\) error. For bounded \(s\), pass to a convergent subsequence in \(s\)
and apply the Riemann--Lebesgue lemma to the limiting amplitude.

Consequently for \(p=2,4\), multiplication by \(m\) tends weakly to zero on
\(L^p\), also on pairs. For compact operators \(A,B\) there, even real-linear,
\begin{equation}\label{eq:compact-product}
 \|A m B\|_{p\to p}\longrightarrow0
 \quad\text{uniformly for norm-compact families of both factors}.
\end{equation}
Indeed \(A m\) tends strongly to zero by compactness, uniformly on the compact
closure of the image of the unit ball under \(B\) by equicontinuity. Finite
operator-norm nets give the uniform assertion. Write \(\mathcal U_0\) for the
component of zero in \(\mathcal U\).

\begin{proposition}\label{prop:regular}
We have \(B(h)<\infty\) precisely for \(h\in\mathcal U\).
For fixed \(h\), \(\Sigma(h)=\{s:M_s h\notin\mathcal U\}\) is compact,
and \(\mathfrak B(h)<\infty\) if and only if \(h\in\mathcal G\).
For all sufficiently large \(|s|\), \(M_s h\in\mathcal U_0\) with
\(B(M_s h)\) uniformly bounded.
\end{proposition}

\begin{proof}
Since \(J\) is antilinear, \(K_{mh}=K_h\bar m\), where \(\bar m\) acts by
multiplication. Thus \(\|K_{mh}^2\|\le\|K_h\bar m K_h\|\to0\)
by~\eqref{eq:compact-product} as \(|s|+|k|\to\infty\).
For large parameters, \(1-rK_{mh}\) thus has a uniformly bounded
inverse for \(0\le r\le1\), by factoring \(1-r^2K_{mh}^2\).
For large \(|s|\) this puts the entire segment \(rM_s h\) in
\(\mathcal U\). On bounded parameter sets use norm continuity in
\((s,k)\). The noninvertible pairs form a compact set, exactly the
pairs admitting a mode. Its projection is \(\Sigma(h)\), and on
each compact set of regular pairs the inverses are uniformly bounded.
Together with the large-parameter bound this proves all assertions.
\end{proof}

\subsection{Separation from the modulated lumps}

The uniform inverse bounds and \(\|K_F\|\le C\|F\|_2\) give openness of
\(\mathcal U,\mathcal G\) by a Neumann series. On the closed sphere \(N=4\pi\),
\(\mathcal E,\mathcal A\) are their respective complements by
Proposition~\ref{prop:dirac}, hence closed in \(L^2\). The same reasoning
at \(k=0\) gives closedness of \(\mathcal B\). For any fixed \(h\in L^2\),
Proposition~\ref{prop:regular} gives a ball of fixed positive radius about
each \(M_t h\) for large \(|t|\) contained in \(\mathcal U\). In particular
\begin{equation}\label{eq:separation}
 \liminf_{|t|\to\infty}\dist_2(M_t h,\mathcal E)>0 .
\end{equation}
Two visits to \(\mathcal E\) would give the same strictly positive modulus
and a nonconstant quadratic phase equal to an affine phase almost everywhere,
impossible by continuity and differentiation. If there is no visit, continuity
on bounded intervals gives uniform separation on the entire line.

\section{Quaternionic transversality on a mass sphere}\label{sec:avoid}

We seek one perturbation that removes all exceptional parameters. Since
small \(L^2\) perturbations can have large Schwartz seminorms, we will vary
a compactly supported datum in finitely many fixed test directions. All
variation parameters, including those of a complex test, are real.

\subsection{Perturbing a kernel}

In complex coordinates the integral operator and its symmetry are
\begin{equation}\label{eq:block}
 \begin{gathered}
 \mathbf G=\operatorname{diag}(G,\bar G),\qquad
 V_F(f,g)^t=(Fg,-\bar F f)^t,\qquad
 \mathbf K_F=\mathbf G V_F,\\
 \Js(f,g)^t=(-\bar g,\bar f)^t,\qquad
 \Js^2=-1,\qquad \Js\mathbf K_F=\mathbf K_F\Js .
 \end{gathered}
\end{equation}
Thus \(\Psi\mathbf K_F=K_F\Psi\), while \(\Psi\Js\Psi^{-1}\) acts on \(P\)
by right multiplication by \(\mathbf j\). Complex scalar multiplication
on the original column becomes right multiplication by that scalar.
We use the integrated real Euclidean pairing and count quaternionic dimensions.

For \(F\in L^2\) with a mode, \(L_F=1-K_F\) on \(L^4\) has kernel
\(\mathcal K\) and cokernel of equal finite dimension \(d\ge1\)
by Section~\ref{sec:inverses}. Averaging projections onto the kernel
and range over the eight signed quaternionic units yields right-linear
splittings. Let \(\mathcal K'\) complement \(\mathcal K\) and \(\Pi\)
project onto \(\mathcal Z\) along the range. For \(H\) near \(F\) set
\[
 \begin{gathered}
 \Xi_H P=P+W,\qquad W\in\mathcal K',\qquad (1-\Pi)L_H(P+W)=0,\\
 S(H)P=\Pi L_H\Xi_H P\qquad(P\in\mathcal K).
 \end{gathered}
\]
The restriction of \((1-\Pi)L_H\) to \(\mathcal K'\) remains invertible
onto \(\operatorname{ran} L_F\). Hence \(\Xi_H,S(H)\) depend real analytically
on \(H\), and \(\Xi_H\) identifies \(\ker S(H)\) with \(\ker L_H\).
Since \(\Pi L_F=0\),
\[
 S(F)=0,\qquad S'(F)[v]P=-\Pi G(vJP).
\]

\begin{lemma*}[Surjectivity for a fixed kernel vector]
For every \(F\in L^2\) with a mode and every \(0\ne P\in\mathcal K\),
\begin{equation}\label{eq:onto}
 v\longmapsto S'(F)[v]P\quad\text{maps } L^2(\Rtwo;\mathbb C)
 \text{ onto }\mathcal Z\text{ over }\mathbb R .
\end{equation}
The restriction to \(C_c^\infty\) is also onto, in every kernel dimension.
\end{lemma*}
\begin{proof}
Otherwise a nonzero functional on \(\mathcal Z\) composed with \(\Pi\)
gives \(\eta_0\in L^{4/3}\) annihilating the range of \(L_F\) and all
\(G(vJP)\). Since \(G^*=-\bar G\) by oddness and \((FJ)^*=-FJ\), we have
\[
 R_0=\bar G\eta_0,\qquad bR_0=\eta_0=FJ R_0,\qquad
 \langle R_0,vJP\rangle=0\quad\text{for all }v .
\]
Both \(P\) and \(R_0\) are nonzero almost everywhere by Section~\ref{sec:dirac},
with reflection in \(y\) for \(R_0\). Testing against arbitrary complex
\(v\) gives \(R_0=cP\) for a complex scalar function \(c\) nonzero almost
everywhere. Indeed, the complex orthogonal complement of \(JP\) is the
line spanned by \(P\).

We differentiate the vanishing determinant \(P\wedge R_0\) with \(b\). The
product rule holds in \(L^1_{\rm loc}\) by mollification, since the columns
lie in \(L^4\) and their first derivatives in \(L^{4/3}\). Hence
\[
 0=(bP)\wedge R_0+P\wedge(FJ R_0),\qquad
 (1-\Pi_P)bP=(\bar c/c) FJP .
\]
This argument avoids differentiating \(c\). By~\eqref{eq:log} we now have
\(\Delta\log |P|^2\ge0\) on the plane. At a Lebesgue point the submean inequality
on a disk \(B\) centered there and Jensen's inequality give the upper bound
\(\tfrac12\log(\|P\|_4^4/|B|)\). As the radius tends to infinity this bound
tends to minus infinity, a contradiction. Density gives the last assertion
since the target is finite dimensional.
\end{proof}

\paragraph{Adjoint columns.}
For any nonzero range annihilator \(\eta_0=\Psi\eta\), the complex pairing
with \(\eta\) annihilates the complex range since its real part does.
With \(v=\mathbf G^\dagger\eta\) and \(Y=\Psi v\), oddness gives
\begin{equation}\label{eq:adjoint}
 \eta=V_F^\dagger v,\qquad b v_1=F v_2,\qquad a v_2=-\bar F v_1,
 \qquad Y=-\bar G\Psi\eta=-R_0 .
\end{equation}
In particular \(v\ne0\). For \(P=\Psi U\), expansion of the two rows gives
\begin{equation}\label{eq:wedge-pair}
 \operatorname{Re}\langle v,-V_h U\rangle_{\mathbb C}
 =\operatorname{Re}\int\overline{P\wedge Y}\,h
 =\langle R_0,hJP\rangle ,
\end{equation}
where the complex pairing conjugates its first argument.

\subsection{Exterior uniqueness and the mass constraint}

The mass constraint removes one real direction. To rule out an additional
annihilator we need a local uniqueness property for a smooth column \(V\) satisfying
\(|aV|\le C|V|\) on a disk. We write \(aV=HV\), with \(H=(aV)V^\dagger/|V|^2\)
off the zero set and zero on it. On a smaller disk \(B\) we solve
\[
 U=1+G(\mathbf 1_B H U)
\]
for a matrix \(U\), with \(1\) denoting the identity. The integral operator
has supremum norm at most \(C'\operatorname{rad}(B)\|H\|_\infty\), so we
may arrange that \(\|U-1\|_\infty<1/2\). Splitting the Cauchy integral at
its pole proves continuity, and its first derivatives lie locally in \(L^2\)
by the multiplier estimate in Section~\ref{sec:estimates}. The product and
inverse rules give \(a(U^{-1}V)=0\) on \(B\). Thus the common zeros of a
nontrivial column are isolated, and vanishing on a disk implies vanishing
throughout the connected domain. For \(b\) the same proof uses \(\bar G\).
The cutoff argument of Section~\ref{sec:dirac} gives smoothness of the
columns for smooth coefficients.

\begin{lemma}[Surjectivity at fixed mass]\label{lem:tangent}
If \(0\ne F\in C_c^\infty\) has a mode, the map in~\eqref{eq:onto}
is still onto when the variations are restricted to
\[
 v\in C_c^\infty,\qquad \operatorname{Re}\int \bar Fv=0 .
\]
\end{lemma}
\begin{proof}
A new annihilator would give a nonzero adjoint column \(R_0\)
as above with
\begin{equation}\label{eq:mass-row}
 P\wedge R_0=c F,\qquad c\in\mathbb R\setminus\{0\}.
\end{equation}
Indeed, by~\eqref{eq:wedge-pair} the density of
\(\langle R_0,vJP\rangle\) is \(-P\wedge R_0\). It must be a multiple
of the excluded row, nonzero by~\eqref{eq:onto}. Exterior to the support, \(P\) is
holomorphic and \(R_0\) antiholomorphic. Their lines agree on a
disk where neither vanishes. A component ratio there is both
holomorphic and antiholomorphic, hence constant.

Choose a constant complex linear row \(\lambda\ne0\) annihilating
that line. On each bounded set, expand the wedge in coordinates
with first row \(\lambda\). By~\eqref{eq:mass-row},
\[
 |F|\le C\big(|\lambda P|+|\lambda R_0|\big).
\]
The column \(V=(\lambda P,\overline{\lambda R_0})^t\) therefore
satisfies \(|aV|\le C'|V|\) locally and vanishes on the disk.
The preceding uniqueness argument makes it identically zero.
This forces \(F=0\), a contradiction.
\end{proof}

\subsection{Avoidance under finitely many constraints}\label{sec:incidence}

Let \(h\in C_c^\infty\), with phase \(m_\alpha=E_k M_s\) for
\(\alpha=(s,k)\), or \(m_\alpha=E_k\) for \(\alpha=k\). Write \(p=3,2\),
respectively. We may set aside open neighborhoods in parameter space where
the desired zeros and the exclusion of all others are separately secured
for small constrained perturbations.

\begin{lemma*}[Constrained avoidance]
Let \(\Phi\) have finitely many real components defined near \(h\) on test
functions, smooth on finite-dimensional affine families, with \(d\Phi_h\) onto.
At each remaining exceptional parameter \(\alpha_0\) assume that for every
nonzero kernel vector \(P\) at \(F=m_{\alpha_0}h\) the map
\(w\mapsto S'(F)[m_{\alpha_0}w]P\) is onto on \(\ker d\Phi_h\).
Then arbitrarily small Schwartz perturbations within \(C_c^\infty\)
preserve \(\Phi(h)\) and remove all remaining exceptional parameters.
\end{lemma*}
\begin{proof}
All possible exceptional parameters for nearby data lie in one compact set
by Proposition~\ref{prop:regular} and a Neumann series. Near \(\alpha_0\)
the mode equation for an input \(g\) close to \(h\) reduces to
\begin{equation}\label{eq:incidence}
 S(m_\alpha g)P=0,\qquad [P]\in\mathbb H\mathbb P^{d-1},
\end{equation}
where \(d\) is the kernel dimension at \(F\). In each chart normalize
one nonzero coordinate to one. Finitely many tangent directions span the
target at each line, hence on a neighborhood by continuity. Compactness
of the space of lines gives a finite choice for all lines and a neighborhood
of \(\alpha_0\). Cover the remaining compact exceptional set of \(h\) in
this way. Let \(V\) be the real span of the finitely many directions
selected. Off the cover and the protected neighborhoods, invertibility
persists by compactness. If no exceptional parameters remain, take \(g=h\).

Choose a right inverse \(D_0\) of \(d\Phi_h\) with test function values.
For small \(w\in V\), the implicit function theorem gives
\(g(w)=h+w+D_0 c(w)\) with \(\Phi(g(w))=\Phi(h)\) and \(c(0)=c'(0)=0\).
Hence the derivative in \(w\) of~\eqref{eq:incidence} stays onto after
shrinking the ball, using a finite cover with closures inside the rank
neighborhoods. All maps are smooth here since the inputs have fixed compact
support on the finite family. Each incidence manifold has real dimension
\[
 \dim V+p+4(d-1)-4d=\dim V+p-4<\dim V .
\]
Its projection is null in \(V\) by a countable cover by compact coordinate
pieces with Lipschitz projection. Choosing \(w\to0\) outside these projections
gives convergence in every Schwartz seminorm.
\end{proof}

\paragraph{Density on each mass sphere.}
For \(N(f)=m>0\) approximate \(f\) in \(L^2\) by \(\phi_j\in C_c^\infty\)
by truncation and mollification. For \(f\in\Sch\) take
\(\phi_j=\chi(\cdot/j)f\), converging in every seminorm by rapid decay.
Then \(h_j=\sqrt m\,\phi_j/\|\phi_j\|_2\) has the same limit and exact mass
for large \(j\). At \(h=h_j\), \(dN_h\) is onto and multiplication by
\(m_\alpha\) carries its kernel onto the mass tangent at \(m_\alpha h\).
Lemma~\ref{lem:tangent} supplies the hypothesis for \(p=3\). One may use
\(g(w)=\sqrt m\,(h+w)/\|h+w\|_2\) directly, since its derivative on the
tangent is the identity. Thus \(\mathcal G\) is relatively open dense in
both topologies on each sphere, including the singleton at zero, and hence
open dense in both spaces. Finally \(\mathcal G\subset\mathcal U_0\) by
following \(M_s h\) to large \(s\) in Proposition~\ref{prop:regular}.
Relative closedness of this component in \(\mathcal U\) gives
\(\mathcal U=\mathcal U_0\).

\section{Construction of the scattering transform}\label{sec:transform}

\subsection{The normalized system}

We adapt the maximal function argument of Nachman, Regev and Tataru~\cite{NRT}.
The free Cauchy fields are independent of the sign. The focusing problem
also requires the bound \(B(q)\) of~\eqref{eq:inverse-bound}.

At a regular frequency \(k\) of a Schwartz input \(q\), put \(F=E_k q\).
For the normalized column \((u,\bar w)^t\) in~\eqref{eq:block}, the system is
\begin{equation}\label{eq:system}
 u=1+G(F\bar w),\qquad w=-G(F\bar u).
\end{equation}
The pair \((u-1,w)\) is uniquely determined in \(L^4_X\) by \(1-K_F\) with
right side \((0,-GF)\). To work on all of \(\mathcal U\subset L^2\) we
must control this free term even when \(F\notin L^{4/3}\). We use
\[
 H_q(k)=\big(\mathcal M(|\widehat q|^{4/3})(k)\big)^{3/4}.
\]
For almost every \(k\) we have
\begin{equation}\label{eq:free-fields}
 \|G(E_k q)\|_{4,X}^2+\|\bar G(E_k q)\|_{4,X}^2
 \le C\|q\|_2 H_q(k).
\end{equation}
For Schwartz \(q\) the symbol of \(G\) gives \(\widehat{G(E_k
q)}(\xi)=\widehat q(k+\xi)/(i\zeta)\), with \(\bar\zeta\) in place of \(\zeta\)
for \(\bar G\). The Fourier estimate of Section~\ref{sec:estimates} bounds
the \(4/3\) power of either norm by
\[
 C\int \frac{|\widehat q(k+\xi)|^{4/3}}{|\xi|^{4/3}}\,d\xi
 \le C\left(R^{2/3}H_q(k)^{4/3}
       +R^{-2/3}\|q\|_2^{4/3}\right).
\]
Inside the disk we sum over dyadic annuli, and outside we apply H\"older's inequality
with exponents \(3/2,3\). Taking \(R=\|q\|_2/H_q(k)\) and raising the bound to
the power \(3/2\) gives~\eqref{eq:free-fields}, with the zero cases obtained by
limits. The strong maximal estimate at \(3/2\) gives \(\|H_q\|_2\le C\|q\|_2\).
Thus both free fields define bounded linear maps \(L^2\to L^4_{k,X}\), first
on Schwartz functions and then by density. The same estimate on differences
identifies the limits with the Fourier formulas for almost every \(k\).

For \(q\in\mathcal U\), since \(k\mapsto E_k q\) is continuous in \(L^2\), the inverses
in~\eqref{eq:inverse-bound} form a measurable family and act boundedly on
\(L^4_{k,X}\). In particular,
\[
 \|(u-1,w)(\cdot,k)\|_{4,X}\le B(q)\|GF\|_{4,X}.
\]

\subsection{The transform and its analytic dependence}

At each regular frequency of a Schwartz input we use the local notation
\[
 T(q)(k)=\frac{1}{2\pi}\int F\bar u\,dX .
\]
On \(\mathcal U\) we define the \(L^2\) transform by separating the Fourier term,
\begin{equation}\label{eq:transform}
 T(q)(k)=\widehat q(k)-\frac{1}{2\pi}\int (\bar G F)\,\bar F\,w\,dX .
\end{equation}
For Schwartz data the two formulas agree by transposition of the odd kernel in \(\bar u-1=\bar
G(\bar F w)\). The convolution estimate for the absolute kernel in
Section~\ref{sec:estimates} ensures absolute convergence of the double integral.
H\"older's inequality bounds the correction in~\eqref{eq:transform} by
\[
 \frac{1}{2\pi}\|\bar G F\|_{4,X}\,\|q\|_2\, B(q)\|GF\|_{4,X} .
\]
Combining~\eqref{eq:free-fields} with the maximal estimates gives
\begin{equation}\label{eq:bounds}
 \begin{aligned}
 |T(q)-\widehat q|(k)&\le C B(q)\|q\|_2^2 H_q(k),\\
 \|T(q)\|_p&\le(1+C_p B(q)\|q\|_2^2)\|\widehat q\|_p,\qquad p=2,4.
 \end{aligned}
\end{equation}
For \(p=4\) we assume the right side is finite. The two estimates use strong
maximal bounds at \(3/2\) and \(3\), respectively.

Both \(q\mapsto(u-1,w)\) with values in \(L^4_{k,X}\) and \(T:\mathcal U\to L^2\)
are real analytic. Indeed, the inverse on \(L^4_{k,X}\) admits a norm-convergent
Neumann series about each input in \(\mathcal U\), since \(K_{E_k
h}\) has norm at most \(C\|h\|_2\) uniformly in the spectral parameter. The
multilinear operations in~\eqref{eq:transform} are bounded by the estimate
\[
 \left\|\int A(X,k)\overline{E_k h(X)}\,B(X,k)\,dX\right\|_{2,k}
 \le \|A\|_{4,k,X}\|B\|_{4,k,X}\|h\|_2.
\]
Upper bounds on \(B(q)\) and \(\|q\|_2\) yield a uniform radius of convergence and
a uniform Lipschitz constant on a smaller ball. Indeed, for \(C B(q)\|h\|_2\le1/2\)
these bounds follow by summing the series or using the resolvent identity.

\subsection{Covariance and Schwartz regularity}

Write \(\mathcal P h(X)=h(-X)\). The symmetries of~\eqref{eq:system} give
\begin{equation}\label{eq:covariance}
 \begin{split}
 T(e^{i\theta}q)&=e^{i\theta}T(q),\qquad T(\mathcal P q)=\mathcal P T(q),\\
 T(q(\cdot-y))(k)&=e^{-iy\cdot k}T(q)(k),\qquad
 T(e^{iv\cdot X}q)(k)=T(q)(k-v).
 \end{split}
\end{equation}
The homogeneous system preserves regularity under these operations, using
\(P\mapsto e^{i\theta/2}P\) for phase and oddness of \(G\) for reflection.
In~\eqref{eq:system} a phase multiplies only \(w\). Reflecting both \(X,k\)
negates \(w\), while translation by \(y\) translates both fields and
multiplies \(w\) by \(e^{-iy\cdot k}\). Modulation replaces \(k\) by \(k-v\).
This proves~\eqref{eq:covariance} on Schwartz inputs and then by density.

The exchange of translations and modulations shows that \(T\) maps Schwartz data
in \(\mathcal U\) to Schwartz functions and preserves smoothness of Schwartz
paths there. Indeed, the translated and modulated input is jointly \(C^\infty\)
into \(L^2\) in the parameters and the path variable. By~\eqref{eq:covariance}
the same holds for the output, with the parameters interchanged up to
signs and a scalar phase. Differentiation at zero in distributions gives
\(\|k^\mu\partial_k^\nu T(q)\|_2<\infty\) for all orders, with continuity
and differentiability along the path in these norms. Fourier inversion and
Cauchy--Schwarz with the weight \((1+|\xi|^2)^{-1}\) in \(L^2\) show that
these norms control the Schwartz seminorms.

\section{Spectral derivatives and the evolution identity}\label{sec:identities}
\subsection{Local identities and the exchanged system}\label{sec:dual}

For \(q\in\Sch\), the identities below at a regular frequency use only
the local inverse, available on a neighborhood by norm continuity.
The bounds on spectral derivatives are uniform wherever the inverse norm is bounded, in particular
on the whole plane for \(q\in\mathcal U\) (at high frequency, spatial derivatives are taken on \(u\) and \(\bar E_k w\) as below). Write \(T=T(q)(k)\),
\(a_k=\partial_{k_1}+i\partial_{k_2}\) and \(b_k=\partial_{k_1}-i\partial_{k_2}\).

Since each \(k\)-derivative of \(F\) is a polynomial times \(E_k q\),
differentiation of~\eqref{eq:system} in \(L^4_X\) bounds the derivatives
of \(u-1,w\) inductively by the inverse bound and \(G:L^{4/3}\to L^4\).
They are all \(O((1+|X|)^{-1})\) there. Indeed, for rapidly decreasing \(p\),
\[
 \sup_X(1+|X|)\big|G[p(1+h)](X)\big|\le C_p(1+\|h\|_4).
\]
Near the pole this follows from \(|X|^{-1}\mathbf 1_{\{|X|\le1\}}\in L^{4/3}\).
Away from the pole we use the \(L^1\) norm of the source, splitting at
\(|Y|=|X|/2\) and exploiting rapid decay on the outer region. These bounds
also justify pointwise differentiation in \(k\).

For fixed \(k\), all \(X\)-derivatives of \(u-1,w\) belong to \(L^4\) and
are bounded. Indeed, we differentiate translates of~\eqref{eq:system} with
respect to the translation parameter, on which the coefficient depends
smoothly in \(L^{4/3}\cap L^2\). The same pointwise estimate then applies.
Thus \(F\bar u,F\bar w\) are Schwartz in \(X\). For Schwartz \(p\) we have
\begin{equation}\label{eq:expansion}
 Gp=\frac{1}{2\pi z}\int p+O(|z|^{-2})\qquad (|z|\to\infty).
\end{equation}
This follows by subtracting \(1/z\) from the kernel on \(|Y|\le |X|/2\) and
estimating the complement as above. All spatial derivatives of positive order
have zero leading coefficient, since the corresponding derivatives of \(p\)
integrate to zero. For variations of the input in a Schwartz direction the same
argument gives~\eqref{eq:expansion} with the leading integral differentiated.
Thus the local coefficient is continuous and on \(\Sch\cap\mathcal U\)
agrees everywhere with the Schwartz representative from~\eqref{eq:covariance}.

For direct modes and adjoint columns~\eqref{eq:adjoint}, iteration of the
cutoff estimates of Section~\ref{sec:dirac} on unit disks gives uniform
derivative bounds from their \(L^4\) norms and the Schwartz coefficient.
Their sources are Schwartz, so further expansion of the same kernel on
the inner disk gives asymptotic series to all orders in \(1/z\) or
\(1/\bar z\), with derivatives obtained by transfer to the source.
A nonzero column has a first nonzero term. Indeed, in \(w_0=1/z\)
the coefficient for \(Y(1/w_0)\) in \(b_{w_0}Y\) is
\(-w_0^{-2}F(1/w_0)\) multiplying \(JY\), smooth and flat at zero.
For \(P\) the \(a_{w_0}\) equation uses \(-\bar w_0^{-2}F(1/w_0)\).
Boundedness and a cutoff with derivative of \(L^1\) norm \(O(\epsilon)\)
extend both equations across zero. The local invertible factorization of
Section~\ref{sec:avoid} reduces infinite order vanishing to that of a
holomorphic or antiholomorphic column, forcing the original column to vanish.

\paragraph{Differentiation in the spectral variable.}
The identities \(a_k E_k=-iz E_k,\ b_k E_k=-i\bar z E_k\) and \(G(zp)=zGp-(2\pi)^{-1}\int
p\) suggest pairing the derivatives \(j=b_k u,\ l=(a_k+iz)w\). Differentiating the system gives
\[
 j=G(F\bar l),\qquad l=-iT-G(F\bar j).
\]
Here \(j\in L^4_X\) by differentiation, and the second equation gives \(l+iT\in
L^4_X\). With \(c=-iT\) the solution is \((-\bar c w,cu)\). Indeed,
\(G(F\overline{cu})=-\bar c w\) and \(c-G(F\overline{-\bar c w})=c+c(u-1)\),
and uniqueness for the homogeneous system identifies the two pairs. Hence
\begin{equation}\label{eq:dual-derivatives}
 b_k u=-i\bar T w,\qquad (a_k+iz)w=-iT u .
\end{equation}
In terms of \(U=\bar u,\ W=\bar E_k w\), these equations become
\begin{equation}\label{eq:dual}
 a_k U=i\bar E_k T\bar W,\qquad a_k W=-i\bar E_k T\bar U .
\end{equation}

\paragraph{Normalization at large frequencies.}
To normalize the dual problem, we establish the following expansions for large \(|k|\),
\begin{equation}\label{eq:high-frequency}
 w=\frac{E_k q}{i\kappa}+O(|k|^{-2}),\qquad
 u=1+\frac{i}{\bar\kappa}G(|q|^2)+O(|k|^{-2}),
\end{equation}
with remainders in both \(L^4_X\) and \(L^\infty_X\). For fixed Schwartz \(p\) we have
\[
 G(E_k p)=-\frac{E_k p}{i\kappa}+\frac{G(E_k ap)}{i\kappa}.
\]
Two applications give an \(O(|k|^{-2})\) remainder after the leading term
by the bounds for \(G\) on rapidly decreasing inputs. The leading terms
in~\eqref{eq:high-frequency} satisfy the first equation of~\eqref{eq:system}
exactly. The error in the second equation is \(O(|k|^{-2})\) by the same
identity applied also to the Schwartz function \(p=q\overline{G(|q|^2)}\). The
bounded inverse controls the difference in \(L^4_X\). The weighted pointwise
estimate applied to the difference equations then gives the \(L^\infty_X\) bound.

These bounds persist for \(u,\bar E_k w\) after any fixed number of
\(X\)-derivatives and uniformly on compact Schwartz families for large
\(|k|\). Indeed, the inverse bound is uniform there by Proposition~\ref{prop:regular}
and a finite cover by Neumann neighborhoods. For \(q(\cdot+Y)\) the fields
are \(u(X+Y,k),e^{ik\cdot Y}w(X+Y,k)\) by~\eqref{eq:system}.
Differentiating the error equations in \(Y\) acts on translated Schwartz
factors and on the inverse through the resolvent identity, preserving both
remainder bounds by induction. This differentiates \(w\) with its plane wave
removed. Integrating by parts in \((2\pi)^{-1}\int E_k q\bar u\) now gives
uniform rapid decay of the local transform on these tails, independently
of any exceptional frequencies in a bounded region.

For \(q\in\Sch\cap\mathcal U\) and fixed \(X\),~\eqref{eq:high-frequency}
gives \(U-1,W\in L^4_k\). The right sides of~\eqref{eq:dual} lie in
\(L^{4/3}_k\) since \(T(q)\) is Schwartz. Applying the Cauchy inverse of
Section~\ref{sec:estimates} yields~\eqref{eq:system} in \(k\) for
\(p=iT(q)\) at output point \(-X\). This gives a normalized solution.
We defer uniqueness until we have computed the mass defect.

\subsection{The time generator}\label{sec:generator}

The transform intertwines the vector field of~\eqref{eq:ds} with the generator
of the free spectral evolution. Writing \(\mathcal V(q)=iDq+2iR(|q|^2)q\), we
prove for \(q\in\Sch\cap\mathcal U\) that
\begin{equation}\label{eq:generator}
 T'(q)[\mathcal V(q)]=-i d(k) T(q).
\end{equation}
The derivative is real-linear. We compute it by varying the normalized spatial
solution. For this calculation we use the notation
\[
 \begin{gathered}
 h=E_k\bar w,\qquad c=-\bar q,\qquad B=b+i\bar\kappa,\qquad
 \alpha=i/2,\quad\beta=-i/2,\\
 V=iG b|q|^2,\qquad W=-i\bar G a|q|^2 .
 \end{gathered}
\]
Here \(B\) denotes a differential operator. The spatial equations and the
identities for the mean field become
\[
 \begin{gathered}
 au=q h,\qquad Bh=c u,\qquad V-W=2iR(|q|^2),\\
 aV=-2\alpha b(qc),\qquad bW=-2\beta a(qc) .
 \end{gathered}
\]
The formula for \(V-W\) follows from the multipliers \(\bar\zeta/\zeta,\zeta/\bar\zeta\).
In particular \(\mathcal V(q)\) is Schwartz, since \(V,W\) and all their derivatives
are bounded for Schwartz input. Our candidates for the variations of the two components are
\begin{equation}\label{eq:variations}
 \begin{split}
 m_1&=\alpha(B^2+\bar\kappa^2)u+Vu+
            \beta\,[q\,a h-(a q)h],\\
 m_2&=\beta a^2 h+(W+\alpha\bar\kappa^2)h+
            \alpha\,[c\,Bu-(bc)u] .
 \end{split}
\end{equation}
The product rule \(B(ph)=(bp)h+pBh\) and commutation with \(a\) give
\[
 \begin{split}
 a m_1-q m_2
   &= [\alpha b^2q-\beta a^2q+(V-W)q]h
       +[aV+2\alpha b(qc)]u,\\
 B m_2-c m_1
   &= [\beta a^2c-\alpha b^2c+(W-V)c]u
       +[bW+2\beta a(qc)]h .
 \end{split}
\]
For instance, cancellation of the cross terms follows from
\[
 \begin{aligned}
 B^2(qh)&=(b^2q)h+2(bq)cu+q[(bc)u+cBu],\\
 a^2(cu)&=(a^2c)u+2(ac)qh+c[(aq)h+qah],\\
 a(q\,a h-(a q)h)&=q a^2 h-(a^2q)h .
 \end{aligned}
\]
The identities for \(aV\) and \(bW\) cancel the final bracket in each row, leaving
\[
 a m_1-q m_2=\mathcal V(q)h,\qquad
 B m_2-c m_1=-\overline{\mathcal V(q)}u .
\]

These are precisely the spatial equations differentiated in the direction
\(\mathcal V(q)\). The variations \(m_1,m_2\) belong to \(L^4_X\) by~\eqref{eq:expansion},
since \(B^2+\bar\kappa^2\) annihilates constants and \(V,W=O(|X|^{-2})\) for
fixed Schwartz input. Uniqueness holds in this class. Indeed, a homogeneous
difference \((p,r)\) yields the homogeneous system for \((p,E_k\bar r)\) with
potential \(F\), so~\eqref{eq:inverse-bound} forces the difference to vanish.
This identifies~\eqref{eq:variations} with the variation of \((u,h)\).

We recover the variation of the scattering coefficient at spatial infinity.
Since \(\bar E_k h=\bar w=-\overline{T(q)(k)}/\bar z+O(|z|^{-2})\), only
\(\beta(a-i\kappa)^2\bar w+\alpha\bar\kappa^2\bar w\) contributes at order \(1/\bar
z\) in \(\bar E_k m_2\). The coefficient at this order is that of \(\bar w\) multiplied by
\[
 -\beta\kappa^2+\alpha\bar\kappa^2=i d(k).
\]
The variation of the coefficient is \(-\overline{T'(q)[\mathcal V(q)](k)}\),
which by~\eqref{eq:variations} equals \(-i d(k)\overline{T(q)(k)}\). Conjugation
gives~\eqref{eq:generator} even when \(T(q)(k)=0\). The integral for \(T\) is
differentiable pointwise by Section~\ref{sec:dual}. Its derivative agrees with
the \(L^2\) derivative, as one sees by taking an almost everywhere convergent
subsequence of difference quotients.

\section{The Fredholm determinant, mass defect and inversion}\label{sec:det}

The transform at a regular frequency is a quotient of smooth functions.
The Laplacian \(a_k b_k\) of the logarithm of its denominator measures the
difference of two mass densities. We first integrate this identity for
regular inputs, then count the missing mass at the zeros. Each zero costs
at least \(4\pi\), which will exclude exceptional points after exchange.

\subsection{A nonnegative determinant and a smooth first minor}

The weight \(\chi(X)=(1+|X|^2)^{-3/2}\) defines a complex Hilbert space
\(\mathcal Y\) with norm \(\|\chi f\|_2\). We write \([F]\) for multiplication
by \(F\) and, for \(F=E_k h\), set
\begin{equation}\label{eq:det}
 \begin{gathered}
 C_F=G[F],\qquad \bar C_F=\bar G[\bar F],\qquad
 B_F=-C_F\bar C_F,\qquad
 \lambda_F(u)=\frac1{2\pi}\int\bar F u,\\
 \Det[h](k)=\det\nolimits_2(1-B_F),\qquad
 \Num[h](k)=\Det[h](k)\,T(h)(k)
 \quad\text{at regular frequencies}.
 \end{gathered}
\end{equation}
Here \(\bar C_F\) is obtained by conjugating both the input and the output of
\(C_F\). The minus sign in \(B_F\) comes from the second Dirac row. Eliminating
this row gives a Hilbert--Schmidt perturbation of the identity. The symmetry
of the full system determines the sign of the determinant.

\begin{proposition}\label{prop:positive}
The determinant is real and nonnegative, tends to one at spatial
frequency infinity, and vanishes exactly at the exceptional
frequencies of \(h\). The numerator extends smoothly across these
frequencies. Both functions depend smoothly on \(k\) and on the parameters
of any smooth finite-dimensional family of Schwartz inputs, and
continuously with their \(k\)-derivatives on such inputs in
the Schwartz topology.
\end{proposition}
\begin{proof}
Conjugating by \(\chi\) gives kernels bounded in modulus by
\[
 C\frac{\chi(X)\chi(Y)}{|X-Y|}.
\]
Indeed \(|h(Y)|/\chi(Y)\le C\chi(Y)\). The estimate holds for
each fixed parameter derivative on compact parameter sets.
Products of two such absolute kernels are bounded by
\begin{equation}\label{eq:log-kernel}
 C\chi(X)\chi(Y)\big(1+\log^+(1/|X-Y|)\big).
\end{equation}
For separation \(\delta\le1\), integrate on the union of disks of
radius \(2\delta\) at the poles after rescaling. The rescaled
inverse distances have distinct, integrable poles. On annuli up to
radius two integrate the inverse square, and outside use integrability
of \(\chi^2\). When \(\delta>1\), small disjoint disks and the
integrable weight suffice.

For clarity, write \(\mathfrak S_p\) for the class of compact
operators with \(p\)-summable singular values. Truncate the individual
kernels away from their diagonal and to bounded boxes. The truncated
operators are Hilbert--Schmidt. Applying~\eqref{eq:log-kernel} to
the product of a difference with its adjoint and using dominated
convergence off the diagonal shows convergence in \(\mathfrak S_4\),
since \(\|A\|_{\mathfrak S_4}^4=\|A^\dagger A\|_{\mathfrak S_2}^2\).
In particular \(B_F\in\mathfrak S_2\). The product estimate follows
also by Cauchy--Schwarz on the trace of
\((A^\dagger A)(B B^\dagger)\). Applying the kernel estimates to
Taylor remainders gives the stated smoothness in these ideals.
As \(|k|\to\infty\), oscillation in the intermediate variable and
dominated convergence in~\eqref{eq:log-kernel} give
\(\|B_F\|_{\mathfrak S_2}\to0\), locally uniformly for \(h\) in
compact Schwartz families.

We recall the determinant facts used below. For trace class \(A\)
the finite-rank expansion of \(\det(1+A)\) in exterior powers
converges absolutely since
\(\|\bigwedge^j A\|_{\mathfrak S_1}\le\|A\|_{\mathfrak S_1}^j/j!\),
by summing products of distinct singular values. This gives
continuity and analyticity by finite-rank approximation and local
uniform convergence of the series. Multiplicativity follows by
approximation. Thus an invertible \(1+A\) has nonzero determinant
by applying the identity to its inverse. A kernel vector gives a
zero determinant by finite compressions containing that vector.
For \(B\in\mathfrak S_2\) define
\[
 \det\nolimits_2(1-B)=\det\big((1-B)e^B\big).
\]
The perturbation of the identity starts in degree two and the series
converges locally in trace norm. In particular this determinant is
analytic in \(B\) and has the same invertibility test. For
\(U,V\in\mathfrak S_2\), the finite-rank identity
\begin{equation}\label{eq:det-product}
 \det\nolimits_2((1+U)(1+V))
 =\det\nolimits_2(1+U)\det\nolimits_2(1+V)e^{-\tr(UV)}
\end{equation}
passes to the limit. Factoring a perturbation of an invertible
operator using~\eqref{eq:det-product} gives, for a trace class
direction \(\dot B\),
\begin{equation}\label{eq:det-deriv}
 \frac{d}{d\epsilon}\log\det\nolimits_2(1-B-\epsilon\dot B)
 \bigg|_{\epsilon=0}
 =-\tr((1-B)^{-1}\dot B)+\tr(\dot B).
\end{equation}

Multiplication by \(F\) takes \(\mathcal Y\) into \(L^{4/3}\)
by H\"older, so \(C_F,\bar C_F\) map \(\mathcal Y\) into
\(L^4\subset\mathcal Y\). Thus the kernels of \(1-\mathbf K_F\)
on \(\mathcal Y^2\) and on \(L^4\) agree. Eliminating the second
row leaves \(1-B_F\) in the first row. For finite-rank approximations
of \(C_F\) and their conjugates, ordinary block elimination gives
\[
 \det(1+C_F\bar C_F)
 =\det\begin{pmatrix}1&-C_F\\ \bar C_F&1\end{pmatrix}.
\]
Use a finite conjugation-invariant space containing the ranges and
adjoint ranges. The block operator commutes with \(\Js\).
Nonreal eigenvalues pair with their conjugates and each real
generalized eigenspace has even complex dimension, because
\(\Js^2=-1\). The right side is nonnegative. The exponential
correction is positive since \(\tr(C_F\bar C_F)\) is real by
cyclicity. Passing to the limit proves positivity on the regular
set and nonnegativity everywhere.

Finally \(1\in\mathcal Y\), \(\lambda_F\) is bounded there, and
the first normalized component is \(u=(1-B_F)^{-1}1\).
Since \(T(h)(k)=\overline{\lambda_F(u)}\), the formula
\begin{equation}\label{eq:minor}
 \overline{\Num[h](k)}
 =\left.\frac{d}{d\epsilon}\right|_{0}
   \det\nolimits_2(1-B_F+\epsilon\,1\otimes\lambda_F)
   +\Det[h](k)\lambda_F(1)
\end{equation}
follows from~\eqref{eq:det-deriv}. Its right side is defined even
at singular \(F\). This proves the extension. The same formulas
show real analyticity along affine lines of Schwartz inputs.
\end{proof}

\subsection{The sign of the curvature}

To relate the determinant to the mass density, we first compute its logarithmic
derivative at a regular frequency. We denote by \(\alpha=(2\pi)^{-1}\int F\bar w\)
the coefficient of \(1/z\) in \(u-1\). By~\eqref{eq:dual-derivatives},
\[
 b_k(F\bar w)=i F\overline{T(h)(k)}\,\bar u,\qquad
 b_k\alpha=i|T(h)(k)|^2 .
\]
The commutator of multiplication by \(\bar z\) with \(\bar G\) has constant
kernel \(1/(2\pi)\). Since both multiplication factors in the product kernel
decay rapidly, differentiation under the integral gives the rank-one operator
\[
 b_k B_F=i G(F)\otimes\lambda_F .
\]
Indeed, the factor \(\bar z_Y-\bar z_Z\) cancels the denominator of the middle
Cauchy kernel. At a regular point the differential of the logarithm of the
determinant is complex linear on \(\mathfrak S_2\). Thus~\eqref{eq:det-deriv}
applies to this rank-one combination of the two real derivatives. The
solution normalized by \((0,1)^t\) is \((-w,\bar u)^t\) by~\eqref{eq:block}.
Consequently \((1-B_F)^{-1}G(F)=-w\) and
\[
 b_k\log\Det[h]=i\bar\alpha+i\lambda_F(G(F)).
\]
When we apply \(a_k\) to the last term, \(z_X-z_Y\) cancels the other Cauchy denominator
in the double integral. This gives \(a_k\lambda_F(G(F))=i|\widehat h(k)|^2\), whence
\begin{equation}\label{eq:curvature}
 \Delta_k\log\Det[h](k)=|T(h)(k)|^2-|\widehat h(k)|^2
 \qquad(\Det[h](k)>0).
\end{equation}
The subtraction comes from regularization. The first derivative is the
analogue of the logarithmic derivative of Brown and Perry~\cite{BP}.

\paragraph{Flux at infinity.}
If \(M(R)\) is the circular mean of \(\log\Det[h]\) about any fixed center,
then for \(h\in\Sch\cap\mathcal U\),
\begin{equation}\label{eq:flux}
 2\pi R M'(R)=\int_{B_R} (|T(h)|^2-|\widehat h|^2)\,dk
 \longrightarrow N(T(h))-N(h)
\end{equation}
by~\eqref{eq:curvature}, Schwartz regularity and Plancherel.
A nonzero limit forces logarithmic growth by integration, whereas
\(M(R)\to0\) by Proposition~\ref{prop:positive}. Thus, also by density
and continuity on the open set \(\mathcal U\),
\begin{equation}\label{eq:isometry}
 N(T(q))=N(q)\qquad(q\in\mathcal U).
\end{equation}

\subsection{Finite order and a distributional identity}
\begin{theorem}[Defect of the regular transform]\label{thm:defect}
Every \(h\in\Sch\) has finitely many exceptional frequencies.
At each such point \(a_0\) the leading Taylor term of the determinant
is \(c|k-a_0|^{2m_{a_0}}\), \(c>0\), \(m_{a_0}\) a positive integer.
Define \(\Treg(h)=\Num[h]/\Det[h]\) almost everywhere. It is bounded
near the exceptional set, and
\begin{align}
 \Delta_k\log\Det[h]
 &=|\Treg(h)|^2-|\widehat h|^2+
     4\pi\sum_{a_0}m_{a_0}\delta_{a_0},\label{eq:dist-curv}\\
 \|\Treg(h)\|_2^2+4\pi\sum_{a_0}m_{a_0}&=\|h\|_2^2 .
 \label{eq:defect}
\end{align}
If \(h_j\in\Sch\cap\mathcal U\) tend to \(h\) in \(\Sch\), then
\begin{equation}\label{eq:weak-measure}
 |T(h_j)|^2\,dk\ \rightharpoonup\
 |\Treg(h)|^2\,dk+4\pi\sum_{a_0}m_{a_0}\delta_{a_0}
\end{equation}
as finite measures. The functions converge smoothly on compact
regular sets and strongly in \(L^2\) off any fixed neighborhoods of
the exceptional points.
\end{theorem}
\begin{proof}
Choose regular Schwartz approximants \(h_j\) by Section~\ref{sec:incidence}.
At any center the means \(M_j\) for \(h_j\) satisfy
\(2\pi r M_j'(r)\le N(h_j)\) by~\eqref{eq:flux} and~\eqref{eq:isometry}.
On a sufficiently large circle of radius \(R\) the limiting determinant
is positive, so \(M_j(R)\) is bounded below. Integration gives
\(\max_{\partial B_r}\Det[h_j]\ge c(r/R)^C\) for \(0<r<R\) with fixed
\(c>0,C<\infty\) for all large \(j\). Passing to the limit excludes a flat zero.

At a zero let \(r^d P(\theta)\) be the first nonzero homogeneous
term. It is nonnegative. On every open arc where \(P>0\),
multiply~\eqref{eq:curvature} by \(r^2\) and take \(r\downarrow0\).
The Taylor expansion with two differentiated remainders gives
\((\log P)''\ge0\), since \(\widehat h\) is bounded there.
A finite convex function has an affine supporting lower bound at
each interior point and cannot tend to minus infinity at a finite
endpoint. Thus no such arc has a zero at an endpoint. Periodicity
now forces \(P\) to be a positive constant. Homogeneity gives
\(d=2m_{a_0}\). This proves isolation. All zeros lie in a compact
set by Proposition~\ref{prop:positive}, so there are finitely many.

The radial log derivative at the zero is \(2m_{a_0}/r+O(1)\).
Integrating~\eqref{eq:curvature} over annuli about it shows that
\(\Treg(h)\) is locally square integrable. If the first nonzero
term of the smooth numerator had degree at most \(2m_{a_0}-1\),
the squared ratio would have divergent integral on some sector.
Hence \(\Num[h]=O(r^{2m_{a_0}})\), proving boundedness. Integration
by parts on punctured disks now gives~\eqref{eq:dist-curv} since
\(\log\Det[h]-2m_{a_0}\log r=\log c+O(r)\) with bounded first
derivatives.

By the uniform rapid decay in Section~\ref{sec:dual} the right side of
\eqref{eq:dist-curv} is a finite signed measure. On circles enclosing all the zeros
the same flux \(2\pi R M'(R)\) equals its mass on \(B_R\), including the
inner fluxes. Its limit is zero by the argument of~\eqref{eq:flux}, proving
\eqref{eq:defect} by Plancherel.

The smooth quotient gives the asserted local convergence, and the
tail bound upgrades it to the stated exterior \(L^2\) convergence.
On a small disk about each zero use~\eqref{eq:curvature} for \(h_j\)
and convergence of the boundary flux. Formula~\eqref{eq:dist-curv}
gives the limit of its mass. Shrinking the disks and using tightness
proves~\eqref{eq:weak-measure} for every sequence in the statement.
\end{proof}

\subsection{Uniqueness after exchange of the variables}\label{sec:dual-unique}

Let \(q\in\Sch\cap\mathcal U\) and \(p=iT(q)\in\Sch\). At each regular
output point \(-X\) of \(p\), uniqueness identifies the normalized pair
with \((U,W)\) of Section~\ref{sec:dual}. Comparing \(1/\kappa\) in \(W\)
by~\eqref{eq:high-frequency} and~\eqref{eq:expansion} gives
\[
 -i q(X)=-\Treg(p)(-X).
\]
Only finitely many \(X\) are excluded by Theorem~\ref{thm:defect}. Hence
\(\|\Treg(p)\|_2^2=N(q)=N(p)\) by~\eqref{eq:isometry}. Each exceptional point costs
at least \(4\pi\) in~\eqref{eq:defect}, so \(p\) has no exceptional point.
This proves uniqueness for every \(X\). Phase covariance gives
\(T(q)\in\mathcal U\) and
\begin{equation}\label{eq:square}
 T(T(q))=\mathcal P q .
\end{equation}
The coefficient of \(1/\kappa\) in \(U-1\) gives
\begin{equation}\label{eq:dual-mass}
 -i\bar G(|q|^2)(X)=\frac{i}{2\pi}\int T(q)(k)\overline{w(X,k)}\,dk .
\end{equation}
Here \(\bar E_k\bar W=\bar w\) in the exchanged first row.

By reflection covariance the inverse on \(\Sch\cap\mathcal U\) is
\begin{equation}\label{eq:inverse}
 I=\mathcal P T=T\mathcal P .
\end{equation}
On \(N(q)<4\pi\) both \(q,T(q)\) belong to \(\mathcal U\) by
\eqref{eq:isometry} and Proposition~\ref{prop:dirac}. Schwartz approximation
and continuity twice give~\eqref{eq:square} and~\eqref{eq:inverse} on this
ball. The formula defines \(I\) on all of \(\mathcal U\). Invariance of that
domain for arbitrary \(L^2\) inputs is proved in Section~\ref{sec:generic}.

\subsection{The inverse evolution identity}\label{sec:inverse-generator}

For reconstruction in Proposition~\ref{prop:profile} we need, for every
\(g\in\Sch\cap\mathcal U\),
\begin{equation}\label{eq:inverse-generator}
 I'(g)[-i d g]=\mathcal V(I(g)).
\end{equation}
At \(q=I(g)\in\Sch\cap\mathcal U\) apply \(I'(g)\) to~\eqref{eq:generator}.
Since \(T(q)=g\), differentiating \(I\circ T=1\) along the Schwartz curve
\(q+\tau\mathcal V(q)\) gives the result without a mass restriction.

\section{A mode obstructs analytic continuation}\label{sec:obstruction}
A uniform spacetime bound up to the first exceptional parameter would
allow the scattering transform to extend real analytically across the
corresponding potential. We show that the mass defect for Schwartz data
rules out such an extension even when the potential is only square
integrable.
\begin{proposition}\label{prop:obstruction}
Let \(\mathcal D\) be an open ball in \(L^2\). If a real analytic
map \(A:\mathcal D\to L^2\) agrees with \(T\) on a nonempty open
subset of \(\mathcal D\cap\mathcal U\), then
\(\mathcal D\subset\mathcal U\).
\end{proposition}

\begin{proof}
Suppose \(E_{k_0}f=F\) has a mode for some \(f\in\mathcal D\).
Fix \(0\ne P\in\ker L_F\). In the reduction of Section~\ref{sec:avoid},
\eqref{eq:onto} gives compact smooth directions on which the derivative
of \(H\mapsto S(H)P\) at \(F\) is invertible. Approximate \(F\) in
\(L^2\) by test functions. The implicit function theorem corrects them
in these directions by terms tending to zero to achieve \(S(H)P=0\).
Undoing the modulation gives \(h_*\in\Sch\cap\mathcal D\) singular at \(k_0\).

Join a Schwartz point in the open set of agreement to any
\(h\in\Sch\cap\mathcal D\) by the segment \(h_\theta\). On every compact
frequency disk the initial identity
\[
 \Det[h_\theta]\,A(h_\theta)=\Num[h_\theta]
\]
continues along the segment in \(L^2\) of the disk. Indeed, the ideal
estimates and~\eqref{eq:minor} give real analyticity of the scalar factors
in the uniform norm. Multiplication into \(L^2\) is bounded bilinear,
so the identity theorem applies after testing against continuous linear
functionals, without point evaluation of \(A\).

Thus \(A(h_*)=\Treg(h_*)\) almost everywhere by Theorem~\ref{thm:defect}.
The real analytic scalar \(N(A(h))-N(h)\) vanishes on the open set of
agreement by~\eqref{eq:isometry}, hence on the ball by restriction to
segments. At \(h_*\) this contradicts~\eqref{eq:defect}.
\end{proof}

\section{The mild flow and spectral profiles}\label{sec:flow}
A bound on the spacetime norm gives a radius of analytic dependence on
the initial datum. In the other direction a uniform inverse bound controls
the spacetime norm of the reconstructed solution.
\subsection{The free group}

For \(t\ne0\) Gaussian integration gives the factorization
\begin{equation}\label{eq:propagator}
 \begin{aligned}
 S_t f(X)&=\frac{1}{4\pi|t|}\int
     e^{i d(X-Y)/(4t)} f(Y)\,dY\\
 &=\frac{e^{i d(X)/(4t)}}{2|t|}
     \mathcal F(e^{i d(\cdot)/(4t)} f)(LX/(2t)).
 \end{aligned}
\end{equation}
Regularizing the multiplier as \(e^{-\epsilon |k|^2}M_t\) gives two Gaussian integrals
with parameters \(\epsilon+it,\epsilon-it\). The product of their square roots is
\((\epsilon^2+t^2)^{1/2}\). The limit \(\epsilon\downarrow0\) gives the formula
for Schwartz inputs. The second representation extends by unitarity to \(L^2\).
In particular, by dominated convergence for \(M_s f\), every \(f\in L^2\) satisfies
\begin{equation}\label{eq:free-profile}
 D_t^{-1} S_t f=\mathcal F(M_s f)\longrightarrow\widehat f
 \quad\text{in }L^2,\qquad s=-1/(4t),\quad t\to\pm\infty .
\end{equation}
Thus scattering at either end is equivalent to strong convergence of
\(D_t^{-1}q(t)\), with limiting profile the Fourier transform of the free state.

By~\eqref{eq:propagator} and the Fourier estimate in Section~\ref{sec:estimates},
\(\|S_t f\|_4\le C|t|^{-1/2}\|f\|_{4/3}\). The corresponding Strichartz estimates are
\begin{equation}\label{eq:strichartz}
 \|S_t f\|_{L^4_{t,X}}\le C\|f\|_2,\qquad
 \left\|\int_{t_0}^t S_{t-s}F(s)\,ds\right\|_{C_b L^2\cap L^4}
 \le C\|F\|_{L^{4/3}_{t,X}}.
\end{equation}
For the full convolution and for any truncation of the time integral to an interval
depending on \(t\), the spacetime bound follows from one-dimensional fractional
integration in Section~\ref{sec:estimates}. For smooth compactly supported \(F\),
the squared \(L^2\) norm of \(\int S_{-s}F(s)\,ds\) equals the pairing of the
full convolution with \(F\). H\"older's inequality thus gives the dual homogeneous
estimate and, by duality, the homogeneous estimate. Applying the dual estimate on
each interval yields the \(L^\infty_t L^2\) bound. Continuity follows from absolute
continuity of the \(4/3\) integral and strong continuity of \(S_t\). Density and
passage to the limit give the same estimates for general sources and infinite endpoints.

\subsection{Local theory and uniqueness from infinity}

Ghidaglia and Saut~\cite{GS} developed the local Cauchy theory for the Davey--Stewartson
systems. We give the argument here to track the radius of analytic dependence on the datum.

We write \(\mathcal N(q)=2iR(|q|^2)q\) and \(Z(J)=L^4(J\times\mathbb R^2)\).
Since \(\|R\|_{2\to2}\le1\), we have
\begin{equation}\label{eq:cubic}
 \|\mathcal N(u)-\mathcal N(v)\|_{L^{4/3}(J\times\mathbb R^2)}
 \le C(\|u\|_{Z(J)}^2+\|v\|_{Z(J)}^2)\|u-v\|_{Z(J)} .
\end{equation}
Indeed, after expanding the difference we use the spatial \(L^2\) bound for \(R\) at each
time and the spacetime inequality \(\||u|^2-|v|^2\|_2\le(\|u\|_4+\|v\|_4)\|u-v\|_4\).
The Duhamel formula reads
\begin{equation}\label{eq:duhamel}
 q(t)=S_{t-t_0}q(t_0)+\int_{t_0}^t S_{t-s}\mathcal N(q(s))\,ds.
\end{equation}
For the \(L^2\) mild flow we use the continuous Duhamel operator in~\eqref{eq:strichartz}
on compact time intervals. For Bochner integrals in \(L^2_X\), Minkowski's inequality
and the homogeneous estimate give the spacetime bound \(C\|F\|_{L^1_t L^2_X}\). Either
construction, or their sum, gives a finite spacetime norm on compact time intervals
over the whole plane. All uniqueness assertions below refer to this mild solution class.

If the linear term has \(Z(J)\) norm at most \(\eta\), with \(C(2\eta)^2\) sufficiently
small in~\eqref{eq:strichartz}--\eqref{eq:cubic}, the right side is a contraction
on the closed \(Z(J)\) ball of radius \(2\eta\). Its fixed point is a \(C_tL^2\)
solution. Such intervals about each initial time exist by~\eqref{eq:strichartz}.
Subdividing compact intervals until both spacetime norms are small gives uniqueness
for any two solutions with common data. We thus obtain a unique maximal connected
continuation. For strongly convergent data we may choose a common interval on which
the free evolutions are small. Absorbing the difference term gives local convergence in
both norms, and iteration yields continuous dependence on compact intervals of existence.

A finite spacetime norm up to an endpoint gives a strong \(L^2\) limit of \(S_{-t}q(t)\)
by~\eqref{eq:strichartz}--\eqref{eq:duhamel}. This yields continuation at finite
endpoints and scattering at infinite ones. Conversely, if the solution scatters to
\(f\), the free evolution from a time \(t_0\) sufficiently far along the tail is
close by~\eqref{eq:strichartz} to \(S_t f\). Its spacetime norm on the remaining
tail is therefore small. Uniqueness gives a finite spacetime norm there for the solution.

Two solutions scattering to the same state agree on their common tail. Their
difference has zero terminal free state, so~\eqref{eq:strichartz}--\eqref{eq:cubic}
allow us to absorb the difference term once both spacetime norms are small.
Local uniqueness extends the equality throughout the common connected interval.
The argument applies at either end of time.

\paragraph{Stability on the full time axis.}
Counting the intervals of small spacetime norm gives a quantitative stability
estimate. For absolute constants \(c,C>0\),
\begin{equation}\label{eq:stability}
 Z_*(h)<\infty,\qquad \|\tilde h-h\|_2<c\,e^{-C Z_*(h)^4}
 \quad\Longrightarrow\quad Z_*(\tilde h)<\infty .
\end{equation}
Indeed, the solution \(u\) with datum \(h\) is global. We partition each
half-line starting at zero into at most \(1+\eta^{-4}Z_*(h)^4\) successive
intervals on which its spacetime norm is at most a fixed small \(\eta\).
On each interval we solve for the difference \(w\), with initial difference of
size \(e\) at the endpoint nearer zero. The free term has spacetime norm at most
\(C_0 e\). On the ball of radius \(2C_0e\le\eta\), the Duhamel term with source
\(\mathcal N(u+w)-\mathcal N(u)\) vanishes at the origin and has Lipschitz constant
at most \(1/2\) by~\eqref{eq:strichartz} and~\eqref{eq:cubic}. These estimates
also give \(\sup_t\|w(t)\|_2\le C_1 e\) for an absolute \(C_1\ge2\). Iteration
over the partition, including the last unbounded interval, proves~\eqref{eq:stability}.

The argument also applies on any compact interval from zero to \(t\) on which \(A\)
bounds the spacetime norm of the reference solution. On the open \(L^2\) ball of
radius \(\rho(A)=c e^{-C A^4}\) about the reference datum, the solution map at
time \(t\) is real analytic. Indeed, on each subinterval the fixed point equation
for \(w\) is polynomial over the reals in \(w\) and the incoming difference.
The derivative of the iteration in \(w\) has norm at most \(1/2\). The analytic
implicit function theorem gives analytic dependence in \(Z\) on each subinterval,
and~\eqref{eq:strichartz} gives it at the outgoing endpoint. We compose the
finitely many maps, decreasing \(c\) if necessary to stay inside the balls of
analyticity. The radius is independent of the length and orientation of the interval.

\subsection{Reconstruction and the uniform spacetime bound}

For \(h\in L^2\) define
\begin{equation}\label{eq:profile}
 p_h(s)=I(M_s h)=\mathcal P T(M_s h) \qquad(s\notin\Sigma(h)).
\end{equation}
\begin{proposition}\label{prop:profile}
On each component of \(\mathbb R\setminus\Sigma(h)\),
\(p_h\) is a mild solution. On any interval \(J\) there with
\(B_J=\sup_{s\in J}B(M_s h)<\infty\),
\begin{equation}\label{eq:uniform}
 \|p_h\|_{Z(J)}\le C(1+C B_J N(h))\|h\|_2 .
\end{equation}
\end{proposition}

\begin{proof}
For Schwartz \(h\), \(M_s h\in\mathcal U\) throughout the component, so
\eqref{eq:profile} is a smooth Schwartz path by Section~\ref{sec:transform}.
The chain rule and~\eqref{eq:inverse-generator} give
\(\partial_s p_h=\mathcal V(p_h)\), hence~\eqref{eq:duhamel}.
For general \(h\), the input path on a compact subinterval has positive
distance from \(L^2\setminus\mathcal U\). Schwartz approximants stay regular
there by unitarity of \(M_s\). Their outputs converge in \(C_s L^2\) by the
local Lipschitz bound following~\eqref{eq:bounds} and compactness. At each
time local continuous dependence identifies the limit nearby as a mild
solution. Finally, by~\eqref{eq:bounds}, for almost every \(s\in J\),
\[
 \|p_h(s)\|_4
 \le (1+C B_J N(h))\|\mathcal F(M_s h)\|_4
 = (1+C B_J N(h))\|S_s\mathcal F^{-1}h\|_4 .
\]
The last equality uses reflection. Integrating by~\eqref{eq:strichartz}
proves~\eqref{eq:uniform}.
\end{proof}

In particular, \(p_h\) exists and has finite spacetime norm on both tails. If
\(N(q_0)<4\pi\), the choice \(h=T(q_0)\) gives a global solution with datum
\(q_0\) by~\eqref{eq:square} and~\eqref{eq:inverse}. On this ball the evolution
and conservation laws take the form
\begin{equation}\label{eq:evolution}
 T(q(t))=M_t T(q_0),\qquad N(q(t))=N(q_0).
\end{equation}

\section{The free state at both ends of time}\label{sec:asymptote}

We show that for every \(h\in L^2\),
\begin{equation}\label{eq:asymptote}
 \|p_h(s)-S_s\mathcal F^{-1}h\|_2\longrightarrow0
 \qquad (s\to\pm\infty).
\end{equation}
Thus the free state is the same at both ends of time, even
when the two tails lie in different components of the regular
set. In the proof we denote time by \(t\).

\paragraph{Oscillatory estimate.}
We begin with a smooth compactly supported profile \(h\). For \(|t|\ge1\) we
have, uniformly in the modulation parameter \(v\),
\begin{equation}\label{eq:oscillation}
 \|G(e^{-it d(X)-iv\cdot X}h)\|_4+
 \|\bar G(e^{-it d(X)-iv\cdot X}h)\|_4
 \le C_h |t|^{-3/4}.
\end{equation}
We write \(\phi=-t d(X)-v\cdot X\), \(X_c=-Lv/(2t)\), \(\rho=|X-X_c|\) and \(\delta=|t|^{-1/2}\).
A cutoff \(\chi\) supported in \(\rho\le2\delta\), equal to one up to radius \(\delta\)
and with derivative bounded by \(C/\delta\), localizes the input near the critical point.
This part has \(L^{4/3}\) norm \(O_h(\delta^{3/2})\). For the complementary term we
set \(A=(1-\chi)h/(i a\phi)\). Since \(|a\phi|=2|t|\rho\),
\[
 \|A\|_4+\|aA\|_{4/3}\le C_h |t|^{-1}\delta^{-1/2}.
\]
The first bound follows by integrating \(\rho^{-4}\) over \(\rho>\delta\). For the
second, we estimate \(\rho^{-2}\) in \(L^{4/3}\) on the same region, including the term
from the cutoff derivative on the annulus. Splitting at radius one bounds \(\rho^{-1}\)
in \(L^{4/3}\) on the fixed support of \(\nabla h\), uniformly in the center.
Integration by parts now yields \(G(e^{i\phi}(1-\chi)h)=e^{i\phi}A-G(e^{i\phi}aA)\).
The other estimate follows on interchanging \(a,b\).

\paragraph{Passage to the full spatial norm.}
We may assume that \(\operatorname{supp}h\subset\{|X|\le R\}\) with \(R\ge1\).
When \(|v|>4R|t|\), we have \(|a\phi|\ge |v|/2\) throughout the support.
With \(A=h/(i a\phi)\) there and zero elsewhere, the same integration by
parts bounds both Cauchy norms by \(C_h/|v|\), since the derivative of
the reciprocal is \(O(|t|/|v|^2)\). By Proposition~\ref{prop:regular},
\(B(M_t h)\) is bounded on both tails. Thus~\eqref{eq:transform},
together with~\eqref{eq:oscillation} and the exterior estimate,
yields for all sufficiently large \(|t|\)
\[
 |T(M_t h)(v)-\mathcal F(M_t h)(v)|
 \le C_h
 \begin{cases}
 |t|^{-3/2},& |v|\le4R|t|,\\
 |v|^{-2},& |v|>4R|t|.
 \end{cases}
\]
The \(L^2\) norm of the error is therefore \(O_h(|t|^{-1/2})\) inside the disk and \(O_h(|t|^{-1})\)
outside. Reflection proves~\eqref{eq:asymptote} in this case.

For general \(h\) we approximate in \(L^2\) by smooth compactly supported
profiles. By Proposition~\ref{prop:regular} the inverse bound is uniform on
both tails. The local estimate following~\eqref{eq:bounds} therefore controls
the error in \(p_h\) by a fixed multiple of the profile error, independently
of time on the tails for all sufficiently close approximants. Unitarity of the
linear term completes the proof of~\eqref{eq:asymptote}.

\section{Rigidity on the maximal lifespan}\label{sec:rigidity}

\subsection{Time inversion}

For a mild solution \(p\) we define its pseudoconformal transform by
\begin{equation}\label{eq:inversion}
 \mathcal Cp(\tau,X)=|\tau|^{-1} e^{i d(X)/(4\tau)}
                          p(-1/\tau,X/\tau),\qquad \tau\ne0 .
\end{equation}
On every interval where the transform is defined it is again a mild solution.
Indeed, the phase \(\phi=d(X)/(4\tau)\) satisfies
\[
 D\phi=1/\tau,\qquad \partial_\tau\phi=-d(\nabla\phi),
 \qquad 2L\nabla\phi=X/\tau .
\]
The transport and amplitude terms cancel, so \(i\partial_\tau+D_X\) passes
through the transformation with the extra factor \(\tau^{-2}\). The identity
holds in distributions by local regularization under the smooth change of
variables. The cubic term acquires the same factor by homogeneity and evenness
of the symbol of \(R\), applied to the spatial \(L^2\) function \(|p|^2\)
at almost every time. Away from zero, dilation and phase multiplication act
strongly continuously on \(L^2\), and the Jacobian preserves the spacetime
integral of the fourth power. It remains to see that a distributional
solution in \(C_t L^2\) with finite fourth norm on compact time intervals
is mild. Subtracting the Duhamel expression with the same data and source
leaves a solution of the free equation with zero data. Taking the Fourier
transform and using the integrating factor, first with compactly supported
frequency tests, we find that this solution vanishes.

\begin{proof}[Proof of Theorem~\ref{thm:factor}]
By Proposition~\ref{prop:regular} the excluded times stay away from
zero. On either side of zero in the stated component,
\(s=-1/(4t)\) ranges in an unbounded component of the regular set.
By Proposition~\ref{prop:profile} and~\eqref{eq:inversion},
\[
 q(t,X)=2(\mathcal C p_h)(4t,-2LX)
       =\frac{e^{i d(X)/(4t)}}{2|t|}\,p_h\big(-1/(4t),-LX/(2t)\big)
\]
is a solution there. The extra reflection and dilation are symmetries
by the symbols of \(D,R\). The last expression is~\eqref{eq:factor}.
The two changes of variables preserve the fourth power integral,
since \(ds/dt=1/(4t^2)\). In particular the fourth norm is finite
near zero by the tail bounds for \(p_h\).

Replacing \(p_h(s)\) by \(S_s\mathcal F^{-1}h=\mathcal F^{-1}(M_s h)\)
costs \(o_{L^2}(1)\) as \(t\to0^\pm\), by~\eqref{eq:asymptote} and
unitarity of the spatial change. The result is exactly \(S_t h\)
by~\eqref{eq:propagator}. Thus both sides tend to \(h\), and
\eqref{eq:strichartz} lets us pass to the endpoint in Duhamel on
each side. Uniqueness proves the formula on the indicated interval.

To prove maximality, consider first \(t>0\). The parameter
\(s=-1/(4t)\) increases from \(-\infty\) towards zero.
Suppose it first meets \(\Sigma(h)\) at \(s_*\le0\), allowing
\(s_*=0\) to correspond to \(t=+\infty\). If the fourth norm up
to this end were finite, say at most \(A\), then for each earlier
\(t>0\) the formula
\(g\mapsto D_t^{-1}q(t;M_{-s}g)\) would be real analytic on the ball
of radius \(\rho(A)\) about \(M_s h\) by Section~\ref{sec:flow} and
unitarity of~\eqref{eq:Dt}. Here \(q(t;f)\) has initial datum \(f\).
This map agrees with \(T\) on an open neighborhood of the center.
Indeed \(\sup_{r\le s}B(M_r h)<\infty\) by
Proposition~\ref{prop:regular} and compactness on the remaining
bounded interval. The geometric series keeps this half-line regular
for all sufficiently close inputs \(M_{-s}g\), so the formula already
proved applies. Proposition~\ref{prop:obstruction} now puts the
\emph{whole} ball in \(\mathcal U\). This is impossible as
\(s\to s_*\), since \(M_{s_*}h\notin\mathcal U\) and the radius is
fixed. The fourth norm must diverge. This prevents extension at
a finite end and scattering at an infinite one.

If \(\Sigma(h)\cap(-\infty,0]=\varnothing\), uniform inversion on that
half-line and~\eqref{eq:uniform} give finite fourth norm forwards.
By continuity, \(D_t^{-1}q(t)\to T(h)\), giving free state
\(\mathcal F^{-1}T(h)\) by~\eqref{eq:free-profile}. Backwards \(s\)
decreases from \(+\infty\) to zero. The open agreement above uses
\(r\ge s\), so the largest point of \(\Sigma(h)\cap[0,\infty)\)
forces divergence if present. Otherwise the uniform bound and the
same limit give the identical free state. For \(\Sigma(h)=\varnothing\)
the changes of variables on both half-lines give
\begin{equation}\label{eq:norm-factor}
 Z_*(h)=\|p_h\|_{Z(\mathbb R)}
       \le C(1+C\mathfrak B(h)N(h))\|h\|_2 .
\end{equation}
\end{proof}

\subsection{Traveling lumps and the two branches at a pole}

The solution with initial datum in \(\mathcal E\) is a traveling lump
\begin{equation}\label{eq:traveler}
 \ell(t,X)=e^{i\theta+i(v\cdot X-td(v))}
    \lambda Q\big(\lambda(X-X_0-2tLv)\big).
\end{equation}
This follows by differentiation, using stationarity, the translation and scaling laws
for \(R\) and the invariance of the modulus under multiplication by a phase. Since
\(\|\ell(t)\|_4^4=16\pi\lambda^2/3\), the spacetime fourth norm is infinite on each tail.
Section~\ref{sec:flow} therefore rules out scattering in either direction.

For \(p=\ell\),~\eqref{eq:inversion} yields the two branches of the Ozawa
solution with the same traveling parameters. On either branch the spatial
integral of the fourth power is \(|\tau|^{-2}\|\ell(0)\|_4^4\). Its time
integral diverges at zero, so neither branch extends through the pole in our
solution class. Each is maximal on its half-line.

\subsection{Matching the free state}

For \(b_0\in\mathcal E\) choose the traveling lump with
\begin{equation}\label{eq:state}
 \ell(0,Y)=\tfrac12 b_0(LY/2)\in\mathcal E ,
\end{equation}
using radiality of \(Q\).
By~\eqref{eq:state}, replacing \(\ell(-1/\tau)\) in~\eqref{eq:inversion}
by \(\ell(0)\) gives \(D_\tau b_0\). The error tends to zero in \(L^2\)
on either branch by continuity and unitarity. Thus~\eqref{eq:free-profile}
gives the free state \(\mathcal F^{-1}b_0\) at both infinite ends.

\subsection{Classification and the transform of the Ozawa solution}

For \(N(h)\le m<4\pi\), Proposition~\ref{prop:dirac} gives
\(\Sigma(h)=\varnothing\), and~\eqref{eq:inverse-bound} bounds
\(\mathfrak B(h)\) in terms of \(m\). The subthreshold assertion of
Theorem~\ref{thm:threshold} now follows from~\eqref{eq:norm-factor}. At
the threshold, \(s\in\Sigma(h)\) if and only if \(M_s h\in\mathcal E\).
Thus every datum of threshold mass outside \(\mathcal A\) scatters in
both directions by Theorem~\ref{thm:factor}. It remains to identify
the solutions for data in \(\mathcal A\).

The exceptional time slices are exactly the functions
\[
 e^{i\gamma d(X)}B(X),\qquad B\in\mathcal E,\quad \gamma\in\mathbb R .
\]
For \(\gamma\ne0\) we recover the slice at \(\tau=1/(4\gamma)\) in~\eqref{eq:inversion}
by prescribing \(\ell(-1/\tau,Y)=|\tau| B(\tau Y)\). This datum belongs to
\(\mathcal E\) and hence is realized by~\eqref{eq:traveler}. For \(\gamma=0\)
the slice itself is a traveling lump. Wherever defined, each of the stated
symmetries preserves this family of slices, since translations of \(d\)
add only affine terms and the reflections preserve \(d\). Uniqueness thus
gives the indicated maximal continuation on each connected component. This
proves Theorem~\ref{thm:threshold}.\hfill\(\square\)

Matching the free states also determines the transform of every such slice
with nonzero quadratic phase. For \(b_0\in\mathcal E\) and the corresponding
lump \(\ell\) in~\eqref{eq:state}, we have \(\Sigma(b_0)=\{0\}\). On
each half-line \(p_{b_0}\) is therefore a solution with the same free
state as \(\mathcal C\ell\) by~\eqref{eq:asymptote}. Uniqueness from
infinity identifies the two solutions on the entire half-line. Evaluation
at \((-\gamma,-k)\) yields, for \(\gamma\ne0\),
\begin{equation}\label{eq:ozawa-transform}
 T(e^{i\gamma d}b_0)(k)
  =\frac{e^{-i d(k)/(4\gamma)}}{|\gamma|}\,
        \ell(1/\gamma,k/\gamma).
\end{equation}
In particular, for \(b_0=Q\) the right side reduces to
\(e^{-i d(k)/(4\gamma)} Q(k/(2\gamma))/(2|\gamma|)\). As \(\gamma\to0\)
the squared moduli in this example concentrate at the origin,
precluding a strong \(L^2\) limit of the transform.

\section{Scattering data and the domain of inversion}\label{sec:generic}

Section~\ref{sec:avoid} gives the domain and density assertions of
Theorem~\ref{thm:generic}. We now extend inversion beyond Schwartz data.

\subsection{Inversion on the regular set}

For \(h\in\mathcal G\), \(p_h\) starts from \(I(h)\) and scatters to
\(\mathcal F^{-1}h\) at both ends by~\eqref{eq:asymptote}. Hence \(I(h)\in
\mathcal G\) and \(T(I(h))=h\) by Theorem~\ref{thm:factor}. Since reflection
preserves \(\mathcal G\) and commutes with \(T\), both inverse identities
hold on \(\mathcal G\).

To extend inversion we first prove that \(T\) is locally
invertible throughout \(\mathcal U\). We use the symplectic
form \(\omega(v,w)=\operatorname{Im}\int\bar v w\). Between
any two times of existence the differential of the mild
flow preserves this form. Indeed, the variations satisfy the
linearized Duhamel equation with source
\[
 F_v=2iR(|q|^2)v+4iR(\operatorname{Re}(\bar q v))q
\]
by Section~\ref{sec:flow}. The change in \(\omega(v,w)\) is
the time integral of \(\omega(F_v,w)+\omega(v,F_w)\), where the
pairings are defined by H\"older's inequality. For smooth data and
prescribed smooth sources this identity follows from unitarity.
The general case follows by approximation of the data in \(L^2\)
and of the sources in \(L^{4/3}\), using~\eqref{eq:strichartz}.
The integrand vanishes because \(R\) is real and self-adjoint. The
same argument for the mild equation proves mass conservation, since
\(\operatorname{Re}\int\bar q\mathcal N(q)=0\) at almost every time.

For \(g\in\mathcal G\) we put \(h=M_{1/4}g\), which also belongs to
\(\mathcal G\). By~\eqref{eq:factor}, \(T(g)=D_1^{-1}q(1;h)\). The linear
maps before and after the flow are unitary, so \(T'(g)\) is symplectic.
For \(J_0 v=iv\) put \(R_g=-J_0 T'(g)^*J_0\) with real adjoint.
Then \(R_g T'(g)=1\) by symplecticity and \(T'(g)R_g=1\) by
differentiable inversion on \(\mathcal G\). Both products pass to the
operator-norm limit by density and continuity of \(T'\) on \(\mathcal U\).
Thus \(T'\) remains symplectic and surjective there.

At each \(g\in\mathcal U\) the analytic inverse function theorem gives a
local inverse of \(T\) on a ball about \(T(g)\). This inverse agrees with
\(I\) on a nonempty open subset of the ball by density and openness of
\(\mathcal G\). After reflection of the output, Proposition~\ref{prop:obstruction}
shows that the entire ball lies in \(\mathcal U\). We have proved
\(T(\mathcal U)\subset\mathcal U\), and both inverse identities extend by
continuity from \(\mathcal G\) to the full regular set.

\subsection{Reciprocal times}

For \(s=-1/(4t)\), \(t\ne0\), and \(h\in\mathcal G\), we have
\begin{equation}\label{eq:reciprocal}
 D_t T(M_s h)=q(t;h)=I(M_t T(h)).
\end{equation}
The second equality follows from uniqueness for \(p_{T(h)}\). For
\(h\in\mathcal U\) the two outer expressions have the same domain
of regularity. Indeed, if \(M_s h\in\mathcal U\), the left side is
analytic near \(h\). The analytic diffeomorphism \(h\mapsto M_t T(h)\)
maps this neighborhood onto an open set. In the new variable the
left side extends \(I\) from a nonempty open subset of a ball about
\(M_t T(h)\), by the identity on \(\mathcal G\). After reflection,
Proposition~\ref{prop:obstruction} implies \(M_t T(h)\in\mathcal U\).
Conversely, if \(M_t T(h)\in\mathcal U\), apply this implication to
\(T(h)\) with \(s,t\) exchanged. It gives \(M_s\mathcal P h\in\mathcal U\)
by~\eqref{eq:square}, hence \(M_s h\in\mathcal U\) by reflection.
Neither exceptional set contains zero. This proves the reciprocal law,
and density gives equality of the outer expressions in~\eqref{eq:reciprocal}
on their common domain. By~\eqref{eq:factor}, \(q(t;h)=I(M_t T(h))\) on
the maximal lifespan, including \(t=0\) by inversion. Since \(I\) maps
\(\mathcal U\) onto itself, \(q(t;h)\in\mathcal U\) and \(T(q(t;h))=M_t T(h)\).
This proves Theorem~\ref{thm:generic}.\hfill\(\square\)

\paragraph{Separated profiles.}
For fixed profiles \(h_1,\ldots,h_n\) with \(\Sigma(h_j)=\varnothing\),
we consider sums of pairwise diverging translates, each multiplied by an
arbitrary phase \(e^{i(\theta+v\cdot X+\gamma d(X))}\). The profiles may,
for instance, be any finite collection of subthreshold data. All sufficiently
separated sums belong to \(\mathcal G\) with a uniform spacetime fourth norm
bound, even after an \(o_{L^2}(1)\) perturbation.

Each summand has the same \(\mathfrak B\) as the original profile, since
translation changes the quadratic phase only by an affine term and constant
phases act by conjugation. We denote by \(K_j\) the operator for the
corresponding summand after any further common multiplication by \(E_k M_s\).
Uniformly in all phases we have \(\|K_i K_j\|_{4\to4}=o(1)\) for \(i\ne j\).
Truncating the profiles to fixed disks costs at most a constant times their
\(L^2\) tails. If the translated disks are at distance \(R\), then \(K_j\)
applied to a unit vector is pointwise \(O(R^{-1})\) on the other disk by
H\"older's inequality on the source. The asserted decay follows from the
\(L^{4/3}\)-to-\(L^4\) bound for \(G\). Consequently
\[
 (1-K_1)\cdots(1-K_n)=1-\sum_{j=1}^n K_j+o(1)
\]
in operator norm for fixed \(n\). The product has a uniformly bounded inverse,
so a geometric series absorbs both the product error and the perturbation of
the sum. The spacetime bound follows from~\eqref{eq:norm-factor}. By compact
approximation the total mass tends to \(\sum_j N(h_j)\).

\subsection{The Schwartz topology and the free state}

\begin{proof}[Proof of Theorem~\ref{thm:sphere}]
Theorem~\ref{thm:factor} and the local theory identify precisely
the two-sided scattering set. Section~\ref{sec:avoid} gives the
asserted topology. No nonzero member of \(\mathcal A\) has
Schwartz modulus decay, so Theorem~\ref{thm:threshold} includes
the closed mass interval up to \(4\pi\) in this class.
Formula~\eqref{eq:factor} gives Schwartz regularity at each nonzero
regular time. At zero this is the initial hypothesis.
To estimate the error, use \(f=\mathcal F^{-1}T(h)\) and
\(s=-1/(4t)\). Equations~\eqref{eq:factor} and~\eqref{eq:free-profile}
give exactly
\[
 q(t)-S_t f=D_t\big(T(M_s h)-\mathcal F(M_s f)\big).
\]
The difference in parentheses is a smooth Schwartz path near
\(s=0\) vanishing there. It is \(O_h(|s|)\) in both \(L^2\) and
\(L^\infty\). Unitarity in \(L^2\) and the factor \(1/(2|t|)\)
in \(L^\infty\) give the rates. In particular no disk of fixed
radius retains positive mass. More generally, for an arbitrary
free \(L^2\) state this last assertion follows uniformly in the
center by approximation by Schwartz states and~\eqref{eq:propagator}.
A nonempty family of separated fixed-width lumps would retain
positive mass on some such disks.
\end{proof}

\section{The first singular slice for Schwartz data}\label{sec:slice}

\subsection{The singularity in physical coordinates}

For \(h\in\Sch\) the zeros of \(\Det_s(k)\) form a compact set by
Propositions~\ref{prop:regular} and~\ref{prop:positive}. The first slice
is the least nonpositive \(s\) forwards or the greatest nonnegative \(s\)
backwards, when such a zero exists.

\begin{proof}[Proof of the endpoint and mass assertions of Theorem~\ref{thm:atoms}]
By Theorem~\ref{thm:factor} and~\eqref{eq:minor}, \(q(t)=D_t(\Num_s/\Det_s)\)
at nonzero times before contact, with continuation up to the indicated
endpoint and scattering on a path free of zeros through \(s=0\).
Since \(M_s h\to M_{s_*}h\) in \(\Sch\), Theorem~\ref{thm:defect} gives
the spatial orders and~\eqref{eq:atomic-main} with \(g=\Treg(M_{s_*}h)\).
For finite \(t_*\ne0\), \(D_t\to D_{t_*}\) strongly and \(k\mapsto 2tLk\)
converges uniformly on compact sets. Pushing the tight measures forward gives
\[
 |q(t)|^2\,dX\ \rightharpoonup\
 |D_{t_*}g|^2\,dX+
 4\pi\sum_{a_0\in A_*}m_{a_0}\delta_{2t_* L a_0}.
\]
An atom excludes a strong \(L^2\) limit, which would imply \(L^1\)
convergence of densities. Thus extension fails and the fourth norm diverges
by Section~\ref{sec:flow}. At \(s_*=0\) the orbit exists throughout the
chosen half-line, but the atom excludes a strong profile limit and hence
scattering by~\eqref{eq:free-profile}. That identity still gives
\(D_t g=S_t\mathcal F^{-1}g+o_{L^2}(1)\).
\end{proof}

\subsection{An equivalent test on a bounded time interval}\label{sec:chart}

Even if \(h\notin\mathcal U\), choose \(b_0\) of the desired time sign
and sufficiently large modulus that \(g=M_{b_0/4}h\in\mathcal U\)
by Proposition~\ref{prop:regular}. Put \(p=T(g)\in\Sch\cap\mathcal U\),
\(B=1+b_0t>0\) and \(r=t/B\). For \(t\ne0\),
\[
 -1/(4r)=s-b_0/4,\qquad M_{-1/(4r)}g=M_s h,\qquad s=-1/(4t).
\]
Thus by the domain equality in Section~\ref{sec:generic}, \(M_r p\)
is regular exactly when \(M_s h\) is, including \(r=1/b_0\) at \(s=0\).
Along the chosen half-line \(dr/dt=B^{-2}\), so we
test for the first zero of \(\Det[M_r p]\) from \(0\) to \(1/b_0\).
Before contact,~\eqref{eq:factor} and the outer terms of~\eqref{eq:reciprocal}
give \(q(t)=D_t D_r^{-1}I(M_r p)\). By~\eqref{eq:Dt} the composition
takes \(f\) to \(B^{-1}e^{i b_0 d(X)/(4B)}f(X/B)\), since \(r/t=B^{-1}\)
and \(1/(4t)-r/(4t^2)=b_0/(4B)\). Hence
\begin{equation}\label{eq:bounded-chart}
 q(t,X)=\frac{e^{i b_0 d(X)/(4B)}}{B}
 \frac{\Num[M_r p](-X/B)}{\Det[M_r p](-X/B)} .
\end{equation}
At \(t=0\) inversion gives \(I(p)=g\), and the phase in~\eqref{eq:bounded-chart}
cancels that in \(g\). This formula extends smoothly in \(\Sch\) across
zero since \(p\) is regular and \(B>0\) nearby. Together with~\eqref{eq:factor}
it gives Schwartz persistence throughout the open lifespan.

At interior contact \(r_*\), \(t_*=r_* /(1-b_0r_*)\) and~\eqref{eq:weak-measure}
transports each atom at \(k\) to \(-B(t_*)k\). At the closed endpoint,
applying \(D_t^{-1}\) to \(B^{-1}e^{i b_0 d(X)/(4B)}g_0(-X/B)\) gives
\[
 2|r|e^{-ir d(\xi)}g_0(-2rL\xi)
 \ \longrightarrow\
 \frac{2}{|b_0|}e^{-i d(\xi)/b_0}g_0(-2L\xi/b_0)
\]
strongly for every \(g_0\in L^2\). The unitaries and their inverses
converge strongly by continuity of dilation and phase multiplication.
Thus strong convergence of the quotient is equivalent to scattering
by~\eqref{eq:free-profile}. With no earlier contact, continuity of \(T\)
gives this convergence at a regular endpoint and the atoms
in~\eqref{eq:weak-measure} exclude it at a singular one.

\section{Rational profiles at an arbitrary spatial order}\label{sec:profiles}

In \(k\) coordinates we use lower-case \(x\) for a profile
center and introduce the isometries
\[
 (\mathcal T_{x,\lambda}F)(k)=\lambda^{-1}F((k-x)/\lambda),
 \qquad x\in\Rtwo,\quad\lambda>0 .
\]
Two sequences of parameters are called separated if
\begin{equation}\label{eq:orthogonal}
 \frac{\lambda_j}{\lambda'_j}+\frac{\lambda'_j}{\lambda_j}
 +\frac{|x_j-x'_j|^2}{\lambda_j\lambda'_j}\longrightarrow\infty .
\end{equation}

\begin{proposition}[Finite extraction]\label{prop:tree}
Let \(h\in\Sch\), let \(s_j\) be regular times converging to the first
singular slice \(s_*\), and put \(g=\Treg(M_{s_*}h)\). There is a
subsequence with
\begin{equation}\label{eq:sum}
 T(M_{s_j}h)=g+\sum_{\nu=1}^{p}
    \mathcal T_{x_{\nu j},\lambda_{\nu j}}F_\nu+o_{L^2}(1).
\end{equation}
When \(s_j=-1/(4t_j)\) lies on the approach to first contact with
\(t_j\in J_{\max}(h)\), the left side of \eqref{eq:sum} equals
\(D_{t_j}^{-1}q(t_j)\).
Each \(\lambda_{\nu j}\to0\), \(x_{\nu j}\to a_0\in A_*\), and the
parameters are pairwise separated. Each profile is a nonzero bounded
rational function \(M/P\) of two real variables, up to its values
at finitely many points. For some \(1\le l\le m_{a_0}\), \(P\ge0\)
has top homogeneous term \(c|y|^{2l}\) with \(c>0\), and
\(\deg M\le2l-2\). Its mass is \(4\pi\) times a positive integer.
The integer sums for each \(a_0\) are exactly \(m_{a_0}\).
\end{proposition}

\begin{proof}
\emph{Choice of a center and scale.}
Start at a zero \(a_0\) of order \(2l\) with
\(D_j=\Det_{s_j}\), \(N_j=\Num_{s_j}\) and
\(H_j=|\mathcal F(M_{s_j}h)|^2\). In the recursive step \(D_j,N_j\)
are the functions obtained at the previous scale. In either case
\(D_j>0\), the two functions have smooth local limits, the first
term of the limiting denominator about the point in question is
\(c|k-a_0|^{d_0}\) with \(d_0=2l\), and
\begin{equation}\label{eq:node}
 \Delta\log D_j=|N_j/D_j|^2-H_j .
\end{equation}
The ratios have a common \(L^2\) bound. All local derivatives
of \(H_j\) are bounded.

Choose the nearby center \(x_j\) by
\(\nabla\Delta^{l-1}D_j(x_j)=0\). The derivative of this vector
equation for the limit at \(a_0\) is
\(2c\,4^{l-1}(l!)^2\) times the identity. Thus there is a unique
such center near \(a_0\) for all large \(j\) and \(x_j\to a_0\),
by the implicit function theorem with the denominator as parameter
in a local \(C^{2l}\) space. Set
\begin{equation}\label{eq:recursion}
 \begin{aligned}
 \delta_j&=\max_{|\beta|<d_0}
        |\partial^\beta D_j(x_j)|^{1/(d_0-|\beta|)},\\
 \widetilde D_j(y)&=\delta_j^{-d_0}D_j(x_j+\delta_j y),\\
 \widetilde N_j(y)&=\delta_j^{1-d_0}N_j(x_j+\delta_j y).
 \end{aligned}
\end{equation}
The term with \(\beta=0\) gives \(\delta_j>0\), and
\(\delta_j\to0\) by convergence. All rescaled lower derivatives
at zero have modulus at most one and some modulus is one. Taylor's
formula and a subsequence therefore give smooth local convergence
of \(\widetilde D_j\) to a nonnegative polynomial \(P\) with
top term \(c|y|^{d_0}\), a nonzero lower coefficient, and
\(\nabla\Delta^{l-1}P(0)=0\).

Every derivative of \(\widetilde N_j\) of order at least \(d_0\)
tends to zero locally. Its \(L^2\) norm on the unit disk stays
bounded since the denominator is bounded there and the ratio
transforms isometrically. Taylor expansion through degree \(d_0-1\)
and equivalence of norms on this polynomial space bound all lower
coefficients. After another subsequence
\(\widetilde N_j\to M\) smoothly on compact sets with
\(\deg M\le d_0-1\). The new source in~\eqref{eq:node} is
\(\delta_j^2 H_j(x_j+\delta_j y)\), tending smoothly to zero.
Consequently
\begin{equation}\label{eq:profile-curv}
 \Delta\log P=|M/P|^2\qquad\text{on }\{P>0\}.
\end{equation}

\emph{Children and mass balance.}
At any zero \(b_1\) of \(P\) the leading homogeneous term is a
positive multiple of \(|y-b_1|^{2l_{b_1}}\) by the angular convexity
argument of Theorem~\ref{thm:defect}. The zeros are isolated and
finite by the growth at infinity. Fatou's lemma away from the zeros
gives \(M/P\in L^2\). As in that theorem \(M\) must vanish to order
at least \(2l_{b_1}\) at each zero. At infinity the same sector
test forces \(\deg M\le d_0-2\) when \(M\ne0\). In particular
the ratio is bounded. Integration of~\eqref{eq:profile-curv} on a
large disk with the zero disks removed gives
\begin{equation}\label{eq:balance}
 \|M/P\|_2^2=4\pi\left(l-\sum_{b_1} l_{b_1}\right).
\end{equation}
The outer flux is \(4\pi l\), and each inner boundary subtracts
\(4\pi l_{b_1}\).

No child has order \(l\). Such a zero would force the entire
degree-\(d_0\) polynomial to be \(c|y-b_1|^{d_0}\).
The center condition forces \(b_1=0\), contradicting the surviving
lower coefficient. At every \(b_1\) repeat~\eqref{eq:recursion}
using \(\widetilde D_j,\widetilde N_j\), retaining the current
profile whenever \(M\ne0\). If \(M=0\), the children account for
all the mass. The strict decrease of positive orders and the sum
bound in~\eqref{eq:balance} give finite termination. Centers and
scales compose by
\((x,\lambda)(x',\lambda')=(x+\lambda x',\lambda\lambda')\).
A descendant has negligible relative scale. Two different branches
separate at their first distinct limiting centers. These facts imply
\eqref{eq:orthogonal}. There are finitely many extractions, so a
single subsequence suffices for all the zeros.

\emph{Strong remainder.}
The original profiles converge weakly to \(g\) by the global bound
and smooth convergence off finitely many points. In the coordinates
of each retained profile the original ratios converge weakly to
\(M/P\), by testing first on compact sets away from its zeros.
These test spaces are dense in \(L^2\). The transforms of two
separated fixed \(L^2\) profiles have inner product tending to
zero. For bounded compactly supported profiles this follows from
disjoint supports when scales are comparable and from the ratio
of the smaller to the larger scale otherwise. Approximation gives
the general case. Each concentrating term also converges weakly
to zero in the original coordinates. Expand the square of the
error in~\eqref{eq:sum}. The limit is
\[
 N(h)-\|g\|_2^2-\sum_\nu\|F_\nu\|_2^2=0
\]
by~\eqref{eq:defect} and telescoping~\eqref{eq:balance}.
Thus no intervening annulus carries a further defect.
\end{proof}

The extraction also implies convergence in distance along the full
approach. For every \(\epsilon>0\), all sufficiently close regular slices
admit a decomposition~\eqref{eq:sum} with error less than \(\epsilon\),
all scales less than \(\epsilon\), all centers within \(\epsilon\) of
their assigned zeros, and the quantity in~\eqref{eq:orthogonal} greater
than \(1/\epsilon\) for each pair. The integer sums are as stated. We may
even restrict the profiles to those obtained by the preceding procedure
for these data, since any violating sequence would have a subsequence
with all these properties. We make no claim of uniqueness of the limiting
list at a multiple zero. To return to physical coordinates we apply
\(D_t\) to every term. At a finite endpoint we may replace the quadratic
phase on each concentrating term by its value at the limiting center,
with an \(o_{L^2}(1)\) error by truncation in profile coordinates. At
infinity the full phase must initially be retained.

\section{Simple zeros and the time law of a lump}\label{sec:scale}

\subsection{Parameters without a subsequence}

When \(m_{a_0}=1\) we write \(c=c_{a_0}\). The spatial
Hessian at the zero is \(2c\) times the identity, so there
is a smooth local minimizer \(a(s)\) of \(\Det_s\) with
\(a(s_*)=a_0\). On the regular side we define
\begin{equation}\label{eq:simple-law}
 \mu(s)=\Det_s(a(s)),\qquad
 \lambda(s)=\sqrt{\mu(s)/c},\qquad
 \eta(s)=\frac{\Num_s(a(s))}{|\Num_s(a(s))|}.
\end{equation}
The last quotient is well defined sufficiently close to the
singular time. Indeed, multiplication of~\eqref{eq:curvature} by
\(\Det_s^2\) and continuity at the zeros give
\begin{equation}\label{eq:jet}
 |\Num_s|^2=\Det_s\Delta\Det_s-|\nabla\Det_s|^2+
             |\mathcal F(M_s h)|^2\Det_s^2 .
\end{equation}
Evaluating at the minimum, we obtain
\(\left|\Num_s(a(s))\right|^2/(4c\mu(s))\to1\). The limiting
numerator and its first spatial derivatives vanish at \(a_0\) by
Theorem~\ref{thm:defect}. Taylor expansion at the moving minimum
now yields, uniformly for \(y\) in bounded sets,
\begin{equation}\label{eq:full-lump}
 \lambda(s)T(M_s h)(a(s)+\lambda(s)y)
 -\frac{2\eta(s)}{1+|y|^2}\longrightarrow0 .
\end{equation}
Indeed, the rescaled denominator divided by \(c\lambda^2\) tends
to \(1+|y|^2\), while the numerator divided by \(c\lambda\)
differs from \(2\eta(s)\) by \(o(1)\).

The model lump has mass \(4\pi\), of which the disk \(|y|\le R\)
contains \(4\pi R^2/(1+R^2)\). With \(R\) fixed and large,
we apply~\eqref{eq:weak-measure} on a small fixed disk about
\(a_0\). The mass between the rescaled inner disk and this
outer disk is bounded in the limit by \(4\pi/(1+R^2)\) plus
the regular mass of the outer disk. The latter tends to zero
as the disk shrinks. The same bounds control the tail of the
model and the contribution of \(g\) on the small disk. Thus
the entire contribution of this atom to the strong expansion
is \(\eta(s)Q_{\lambda(s)}(\cdot-a(s))\) up to \(o_{L^2}(1)\)
along the full approach from the regular side. This holds
even for flat contact, without assuming a limit for the phase
\(\eta(s)\). This completes the proof of Theorem~\ref{thm:atoms}.
In physical coordinates the lump takes the form
\begin{equation}\label{eq:physical-lump}
 e^{i d(X)/(4t)}\eta(s)\,Q_{\rho(t)}(X-X_c(t)),\qquad
 X_c(t)=2tL a(s),\qquad \rho(t)=2|t|\lambda(s).
\end{equation}

\subsection{Spatial order versus temporal contact}

Since the minimum is smooth and nonnegative on both sides, either \(\mu\)
is flat or its first nonzero Taylor term is \(\kappa_0(s-s_*)^{2j}\) with
\(\kappa_0>0\) and \(j\ge1\). In the latter case~\eqref{eq:jet} shows that the
smooth complex function \(\Num_s(a(s))\) vanishes to order \(j\). Hence \(\eta\)
has one-sided limits. At a finite endpoint \(t_*\),
\[
 \rho(t)\sim 2|t_*|\sqrt{\kappa_0/c}
       \left(\frac{|t-t_*|}{4t_*^2}\right)^j .
\]
In the flat case the width is smaller than every positive power of
\(|t-t_*|\). Neither conclusion requires analyticity in time. In a sufficiently
small fixed neighborhood of the zero in profile coordinates, the peak
physical amplitude is asymptotic to \(2/\rho(t)\). Indeed, positivity of
the spatial Hessian implies \(\Det_s(k)\ge C^{-1}(\mu(s)+|k-a(s)|^2)\),
and~\eqref{eq:jet} yields \(|\Num_s|\le C\sqrt{\Det_s}\) in the
same neighborhood. Outside the ball of radius \(R\lambda\) about the
minimum the rescaled amplitude is \(O(1/R)\). Inside the ball the
assertion follows from~\eqref{eq:full-lump}.

If the joint Hessian in \((s,k)\) is positive definite, then
\(j=1\), since \(\mu''(s_*)\) is the Schur complement of the spatial
block. In this case, at \(s_*=0\) we have
\[
 \rho(t)\longrightarrow \tfrac12\sqrt{\kappa_0/c},\qquad
 X_c(t)=2tL a_0-\tfrac12 L a'(0)+o(1).
\]
The identity
\begin{equation}\label{eq:center-phase}
 \frac{d(X)}{4t}=a_0\cdot X-t d(a_0)
                  +\frac{d(X-2tL a_0)}{4t}
\end{equation}
shows that the last term tends to zero on bounded sets in the translated
coordinates. Truncation of the \(L^2\) tails and continuity of
translation and dilation now suffice. With \(X_{a_0}=-L a'(0)/2\) and
\(e^{i\gamma_{a_0}}\) the appropriate one-sided limit of \(\eta\),
we obtain~\eqref{eq:outgoing}. Each traveling term is itself an exact
solution by~\eqref{eq:traveler}. If instead \(j=2\) at \(s_*=0\), the
same spatial atom has width \(\rho(t)\sim\sqrt{\kappa_0/c}/(8|t|)\).
We next construct zeros with both types of contact and control
the remaining zeros of the family.

\section{Prescribing the local contact of a zero}\label{sec:reduction}

We place the distinguished slice at \(s=0\) and construct a compactly
supported potential there. We denote the potential by \(H\) and its
modulation by \(F=E_k M_s H\). All masses in the construction refer to
\(H\) in the original units of~\eqref{eq:ds}.

\subsection{Comparing the determinant with a reduced column}

At a base zero let \(d\) be the quaternionic kernel dimension of
\(1-\mathbf K_F\). Use the reduction of Section~\ref{sec:avoid} in the
complex coordinates of~\eqref{eq:block}. Both finite spaces have complex
dimension \(2d\). Choose paired bases under \(\Js\), kernel coordinates
\(\pi_0\) given by compact smooth tests, and a range complement with
inclusion \(\iota\) given by compact smooth columns. Indeed, testing
separates the kernel and test columns span the quotient by density.
Pairing with \(\Js\) and normalizing the resulting bases gives equivariant
splittings. By~\eqref{eq:adjoint} the range annihilators \(V_F^\dagger v\)
decay rapidly, hence extend to \(\mathcal Y^2\) and annihilate the range
there by density. Since the kernels agree and both indices are zero,
the splittings work on both spaces. The reduced matrices \(S\) agree
nearby as well. The complementary equation with \(L^4\) data has its
weighted solution in \(L^4\), since \(\mathbf K_F:\mathcal Y^2\to L^4\)
and the finite-dimensional corrections take values in \(L^4\).

For \(d=1\), in bases \(U,\Js U\) and the paired range complement, \(S\) is
\begin{equation}\label{eq:beta}
 \begin{pmatrix}\beta_1&-\bar\beta_2\\
                 \beta_2&\bar\beta_1\end{pmatrix},
 \qquad \beta=(\beta_1,\beta_2)^t\in\Ctwo .
\end{equation}
Both singular values equal \(|\beta|\). The \(L^4\) reduction defines a
real analytic column \(\beta^0\) near the base potential in \(L^2\).
Write \(\beta(H,k,s)=\beta^0(E_k M_s H)\).

\begin{lemma}[Local determinant comparison]\label{lem:compare}
On every smooth finite-dimensional family of Schwartz potentials
through this point,
\[
 \Det[H](k)\asymp|\beta(H,k,0)|^2 .
\]
Here and below \(\asymp\) means two inequalities with fixed positive
constants on a neighborhood. The same statement holds for
\(\Det[M_s H](k)\) with the full column \(\beta(H,k,s)\).
A spatial derivative of rank two gives spatial order two, and a
joint derivative of rank three gives a positive definite joint Hessian.
\end{lemma}
\begin{proof}
We give the determinant identity for general \(d\). Allow
\(\mathcal L=\Lambda(1-\mathbf K_F)\) with \(\Lambda\) smooth, invertible on
both spaces and commuting with \(\Js\) (initially \(\Lambda=I\)).
Assume the complementary block is invertible and the reductions agree.
Identify the paired coordinate spaces. On \(\mathcal Y^2\) elimination gives
\[
 \mathcal A_F=(1-B_F)\oplus 1=R_1\mathcal L R_2,\qquad
 R_1=\begin{pmatrix}1&C_F\\0&1\end{pmatrix}\Lambda^{-1},\quad
 R_2=\begin{pmatrix}1&0\\-\bar C_F&1\end{pmatrix}.
\]
Adding \(\iota\pi_0\) to \(\mathcal L\) changes only the reduced block,
from \(S\) to \(I+S\). Since \(S=0\) at the base zero,
\(\mathcal A_+=R_1(\mathcal L+\iota\pi_0)R_2\) is invertible nearby.
Solving with right side \(\iota c\) eliminates the complementary variable,
so \(\pi_0 R_2\mathcal A_+^{-1}R_1\iota=(I+S)^{-1}\). Factor
\(\mathcal A_F=\mathcal A_+(1-W)\) with
\(W=\mathcal A_+^{-1}R_1\iota\pi_0 R_2\). With
\(u=\det\nolimits_2\mathcal A_+\,e^{\tr(\mathcal A_+ W)}\),~\eqref{eq:det-product} gives
\begin{equation}\label{eq:schur}
 \Det[M_s H](k)=u\,\det(I-(I+S)^{-1})
              =u\,\frac{\det S}{\det(I+S)} .
\end{equation}
Indeed, writing \(W=AB\) through the coordinate space, eliminate either
diagonal of \(\left(\begin{smallmatrix}I&A\\ B&I\end{smallmatrix}\right)\)
on \(\operatorname{ran} A\oplus\mathbb C^{2d}\) to get
\(\det(1-W)=\det(I-BA)\).
Here \(\mathcal A_+-1\) differs from \((-B_F)\oplus0\) by finite rank,
and \(W\) has finite rank. Thus \(u\) is smooth and nonvanishing without
any ideal hypothesis on \(R_1,R_2\). All \(2d\) rows of \(S\) vanish
at the base, so the spatial order is at least \(2d\). For \(d=1\),
\(\det S=|\beta_1|^2+|\beta_2|^2\). Taking absolute values gives equality
up to a smooth positive factor even on tangent families. The Hessian at
the zero is twice this factor times the Gram matrix of the real derivative
of \(\beta\), giving both rank assertions.
\end{proof}

\paragraph{Differentiating the column.}
At any nearby zero for \(d=1\), let \(U\) be the lifted first kernel
vector. Project onto the paired output coordinates along the image of the
domain complement under \(\mathcal L\). This image is the full range
since \(S=0\). The projection varies continuously by the complementary
inverse. Its rows composed with \(\Lambda\) are annihilators
\(\eta,\Js\eta\) of \(1-\mathbf K_F\). A derivative of the lift contributes
in the range and a derivative of \(\Lambda\) acts on a zero residual.
Thus we may freeze \(\Lambda\) when differentiating. For a variation \(h\)
of \(F\), with \(v=\mathbf G^\dagger\eta\),
\begin{equation}\label{eq:column}
 d\beta^0_F(h)=
 \big(\langle v,-V_h U\rangle_{\mathbb C},
        \langle\Js v,-V_h U\rangle_{\mathbb C}\big)^t .
\end{equation}
For unrestricted variations this is onto by~\eqref{eq:onto}.

\subsection{A compact potential just above the first mass}

We choose a smooth nondecreasing function \(\alpha(r)\) equal
to \(\arctan r\) up to \(R\) and to \(\pi/2\) beyond \(2R\). For
instance, we may subtract \((\pi/2-\arctan r)\chi_0(r/R)\) from
\(\pi/2\), with a smooth nonincreasing cutoff from one to zero
on \([1,2]\). In polar coordinates we put
\begin{equation}\label{eq:compact-model}
 \begin{aligned}
 H_\circ(r)&=\alpha'(r)+\sin\alpha(r)\cos\alpha(r)/r,\\
 l(r)&=\exp\left(-\int_0^r\sin^2\alpha(v)\,\frac{dv}{v}\right),\\
 f&=l\cos\alpha,\qquad g=-e^{i\theta}l\sin\alpha,\qquad U=(f,g)^t .
 \end{aligned}
\end{equation}
Then \(H_\circ\in C_c^\infty\) is real. From
\(a=e^{i\theta}(\partial_r+i r^{-1}\partial_\theta)\) and its
conjugate we obtain \(af=H_\circ g,\ bg=-H_\circ f\). In the
exterior, \(f=0,\ g=-c_0 e^{i\theta}/r\) with \(c_0>0\), so
\(U\in L^4\). On the inner disk \(H_\circ=Q\), while on the
transition annulus \(H_\circ=O(R^{-2})\). It follows that
\(N(H_\circ)\to4\pi\) from above, with strict inequality by
Proposition~\ref{prop:dirac} and compact support. We fix \(R\)
sufficiently large that \(N(H_\circ)<8\pi\).

By~\eqref{eq:schur} a quaternionic kernel of dimension \(d\) costs at
least \(4\pi d\) in~\eqref{eq:defect}. Thus at \(H_\circ\) the kernel is
a quaternionic line, \(k=0\) is the only zero at \(s=0\), and its order is two.

Independently, for any nonzero mode \(P=\Psi(f,g)\) of a smooth compactly
supported \(F\),~\eqref{eq:log-reg} holds off the zeros of \(P\) with
equality at \(\epsilon=0\). At a finite zero of order \(j\), the leading
homogeneous term is holomorphic by \(aP=FJP\) and Taylor expansion.
Finiteness of the order follows from the local matrix factorization in
Section~\ref{sec:avoid}. At infinity the convergent exterior expansion
begins with a term of order \(z^{-n}\) for some \(n\ge1\). There are
therefore only finitely many zeros. Integration of the logarithmic identity
with small disks about the zeros removed gives
\begin{equation}\label{eq:mode-flux}
 \|F\|_2^2=4\pi\Big(n+\sum j\Big)+
   \int\frac{|(1-\Pi_P)bP|^2}{|P|^2}.
\end{equation}
The flux at the outer boundary is \(-4\pi n\) and the inner
fluxes are \(-4\pi j\). In particular below \(8\pi\) every nonzero mode
is nowhere vanishing and has a nonzero first exterior coefficient.

Since \(H_\circ\) is real, we may take \(v=\bar U\) in~\eqref{eq:adjoint}.
The functional \(V_{H_\circ}^\dagger v\) is nonzero, and in
these coordinates~\eqref{eq:column} becomes
\begin{equation}\label{eq:radial-rows}
 B_1(h)=\int f g(\bar h-h),\qquad
 B_2(h)=\int (|g|^2 h+|f|^2\bar h).
\end{equation}
For \(h=-i(\delta k\cdot X)H_\circ\), the first row is a nonzero
imaginary constant times \(\delta k_1+i\delta k_2\), since
\(\int_0^\infty f l\sin\alpha\,H_\circ r^2\,dr>0\).
The second row vanishes by angular integration. For
\(h=-i d(X)H_\circ\) both rows vanish, since
\(d(X)=r^2\cos(2\theta)\).

\subsection{Changing the first two time derivatives}\label{sec:jets}

By the implicit function theorem the two real equations
\(\beta_1(H,k,s)=0\) determine \(k=y(H,s)\) near the base
point. We write \(\gamma(H,s)=\beta_2(H,y(H,s),s)\). All the
derivatives below may be taken on smooth finite-dimensional
families in Schwartz space. At the radial point \(y_s=0\) and
\(\gamma_s=0\). The inverse bound for the first spatial row and
the local Lipschitz bound for the second give
\begin{equation}\label{eq:contact}
 \Det[M_s H](k)\asymp |k-y(H,s)|^2+|\gamma(H,s)|^2 .
\end{equation}
Indeed \(|\beta_1|\asymp |k-y|\) by integrating its derivative near a
fixed invertible matrix, and \(|\beta_2-\gamma|\le C|k-y|\). Evaluating
at \(y\) for the upper bound gives \(\Det[M_s H](a(s))\asymp|\gamma|^2\)
at the spatial minimum of Section~\ref{sec:scale}. The row zero \(y(H,s)\)
need not be that minimizer.

\begin{lemma}[Independent variations]\label{lem:jets}
At \(H_\circ\) the map
\begin{equation}\label{eq:jet-map}
 H\longmapsto
  \big(\beta(H,0,0),\gamma_s(H,0),\gamma_{ss}(H,0)\big)
  \in\Ctwo\times\mathbb C\times\mathbb C
\end{equation}
has surjective real differential on smooth compact variations.
\end{lemma}
\begin{proof}
The first four real coordinates are onto by~\eqref{eq:column}.
Choose a nonzero nonnegative \(\psi\in C_c^\infty((1,2))\) and
use, for \(j=1,2\) and \(e\in\{1,i\}\),
\[
 h_{j,M}=M^{-1}\psi(r/M)\cos(2j\theta)e,\qquad M>2R .
\]
The \(L^2\) norms stay bounded, and both rows in~\eqref{eq:radial-rows}
vanish. We claim
\begin{equation}\label{eq:shell-jet}
 d_H\partial_s^j\gamma(H_\circ,0)[h_{j,M}]
 = B_2\big((-i d)^j h_{j,M}\big)+O(M^{2j-2}).
\end{equation}
Indeed along \(k=y(H_\circ,s)\), implicit differentiation in \(H\)
gives the second row of
\[
 d\beta^0_{E_k M_s H_\circ}\big[E_k M_s h_{j,M}\big]
\]
minus \((\partial_k\beta_2)(\partial_k\beta_1)^{-1}\) applied to
its first row, in real coordinates. The operator coefficients and
their first two \(s\)-derivatives are bounded independently of
\(M\) on \(L^2\), and the subtracting matrix vanishes at zero.
There \(y_s=0\), so differentiating the multiplier once gives
\(-i d\), twice gives \((-i d)^2-i y_{ss}\cdot X\).
All lower terms have the claimed bounds by the \(L^2\) norm
on the annulus. This proves~\eqref{eq:shell-jet}. For \(h_{2,M}\)
the first derivative is \(O(1)\) since \(B_2(-i d h_{2,M})=0\).

The main term is a nonzero real constant times
\((-i)^j e M^{2j-1}\), since \(|g|^2=c_0^2/r^2\) there and
\(\int_0^{2\pi}\cos^j(2\theta)\cos(2j\theta)\,d\theta=\pi/2^{j-1}\).
Divide the \(j=2\) images by \(M^3\) and pass to the limit.
They span the final complex coordinate alone. The image is a
linear subspace of a finite-dimensional space and therefore closed.
Modulo that coordinate, divide the \(j=1\) images by \(M\) to span
the middle complex coordinate. This proves surjectivity.
\end{proof}

On the span of finitely many compactly supported directions
realizing this differential, the submersion theorem allows us to
retain \(\beta(H,0,0)=0\) and arrange either
\begin{equation}\label{eq:two-contacts}
 \gamma_s(H,0)\ne0,\qquad\text{or}\qquad
 \gamma_s(H,0)=0,\quad\gamma_{ss}(H,0)\ne0 .
\end{equation}
Both choices are possible arbitrarily close to \(H_\circ\) with mass in
\((4\pi,8\pi)\). In the first case the full derivative has rank three, so
the joint Hessian is positive definite. In the second,~\eqref{eq:contact}
implies \(\mu(s)\asymp s^4\), so by smoothness the leading term
is quartic with strictly positive coefficient. In either case the
mass bound makes \(k=0\) the only zero at \(s=0\). All sufficiently
small nonzero \(s\) are regular by~\eqref{eq:contact}, compactness
and the uniform bound at large parameters.

\section{Exterior moments and several simultaneous zeros}\label{sec:multiple}

To control zeros in the opposite time direction we shall need independent
variations at other frequencies. We obtain them by imposing a condition
on the exterior expansion of each mode.

\subsection{Two independent exterior coefficients}\label{sec:exterior}

For a compactly supported coefficient with a single quaternionic
kernel line at the prescribed center, we write
\[
 P=\Psi U=\sum_{j\ge1}p_j z^{-j}
 \quad\text{outside a disk containing the support}.
\]
We require \(p_1,p_3\) to be linearly independent over the complex
numbers. In particular, the holomorphic line spanned by \(P\) varies in the
exterior. Replacing the kernel generator \(U\) by \(cU+d_1\Js U\) acts on
\(P\) by a constant nonsingular complex matrix whenever \((c,d_1)\ne0\),
so the condition is intrinsic. The coefficients are moments of compactly
supported sources. Since the block reduction gives a continuous choice
of generator, independence is open under smooth variations with common
compact support that preserve the kernel.

\begin{lemma}\label{lem:exterior}
Both choices in~\eqref{eq:two-contacts} can be made with independent
exterior coefficients and mass arbitrarily close to \(4\pi\) from
above. For the second choice, the two real rows of
\(L_0=d_H\gamma(H,0)\) can also be required to have the following
property. In the pairing \(\operatorname{Re}\int\bar F h\) on
exterior variations \(h\), every nonzero real combination has a
density \(F\) with a nonvanishing coefficient of order \(r^{-2}\).
\end{lemma}
\begin{proof}
At \(H_\circ\) keep \(\beta(H,0,0)=0,\ \gamma_s(H,0)=0\).
For \(M\) large use the exterior variation
\[
 h_M=M^{-1}\psi(r/M)e^{-3i\theta}.
\]
Its column derivative vanishes by~\eqref{eq:radial-rows}.
Its \(\gamma_s\) derivative is bounded independently of \(M\)
by the proof of~\eqref{eq:shell-jet}, because \(B_2(-i d h_M)=0\).
By Lemma~\ref{lem:jets} add a bounded combination of fixed compact
directions to make this derivative zero too while retaining zero
column derivative. Write \(h\) for the corrected variation.
The implicit function theorem in the finite span of these directions
and a right inverse for the constraints gives a curve on which both
constraints hold exactly and whose derivative is \(h\).

Normalize the kernel generator by its fixed domain projection.
Its derivative \(U'=(f',g')^t\) along the curve has uniformly
bounded \(L^4\) norm by the complementary inverse and the uniform
bound on \(\|h\|_2\). At the radial point \(P=(0,-c_0/z)^t\)
on the exterior. The derivative of the coefficient of \(z^{-3}\)
in its first component is
\[
 \frac1{2\pi}\int z^2(hg+H_\circ g')\,dX .
\]
The fixed-support correction and the term with \(g'\) are \(O(1)\)
by H\"older. In the annulus \(g=-c_0 e^{i\theta}/r\), so the term
with \(h_M\) is a nonzero constant times \(M^2\), since the three
angular powers sum to zero. Thus \(p_1\wedge p_3\) has nonzero
derivative. Fix such an \(M\) and move an arbitrarily small
nonzero distance along this curve. Surjectivity in~\eqref{eq:jet-map}
persists. We can therefore choose either contact in~\eqref{eq:two-contacts}
without losing the exterior property.

For the extra assertion, \(L_0=B_2\) at the radial point, as
\(\partial_k\beta_2=0\) there. Its two exterior coefficient rows
are those of integration against \(c_0^2/r^2\) on complex tests.
No nonzero real combination kills the leading coefficient.
At nearby zeros the rows of~\eqref{eq:column} use continuously varying
direct and adjoint columns. Their first exterior coefficients are moments
of compact sources, continuous by H\"older on the support fixed after
choosing \(M\). The spatial elimination in \(L_0\) is continuous as well.
Injectivity of the leading coefficient on the real row space therefore
persists by compactness of its unit circle.
\end{proof}

\subsection{Separation in the modulation variable}

Fix \(n\ge1,\ m>4\pi n\). Choose the transverse model \(H_{\rm tr}\)
of Lemma~\ref{lem:exterior} with \(nN(H_{\rm tr})<m\). Take four test
directions \(A_0 d\), \(d\in\mathbb R^4\), making the column derivative
in \(d\) invertible at zero. Choose \(u_1\in C_c^\infty\)
with \(0<N(u_1)<4\pi\) and \(J_0\) so large that
\(nN(H_{\rm tr})+J_0N(u_1)>m\). For distinct \(c_j\in\Rtwo\) set
\begin{equation}\label{eq:superposition}
 H_K=\sum_{j=1}^n E_{-Kc_j}(H_{\rm tr}+A_0 d_j)
       +\sum_{j=n+1}^{n+J_0} E_{-Kc_j}\theta u_1,\qquad 0\le\theta\le1 .
\end{equation}
We solve for \(d_j\to0\) uniformly in \(\theta\). Near \(k=Kc_l+v\)
write \(\mathbf K_{E_k M_s H_K}=B_0+B_f\) with \(B_0\) the \(l\)-th term.
On bounded closed parameter sets in \(v,s,d_j,\theta\), each off-diagonal
block is a compact Cauchy operator with amplitude, followed on its right
by multiplication by \(E_{\pm K(c_l-c_j)}\). The compact factors and their
first derivatives range over norm-compact families on \(L^4\), since
differentiation inserts only fixed polynomial weights or fixed directions
on the common support. Thus~\eqref{eq:compact-product} gives
\begin{equation}\label{eq:decoupling}
 B_f^2\longrightarrow0,\qquad B_f B_0\longrightarrow0
\end{equation}
in operator norm with first derivatives, uniformly in these parameters.
The multiplier between the compact factors comes from the left term
\(j\ne l\), regardless of the rightmost multiplier.

Factoring \(1-B_f^2\) gives a uniform bound for \((1-B_f)^{-1}\). Hence
\begin{equation}\label{eq:precondition}
 (1-B_f)^{-1}(1-B_f-B_0)
 =1-(1-B_f)^{-1}B_0\ \longrightarrow\ 1-B_0
\end{equation}
in \(C^1\) operator norm by~\eqref{eq:decoupling}. For fixed large \(K\),
\(1-B_f\) commutes with \(\Js\) and is invertible on \(\mathcal Y^2\)
by compactness and kernel equivalence. Near the single model the complementary
block stays invertible on \(L^4\). On the weighted complements it has index
zero, since the removed dimensions agree and the perturbation is compact.
By \((1-B_f)^{-1}B_0=B_0+B_f(1-B_f)^{-1}B_0\) this perturbation maps into
\(L^4\), as do the finite-rank corrections. Thus all weighted solutions with
\(L^4\) data, including null vectors, belong to \(L^4\). This gives weighted
invertibility of the block and identical reductions for Lemma~\ref{lem:compare}.

At the first \(n\) centers \(v=s=0\), the simultaneous column map
converges in \(C^1\) to the product of the single column maps, with
invertible derivative \(D_*\) at zero. Subtract \(D_*^{-1}\) times the
column map from the coefficient vector. On a small fixed ball the
result has derivative norm below \(1/2\) for large \(K\), and its value
at zero tends uniformly to zero. Contraction gives solutions
\(d(K,\theta)\to0\) uniformly and continuously in \(\theta\).
The coefficient derivative retains full rank and the derivative in
\((v,s)\) has rank three at each prescribed center.

At \(s=0\) these are all the zeros. Near each prescribed center project
onto two independent spatial rows. The derivative stays uniformly close
to a fixed invertible matrix, so integration along segments gives injectivity.
On the rest of any fixed disk in \(v\),~\eqref{eq:precondition} and uniform
inversion for the limiting regular problem exclude zeros. At the additional
centers this holds on the entire disk by \(N(\theta u_1)<4\pi\).
When every \(|k-Kc_j|\) exceeds a sufficiently large constant, the square
of the full operator is small by~\eqref{eq:compact-product} term by term.
This covers the plane uniformly in \(\theta\). For fixed large \(K\),
rank three gives local isolation in \((v,s)\) by projection onto three
rows. Compactness away from these neighborhoods and the large-parameter
bound exclude all zeros for sufficiently small nonzero \(|s|\).

\subsection{Exact mass and persistence of exterior moments}

The cross terms in the squared norm tend to zero uniformly by the
Riemann--Lebesgue lemma on the finitely many products of fixed amplitudes.
Since \(d(K,\theta)\to0\) uniformly,
\[
 N(H_K)=nN(H_{\rm tr})+J_0\theta^2 N(u_1)+o(1).
\]
For each large \(K\) the endpoint masses straddle \(m\), so continuity
gives an exact solution. By~\eqref{eq:precondition} the normalized kernel
generators converge in \(L^4\) to the generator for \(H_{\rm tr}\).
In the moments of orders one and three, replacing each generator by its
limit costs \(o(1)\) by H\"older on the common compact support. The other
packets paired with that limit contribute \(o(1)\) by Riemann--Lebesgue.
Both errors are uniform in \(\theta\), preserving exterior independence at
all \(n\) transverse zeros for the chosen mass.

\section{Avoiding other zeros and realizing both time directions}\label{sec:global}

\subsection{Constraints at the distinguished centers}

Let \(H\) be the transverse potential of Section~\ref{sec:multiple} or
the quadratic-contact potential of Lemma~\ref{lem:exterior}. At every
prescribed center \(k_l\), independence of \(p_1,p_3\) makes the exterior
line nonconstant. For quadratic contact we also have independence of the
two leading \(r^{-2}\) rows of \(L_0\). In the transverse case the constraints are the
four real column equations at each \((k_l,0)\) and the mass condition
\(N(H)=m\). In the second case we impose the four column equations
at \((0,0)\) and the two real equations \(\gamma_s(H,0)=0\). Here it
suffices to keep the mass in \((4\pi,8\pi)\). We shall vary the potential
in the common tangent space of the constraints.

For the transverse constraints freeze the invertible left factor
of~\eqref{eq:precondition} at each prescribed pair. This preserves the
derivative there by Section~\ref{sec:reduction}.
By~\eqref{eq:column} and~\eqref{eq:wedge-pair} every nonzero real combination
of the four column rows at \(k_l\) has density
\begin{equation}\label{eq:exterior-density}
 F_l=E_{-k_l}(P\wedge Y),\qquad P=\Psi U,\quad Y=\Psi v
\end{equation}
for a nonzero adjoint column \(v\).

In the exterior, \(P\) is holomorphic and \(Y\) antiholomorphic.
Their wedge cannot vanish identically there. Otherwise
the ratio argument of Lemma~\ref{lem:tangent} would make
their common line constant on a disk, hence throughout
the exterior by continuation, contrary to the independence
of \(p_1,p_3\). Each wedge has a convergent expansion
in inverse powers of \(r\) with trigonometric polynomial
coefficients, starting at order at least two.

For quadratic contact there are also two time derivative
rows. As in the proof of~\eqref{eq:shell-jet},
at the chosen potential we have
\begin{equation}\label{eq:badrow}
 d_H\gamma_s(H,0)[h]=
 L_0\big((-i d(X)-i y_s(H,0)\cdot X)h\big)+L_1(h),
\end{equation}
where \(L_1\) is bounded on \(L^2\). Differentiating the
operator coefficients after elimination gives \(L_1\), while
differentiating the phase gives the displayed \(L_0\) term. By
Lemma~\ref{lem:exterior}, in every nonzero real combination of
these rows the quadratic term gives a nonvanishing leading angular
coefficient of order \(r^0\) in the exterior. Indeed, multiplication
by \(-i\) rotates the complex test function, and multiplication
by \(\cos(2\theta)\) cannot annihilate a nonzero trigonometric
polynomial. The remaining explicit terms are \(O(r^{-1})\) there.
The leading term with these errors is not square integrable in the
exterior. The density of \(L_1\) belongs to \(L^2\), as do all the
column densities. Thus no linear dependence can involve a nonzero
combination of the two \(\gamma_s\) rows.

\begin{lemma}[Separation of exterior phases]\label{lem:separate}
Let \((k_l,s_l)\) be finitely many distinct real parameter pairs.
Suppose each \(A_l\) has a convergent expansion at infinity in
\(r^{-1}\) with trigonometric polynomial coefficients, as for the
wedges above. If
\[
 \sum_l E_{-k_l} M_{-s_l} A_l=0
\]
on the exterior, each expansion vanishes.
\end{lemma}
\begin{proof}
If some coefficient is nonzero take the least order among all such
coefficients and choose one nonzero coefficient at that order.
Choose a ray avoiding its angular zeros and the finitely many
directions along which two phase polynomials would have identical
linear and quadratic coefficients. This is possible since the
differences have the form
\(r(k_l-k_j)\cdot(\cos\theta,\sin\theta)
 +(s_l-s_j)r^2\cos(2\theta)\).
Multiply by the selected power of \(r\), remove the chosen phase,
and average over \(R<r<2R\). Each different phase has average
tending to zero, by direct integration for a linear phase and one
integration by parts for a quadratic phase for large \(R\).
The remainders are \(O(R^{-1})\). The chosen coefficient would
vanish, a contradiction.
\end{proof}

\subsection{Surjectivity at every unwanted zero}

The constraint rows are independent. In any relation the extra time
rows, when present, drop out by~\eqref{eq:badrow}. The mass row vanishes
on exterior tests by compact support. Lemma~\ref{lem:separate} and the
nonvanishing of each prescribed wedge then eliminate the column rows.
The mass row itself, when present, is nonzero.

At any other pair \((k,s)\) admitting a kernel, we fix an arbitrary
nonzero kernel vector. If surjectivity in~\eqref{eq:onto} failed
for the allowed compactly supported variations, a nonzero adjoint
functional would give a pairing vanishing on the common tangent
space of the constraints. By finite-dimensional linear algebra
this pairing would be a real combination of the constraint rows
on all compactly supported variations. Its exterior density is
\(E_{-k}M_{-s}(P\wedge Y)\), with the mode and adjoint taken at
the new pair. Since this density belongs to \(L^2\), the time rows
again drop out. By Lemma~\ref{lem:separate}, all prescribed column
coefficients must vanish, since the new phase differs from every
prescribed phase. No nonvanishing assumption on the new wedge
is needed in the exterior. The remaining relation contradicts
either~\eqref{eq:onto} or Lemma~\ref{lem:tangent}, since \(E_k M_s\)
preserves the mass pairing. We thus have surjectivity at every other
zero, regardless of the dimension of the kernel.

We now isolate the prescribed pairs in small disjoint balls
in the three real parameters. For constrained perturbations
sufficiently small in the Schwartz topology, the parameter
derivatives remain uniformly close to their original values on these
balls. In the transverse case we project onto three independent
real rows. The projected derivative stays uniformly close to a
fixed invertible matrix, so integration along segments from the
prescribed zero excludes any other zero in the ball. In the case
of quadratic contact we solve the two spatial equations and use
\(\gamma(H,0)=\gamma_s(H,0)=0\). After a choice of sign, a fixed
real projection of \(\gamma_{ss}\) remains strictly positive locally.
Two integrations exclude zeros for small \(s\ne0\). At \(s=0\) the
spatial equations have a unique local zero.

Apply constrained avoidance in Section~\ref{sec:incidence} with \(p=3\)
outside these balls. Independence gives the required right inverse on
test directions. The time derivatives in~\eqref{eq:badrow} are smooth on
each finite test family by the spatial implicit function theorem, which
is all the regularity needed. We obtain \(\hp\in C_c^\infty\) with
\begin{equation}\label{eq:only}
 \{(k,s):\Det[M_s\hp](k)=0\}=\{(k_l,0):1\le l\le n\}
\end{equation}
in the transverse case, or just \(\{(0,0)\}\) in the
quadratic-contact case. All specified rank and contact conditions
persist.

\subsection{Global orbits, simultaneous singularities and the obstruction}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:realize}]
By~\eqref{eq:only}, \(\Sigma(\hp)=\{0\}\). Theorem~\ref{thm:factor}
gives a single global solution with strong trace \(\hp\) and locally
finite fourth norm across zero. At \(+\infty\) and \(-\infty\) the
parameter approaches zero from below and above, respectively. In the
transverse case Section~\ref{sec:scale} gives~\eqref{eq:outgoing} at both
ends, with separate one-sided phase limits and the prescribed mass \(m\).

For simultaneous finite-time blow-up choose \(s_*<0\) and instead
take
\[
 h=M_{-s_*}\hp .
\]
Since \(M_s h=M_{s-s_*}\hp\), the only exceptional slice is
\(s=s_*\). The mass is unchanged. At \(t_*=-1/(4s_*)>0\)
the \(n\) centers are \(2t_* L k_l\), all distinct, with simple
atoms and linear collapse scales. Taking \(s_*>0\) gives the
corresponding backward example.

Finally use the single quadratic-contact \(\hp\) itself. Its
global orbit has width \(\rho(t)\asymp |t|^{-1}\) at both
infinities. On the disk of actual width about its moving center,
\begin{equation}\label{eq:half-mass}
 \int_{|X-X_c(t)|\le\rho(t)} |q(t,X)|^2\,dX
 \longrightarrow 2\pi \qquad(t\to\pm\infty).
\end{equation}
This follows from~\eqref{eq:full-lump} by radial integration on the unit
disk. Every finite sum of fixed-width traveling lumps is uniformly bounded
and hence has vanishing mass on these shrinking disks. Free radiation,
including the regular part up to \(o_{L^2}(1)\), has vanishing mass there
by the uniform disk estimate in the proof of Theorem~\ref{thm:sphere}.
The triangle inequality contradicts~\eqref{eq:half-mass} for any such
resolution at either end.
\end{proof}

\section{Compactness at the first lump mass}\label{sec:compact}

\subsection{Uniform bounds and divergence}

\begin{proof}[Proof of Theorem~\ref{thm:compact}]
Under the two bounds in Theorem~\ref{thm:compact},~\eqref{eq:gap}
and~\eqref{eq:inverse-bound} give \(\mathfrak B(h)\le c_\delta^{-1}\).
Theorem~\ref{thm:factor} and~\eqref{eq:norm-factor} give the uniform
spacetime bound and the common free state. Under the limsup hypothesis,
any subsequence at distance at least \(\delta>0\) from \(\mathcal A\)
eventually satisfies those bounds, proving the forward implication.

Conversely, since \(Z_*=\infty\) on \(\mathcal A\),
\eqref{eq:stability} gives at \emph{every} mass
\[
 \dist_2(h,\mathcal A)\ge\dist_2(h,L^2\setminus\mathcal G)
 \ge c\exp(-C Z_*(h)^4)
 \qquad\text{if }Z_*(h)<\infty .
\]
This proves the reverse implication, including sequences interspersed
with exceptional data.
\end{proof}

The distance condition implies \(N(q_{0j})\to4\pi\) and
strong convergence to \(Q\) once we undo the parameters of the
approximating slices by \(L^2\) isometries. In fact, whenever
\(\Sigma(h)=\varnothing\) we have the exact invariance
\[
 Z_*(M_r h)= Z_*(h)=Z_*(I(h))\qquad(r\in\mathbb R).
\]
Indeed, \(p_{M_r h}(s)=p_h(s+r)\), and~\eqref{eq:norm-factor}
applies to both profiles. The first equality holds at every
mass even if \(\Sigma(h)\ne\varnothing\), since in that case
\(\Sigma(M_r h)=\Sigma(h)-r\) and both norms are infinite.

\subsection{An invariant norm in space and frequency}

On \(\mathcal U\) we define
\[
 J_4(q)=\|(u_q-1,w_q)\|_{L^4_{X,k}(\mathbb C^2)}.
\]
We have \(J_4(q)\le C B(q)\|q\|_2\) by~\eqref{eq:free-fields}. This norm is invariant
under constant phase changes, translations, modulations, reflection \(\mathcal P\)
and scaling \(q(X)\mapsto\lambda q(\lambda X)\). The argument is the same as
for~\eqref{eq:covariance}. For scaling, the change of variables \((X,k)\mapsto(\lambda
X,k/\lambda)\) has unit Jacobian. By homogeneity of \(G\) the scaled
pair is the original pair in these variables. For the homogeneous
operator the conjugating isometry on \(L^4_X\) includes the factor
\(\lambda^{1/2}\). These identities hold first for Schwartz inputs and
extend by continuity to the whole domain, with the homogeneous operators
conjugated by the corresponding isometries.

For every \(q\in\mathcal U\),
\begin{equation}\label{eq:joint-invariant}
 J_4(T(q))=J_4(q).
\end{equation}
For \(q\in\Sch\cap\mathcal U\), Section~\ref{sec:dual-unique} identifies
the pair for \(iT(q)\) at \((k,-X)\) with \((\bar u_q,\bar E_k w_q)\).
Phase invariance gives~\eqref{eq:joint-invariant}. Approximate in \(\mathcal U\)
using continuity of both maps in Section~\ref{sec:transform} and \(T(\mathcal U)=\mathcal U\).

\subsection{Divergence near a modulated lump}

For \(q_j\in\mathcal U\) with \(\limsup_j N(q_j)\le4\pi\), we claim that
\begin{equation}\label{eq:concentration}
 J_4(q_j)\to\infty\quad\Longleftrightarrow\quad
 \dist_2(q_j,\mathcal E)\to0 .
\end{equation}
On any subsequence at positive distance from \(\mathcal E\), the limsup
hypothesis and~\eqref{eq:gap} eventually bound \(B(q_j)\), hence \(J_4(q_j)\)
by~\eqref{eq:free-fields}. Conversely, if the distances tend to zero, the
invariances reduce us to \(q_j\to Q\) in \(L^2\). For each \(k\ne0\)
the operator \(1-K_{E_k Q}\) is invertible by
Sections~\ref{sec:dirac}--\ref{sec:inverses}, since \(E_k Q\notin\mathcal B\).
This is a statement at a single frequency, since \(Q\notin\mathcal U\).
By~\eqref{eq:free-fields}, every subsequence has a further subsequence along which
\(G(E_k q_j)\to G(E_k Q)\) in \(L^4_X\) for almost every \(k\). It suffices to
make the fourth powers of the errors summable. Since \(Q\in L^{4/3}\cap L^2\),
simultaneous approximation in both norms identifies the free term almost everywhere
with the usual convolution. At each such nonzero \(k\) the fiber inverses
converge in operator norm by the geometric series. The pairs therefore converge
in the shifted \(L^4_X\) space of~\eqref{eq:system}.

The limiting pair is explicit. With \(F_0=(1+|z|^2)^{-1},\ c_k=2/(i\kappa)\) we have
\begin{equation}\label{eq:singular-fiber}
 w=c_k E_k F_0,\qquad u=1+\bar c_k\bar z F_0 .
\end{equation}
Indeed, \(a(\bar z F_0)=2F_0^2,\ aF_0=-2zF_0^2\) and \(-i\kappa c_k=-2\).
These identities give both differential equations in~\eqref{eq:system} and
hence the integral equations by Section~\ref{sec:estimates}. The deviations
\(u-1,w\) belong to \(L^4_X\) for \(k\ne0\), and
\[
 \|w\|_{4,X}^4=\frac{16}{|k|^4}\int_{\mathbb R^2}F_0^4\,dX
             =\frac{16\pi}{3|k|^4}.
\]
Since this function is not integrable at the origin, Fatou's lemma gives
divergence along the extracted subsequence. The initial subsequence was arbitrary,
proving~\eqref{eq:concentration} without using an inverse at \(k=0\).

Thus the transform preserves approach to \(\mathcal E\) for regular
sequences with \(\limsup_j N(q_j)\le4\pi\), by~\eqref{eq:joint-invariant}
and mass preservation. Under this mass hypothesis the joint norm
detects concentration at a spatial exceptional point, whereas the
spacetime norm detects approach to \(\mathcal A\).

\paragraph{Two separated moduli.}
We consider a sequence with \(\limsup_j N(q_{0j})\le4\pi\) whose initial moduli approach
in \(L^2\) the modulus of a sum of two fixed nonzero \(L^2\) profiles translated apart,
with arbitrary plane-wave phases. By compact approximation the cross term in the squared
modulus tends to zero in \(L^1\). Thus the mass in small balls is uniformly small, yet two
balls of fixed radius whose distance tends to infinity retain positive mass. Approximation
by \(\mathcal A\) would bound the scales from above by the small-ball estimate and from
below by the mass in one such ball. The resulting scaled translates of \(Q\) would
then be tight about a single moving center, a contradiction. Hence the spacetime norms
are uniformly bounded for all sufficiently large \(j\).

\section{Blow-up for radial data}\label{sec:radial}

By Theorem~\ref{thm:factor}, finite-time blow-up in both directions is
equivalent to the existence of modes for parameters \(s\) of both signs.
For real radial data, reflection across the diagonal makes the determinants
below real. The decomposition under central inversion allows us to count
sign changes without doubling the multiplicities.

\subsection{A sign test}

For the sign test we need only a nonzero weight \(W\ge0\) in
\(L^2\) invariant under \(X\mapsto-X\) and \((x,y)\mapsto(y,x)\).
We write \(C=C_W\). Its operator norm is at most a constant
times \(\|\sqrt W\|_4^2\) by Section~\ref{sec:estimates},
and \(C\) depends continuously on \(W\) in \(L^2\) since
\(\|\sqrt W-\sqrt{\widetilde W}\|_4^2\le\|W-\widetilde W\|_2\). For
bounded compactly supported weights, truncation at the singularity leaves a
Hilbert--Schmidt operator, with error controlled by the local \(L^1\) norm
of the kernel. Compactness follows for general weights by approximation.
The adjoint is \(C^*=-\sqrt W\,\bar G\sqrt W\).

For the multiplier \(m=E_k M_s\), the mode equations at \(A m W\)
are equivalent to
\[
 u=A C m v,\qquad v=A C^*\bar m u,\qquad u\ne0 .
\]
The forward implication follows by setting \(u=\sqrt W f,\ v=\sqrt W g\).
Conversely we recover \(f=A G(\sqrt W m v),\ g=-A\bar G(\sqrt W\bar m u)\)
in \(L^4\) without dividing by \(W\). Thus a mode requires
\(A\|C\|\ge1\). The two parity blocks of \(C\) have equal norms,
since conjugation takes \(C\) to \(-C^*\) and \(C\) interchanges
the parities. Hence \(\|C\|=\sigma_1\).

At \(k=0\) we consider the operator on the even subspace given by
\[
 B_s=C M_s C^* M_{-s}.
\]
The conjugate-linear isometric involution
\(\mathcal R u(x,y)=\overline{u(y,x)}\) commutes with \(M_s\)
and conjugates \(C\) to \(iC\), as one sees from the kernel.
It therefore commutes with \(B_s\). Strong continuity of the multipliers
and their adjoints gives norm continuity by finite-rank approximation of
the compact factors, and~\eqref{eq:compact-product} gives
\(\|B_s\|\to0\) as \(|s|\to\infty\).

We claim that if \(A_j<A<A_{j+1}\) with \(j\) odd, then \(1-A^2 B_s\) is
singular for some \(s>0\) and some \(s<0\). We fix \(S>0\) sufficiently large
that \(\|A^2 B_{\pm S}\|<1\). At zero the positive self-adjoint operator \(B_0\)
has exactly \(j\) eigenvalues above \(A^{-2}\), counted with multiplicity.
We compress \(B_s\) to an increasing sequence of finite-dimensional complex
subspaces invariant under \(\mathcal R\), containing this upper spectral
subspace and having dense union. Such a sequence is obtained by adjoining
successively the vectors of a countable dense set and their images under
the involution. The determinants of the compressions of \(1-A^2 B_s\) are
real. They are positive at both endpoints by deformation of the compressed
\(B_{\pm S}\) to zero. At zero they are negative, since the upper spectral
subspace has odd dimension and the norm of \(B_0\) on its orthogonal complement
is strictly less than \(A^{-2}\). The compressions of \(B_s\), extended by
zero, converge in operator norm uniformly on \([-S,S]\) by compactness and
norm continuity. Each determinant thus has a zero on each side of the origin.
On each side we pass to a convergent subsequence of zeros. The limiting
operator is singular since invertibility is open, and the gap at the origin
excludes zero as a limiting parameter. Theorem~\ref{thm:factor} now gives
two finite endpoints. This sign argument requires neither simplicity of the
crossings nor any hypothesis on the other frequencies.

The signs persist for nearby complex data \(h\) in the symmetry
subspace of Theorem~\ref{thm:radial}. Writing \(h=\zeta |h|\)
with \(\zeta=1\) on the zero set, we obtain the mode test at
\(M_s h\) by replacing \(A^2 B_s\) with
\[
 C_{|h|} M_s\zeta\, C_{|h|}^* M_{-s}\bar\zeta .
\]
This operator still preserves parity and commutes with
\(\mathcal R\). Its dependence on \(h\) is continuous in operator
norm, uniformly in \(s\). Indeed, each multiplier \(\zeta\)
or \(\bar\zeta\) is adjacent to \(\sqrt{|h|}\), and we have
\(\|\zeta\sqrt{|h|}-\xi\sqrt{|g|}\|_4^2\le 2\|h-g\|_2\) for
\(g=\xi|g|\) with \(|\xi|=1\). In fact the pointwise fourth power
minus \(4|h-g|^2\) is convex in \(\operatorname{Re}(\zeta\bar\xi)\)
and nonpositive at both endpoints. At \(s=0,\pm S\) the
least singular values of the compressions of \(1-A^2B_s\)
have a common positive lower bound by the spectral gap at
zero and the two endpoint norm bounds. For sufficiently
small perturbations, straight-line interpolation therefore
preserves all three determinant signs. The same compression
argument gives blow-up in both directions.

\subsection{The first amplitude}

We now specialize to radial weights \(W=W(r)\). The angular mode \(e^{i(n+1)\theta}\)
is mapped by \(C\) to the mode \(e^{in\theta}\). The corresponding radial
operator on \(L^2(r\,dr)\) for \(n\ge0\) is
\begin{equation}\label{eq:radial-block}
 C_n f(r)=-\sqrt{W(r)}\int_r^\infty
       (r/t)^n\sqrt{W(t)}f(t)\,dt .
\end{equation}
The formula follows by angular integration of \(1/(z-\zeta)\)
for bounded compactly supported weights and inputs, followed
by approximation. By conjugation, the block for \(-n-1\) is
\(-C_n^*\). Thus the odd-to-even list contains one copy of the
singular values of each \(C_n\), \(n\ge0\), since the output
indices \(n,-n-1\) have opposite parity.

The largest singular value of \(C_0\) is simple. Indeed, the
kernel of \(C_0 C_0^*\) is strictly positive for almost every
pair of radii in \(\{W>0\}\). The inner integral runs from
\(\max(r,t)\) to infinity with weight \(W(\rho)/\rho\), and almost
every radius in this set has a positive tail. Taking absolute
values in the maximal Rayleigh quotient forces constant phase.
After a phase change the eigenfunction is strictly positive
there, so two such eigenfunctions cannot be orthogonal. For
\(n>0\) we evaluate~\eqref{eq:radial-block} on a maximizing unit
vector. For a nonzero block, taking absolute values and omitting
the factor \((r/t)^n\) strictly increases the bound wherever
the original output is nonzero. Hence \(\|C_n\|<\|C_0\|\), and
compactness gives \(\sigma_1>\sigma_2\).

At \(A=A_1\) the top eigenvalue gives a mode for \(k=s=0\).
For any other possible mode, equality in
\[
 \|u\|_2=A^2\|C m C^*\bar m u\|_2
       \le A^2\|C\|\,\|C^*\bar m u\|_2\le\|u\|_2
\]
places both \(u\) and \(\bar m u\) in the top left singular subspace
of \(C\). Only the angular indices \(0,-1\) occur in this subspace. On
a circle of positive radius where \(u\) is nonzero in angular \(L^2\)
and both expansions hold, \(\bar m\) must therefore be a quotient of
Laurent polynomials in \(e^{i\theta}\). For \((s,k)\ne(0,0)\), however,
it is the exponential of a Laurent polynomial with a pole at zero,
since the first and second harmonics cannot cancel. After clearing
denominators the identity theorem would contradict the essential
singularity at zero. Thus \(\Sigma(A_1 W)=\{0\}\), and the threshold
assertions follow from Theorem~\ref{thm:factor}.

\subsection{Three applications}

\paragraph{Gaussians.}
For \(W=e^{-r^2}\) the change of variables \(x=r^2\) induces the
unitary map \(f(r)\mapsto f(\sqrt x)/\sqrt2\) into \(L^2(dx)\). In
these coordinates the kernel of \(-C_n\) is
\[
 \tfrac12 e^{-(x+y)/2} x^{n/2} y^{-(n+1)/2}\mathbf 1_{x<y}.
\]
For \(n=0\) the squared Hilbert--Schmidt norm is \((\log 2)/4\).
Testing \(C_0^*\) on \(f(x)=e^{-5x/2}\) gives
\[
 \frac{\|C_0^*f\|_2^2}{\|f\|_2^2}
 =\frac5{36}\int_0^\infty e^{-y}(1-e^{-3y})^2\frac{dy}{y}
 =\frac5{36}\log(16/7)>\frac9{80}.
\]
Both integrals can be evaluated by writing differences of
exponentials divided by \(y\) as integrals over the rate
parameter. Here \(\log(16/7)>2(9/23+(9/23)^3/3)>81/100\),
and \(\log 2<7/10\) by the cubic Taylor lower bound for the
exponential. Thus the remaining squared singular values of
\(C_0\) have sum less than \(7/40-9/80=1/16\).

For \(n\ge1\), kernel domination reduces the estimate to a bound on \(C_1 C_1^*\).
With the weight \(p(x)=x^{-1/2}e^{-x/2}\) we obtain
\[
 \frac{C_1 C_1^*p(x)}{p(x)}
 =\frac{x}{4}\int_x^\infty e^{-t}(1-e^{-t})\,\frac{dt}{t^2}
 =\frac{x}{4}\int_1^2 E(bx)\,db,\qquad
 E(y)=\int_y^\infty e^{-t}\,\frac{dt}{t}.
\]
We claim that \(yE(y)<1/3\). Since both endpoint limits are zero, the maximum
occurs at an interior point, where \(E(y)=e^{-y}\). Thus
\[
 1=\int_0^\infty \frac{e^{-v}}{y+v}\,dv
 \le\int_0^1\frac{dv}{y+v}=\log(1+1/y).
\]
The inequality follows by moving the mass of a probability density
bounded by one to the leftmost unit interval. Hence \(y\le1/(e-1)<3/5\)
and, by the cubic bound again, \(ye^{-y}\le(3/5)e^{-3/5}<1/3\). The
weighted ratio is therefore at most \((\log 2)/12<1/16\). Since the kernel
is symmetric and nonnegative, the same bound holds for its operator
norm by Cauchy--Schwarz with weights \(p(x)/p(y)\) and \(p(y)/p(x)\),
initially on functions supported away from zero and infinity. In
particular, \(A_1<3\) and \(A_2>4\) as claimed.

\paragraph{Multiples of the lump.}
For \(W=Q\) we use the change of variables \(x=r^2/(1+r^2)\) and
the unitary map \(f(r)\mapsto f(\sqrt{x/(1-x)})/(\sqrt2(1-x))\) into
\(L^2(0,1)\). The kernel of \(-C_n\) becomes
\[
 x^{n/2}(1-x)^{-(n+1)/2}
 y^{-(n+1)/2}(1-y)^{n/2}\mathbf 1_{x<y}.
\]
On the space of \(x^{n/2}(1-x)^{(n+1)/2}\) times polynomials of degree
at most \(l\), the operator \(-C_n^*\) interchanges the two exponents
and preserves the degree bound. It multiplies the leading coefficient in
degree \(l\) by \(1/(n+l+1)\). Indeed, the polynomial \(p\) is mapped to
\(y^{-n-1}\int_0^y x^n p(x)\,dx\). The action of \(-C_n\) on the resulting
space is given by the reflected formula, with the same leading factor.
The nested polynomial spaces with the original weight have dense union by
polynomial approximation and positivity of the weight in the interior. By
self-adjointness, the successive orthogonal differences are eigenspaces
of \(C_n C_n^*\) with eigenvalues \(1/(n+l+1)^2\), \(l\ge0\), each of
multiplicity one. Thus \(1/j\) occurs \(j\) times in the odd-to-even list of
singular values. For \(n<A<n+1\) with \(n\ge1\) the count is \(n(n+1)/2\),
which is odd precisely in the stated residue classes.

\paragraph{Prescribing the mass.}
The mass at the first amplitude is
\[
 m_1(W)=\|W\|_2^2/\|C_W\|^2 .
\]
This functional is continuous on the nonzero nonnegative radial cone.
Its lower bound \(4\pi\) follows from Proposition~\ref{prop:dirac}, and
it takes the value \(4\pi\) at \(Q\). To see that it is unbounded even
on smooth compactly supported profiles, we choose \(0\le W\le1/r\) equal
to \(1/r\) on \([1,R]\), with smooth cutoffs to zero near the origin
and at infinity. The numerator is then at least \(2\pi\log R\), whereas
\(\|C_0\|\le2\). Indeed, the unitary map \(f\mapsto e^x f(e^x)\) takes
us to logarithmic coordinates. The kernel in~\eqref{eq:radial-block}
for \(n=0\) is bounded in modulus by \(e^{(x-y)/2}\mathbf 1_{x<y}\),
whose convolution norm is at most two.

Given \(m>4\pi\), we start with a nonnegative smooth compactly
supported radial approximation to \(Q\) for which \(m_1<m\). We join
it by a line segment to a profile as above with \(m_1>m\). At the
first point where \(m_1=m\), the datum \(A_1 W\) yields a global
solution scattering at neither end. There \(\sigma_2<\sigma_1\),
so by continuity of the singular values, just before contact
the amplitude \(A=\sqrt m/\|W\|_2\) lies in \((A_1,A_2)\).
This proves the last assertion of Theorem~\ref{thm:radial}. By
Theorem~\ref{thm:generic}, both types of data are limits of global
scatterers on the same mass sphere.\hfill\(\square\)

\appendix
\section{Stationary profiles, separated modes and the cubic symbol}\label{sec:appendix}

The calculations below give independent checks on the signs and
clarify the role of the mass restriction.

\subsection{A tilted stationary profile}

After removing a constant phase and a translation, we consider an arbitrary positive definite
matrix \(H=\left(\begin{smallmatrix}a&b\\ b&c\end{smallmatrix}\right)\) and the profile
\(q=A/F\), where \(F=1+X^t H X,\ A>0\). A linear change of variables gives the mass \(\pi
A^2/\sqrt{\det H}\). Stationarity requires
\[
 \mathcal D:=\Delta(Dq/(2q))+D(q^2)=0 .
\]
At the origin
\[
 \mathcal D(0)=(a-c)\big[10(a+c)-4A^2\big].
\]
Indeed, \(Dq/(2q)=-(a-c)/F+4X^t HLH X/F^2\), and the coefficient above follows
from the trace identity \(\operatorname{tr}(LH^2)=(a-c)(a+c)\). For mass at most
\(4\pi\) we have \(A^2\le4\sqrt{\det H}\le2(a+c)\), which forces \(a=c\). In
this case \(HLH=(\det H)L\), and the product rule gives
\[
 F^4\mathcal D=24\det H\, d(X)
     \big[A^2+4(X^tH^2X-a F)\big].
\]
The constant term in the bracket gives \(A^2=4a\), so the mass bound forces
\(b=0\). Thus the only stationary profiles in this family are scaled lumps at
equality. In particular, the choice \(a=c=5,b=3,A=4\) gives exactly the critical
mass but fails the polynomial test for stationarity.

For this ansatz we can dispense with the mass restriction. With \(F_2=X^t H X\),
the leading term of \(Dq/(2q)\) at infinity is
\[
 W(X)=\frac{4X^t HLH X-(a-c)F_2}{F_2^2}.
\]
Stationarity forces this term to be harmonic away from the origin.
Indeed, the second derivatives of the remainder are \(O(|X|^{-6})\)
by expansion in \(1/F_2\), and \(D(q^2)\) has the same decay,
whereas \(\Delta W\) is homogeneous of degree \(-4\). In the plane
a harmonic function homogeneous of degree \(-2\) has the form
\(P_2(X)/|X|^4\) for a quadratic polynomial \(P_2\), since its angular
factor satisfies \(u''+4u=0\). Unless \(H\) is scalar, \(F_2\) and
\(|X|^2\) are coprime over \(\mathbb R\). Clearing denominators then
forces the quadratic numerator of \(W\) to vanish. This would give
\(4LH=(a-c)\mathrm{Id}\), which is impossible for positive definite \(H\).
In the scalar case we recover \(A^2=4a\) as above.

\subsection{Two separated spinors}

In~\eqref{eq:modes} with \(q=c e^{i\varphi}Q\) the residual norm of \(P_A\) is
\[
 |1-ce^{i\varphi}|\ \|Q P_A\|_{4/3}
 =2\sqrt{\pi}\,|1-ce^{i\varphi}|.
\]
This follows by integrating \((1+|z|^2)^{-2}\). For amplitudes \(c_1,c_2>0\) with
\(c_1^2+c_2^2=1\), we consider two such potential profiles and multiply the corresponding
translated modes by nonnegative weights \(s_j\) with \(s_1^4+s_2^4=1\). As the separation
tends to infinity, the cross products vanish in \(L^{4/3}\) by compact approximation
and H\"older's inequality. By the same approximation the fourth powers of the spinor
norms and the \(4/3\) powers of the residual norms decouple. At each separation
we may rescale the potential to mass \(4\pi\) and normalize the spinor, since both
factors tend to one. The limiting residual is at least
\[
 2\sqrt\pi\,(1-\max_j c_j)
       \|(s_1,s_2)\|_{\ell^{4/3}}\ge 2\sqrt\pi\,(1-\max_j c_j)>0 .
\]
Constant phases of the modes can be absorbed into \(\varphi\). Section~\ref{sec:inverses}
rules out vanishing residuals for arbitrary normalized spinors under such a splitting, and
Section~\ref{sec:compact} gives the corresponding dynamical criterion.

\subsection{The cubic Fourier multiplier}

For small Schwartz inputs the cubic term of~\eqref{eq:transform}
is \((2\pi)^{-1}\int \bar G(F)\bar F\,G(F)\). At output frequency
\(k=\xi_1-\xi_2+\xi_3\) we write \(u=\xi_1-\xi_2,\ v=\xi_3-\xi_2\). When
both differences are nonzero, the shifted frequencies in the two Cauchy
factors are \(-v,-u\). Up to the common Fourier product normalization,
symmetrization in \(\xi_1,\xi_3\) gives the multiplier
\[
 m_3=-\tfrac12\big((\bar v u)^{-1}+(\bar u v)^{-1}\big)
       =-\frac{u\cdot v}{|u|^2|v|^2}
\]
where the first expression uses complex coordinates. For
\(\Omega=d(k)-d(\xi_1)+d(\xi_2)-d(\xi_3)=2u^t L v\),
\[
 \Omega m_3+d(u)/|u|^2+d(v)/|v|^2=0 .
\]
This is the cubic part of~\eqref{eq:generator}, with the factor two
in~\eqref{eq:ds} and cancellation on the resonant set \(\Omega=0\).
Clearing the frequency denominators gives
\[
 2(u^tLv)(u\cdot v)=d(u)|v|^2+d(v)|u|^2 .
\]
The calculation involves no division by \(\Omega\). Section~\ref{sec:generator}
proves the full generator identity independently.

\section{The semiclassical Gaussian at \texorpdfstring{\(\epsilon=1/10\)}{epsilon = 1/10}}\label{sec:gaussian}

For the Gaussian \(W=e^{-r^2}\) we consider one more amplitude, \(A=10\).
An exact finite sign calculation proves finite-time blow-up in both
directions. This is the initial value problem in~\cite[Section~4.4]{KS}
on the plane. Indeed, \(\psi(t,X)=\epsilon q(\epsilon t,X)\) solves
their equation (19) when \(q\) solves~\eqref{eq:ds}, and \(\psi(0)=W\).
The argument gives no estimate of the blow-up time. The preceding
theorems are independent of this calculation.

\paragraph{Counting modulo two.}
The logarithmic change of variables in Section~\ref{sec:radial}
gives
\[
 \|C_n\|\le \frac{\sup_r rW(r)}{n+1/2}
          =\frac{1}{(n+1/2)\sqrt{2e}} .
\]
The transformed kernel is bounded by
\((\sup rW)e^{(n+1/2)(x-y)}\mathbf 1_{x<y}\),
whence \(10\|C_n\|<1\) for \(n\ge4\).

For each block \(n\ge0\) and variable amplitude \(A>0\) we consider
the spinor \(f=r^n U e^{in\theta}\), \(g=-r^n H e^{i(n+1)\theta}\).
The regular solution is determined by
\[
 U'=-A W H,\qquad H'=A W U-(2n+1)H/r,\qquad
 U(0)=1,\quad H(0)=0 .
\]
We integrate from zero with the integrating factor \(r^{2n+1}\)
in the second equation. Volterra iteration gives uniqueness and
entire dependence on \(r,A\). Indeed, along each radius the factor
\((t/r)^{2n+1}\) in the integral for \(H\) is bounded by one, so the
iterated integrals satisfy a factorial bound. In particular, \(U\)
is even and \(H\) odd. On the positive real ray the Euclidean norm is
nonincreasing, and the limit \(U(\infty)\) exists.

The positive zeros in \(A\) of \(U(\infty)\) are precisely the
reciprocal singular values of \(C_n\), and each zero is simple.
Indeed, at \(k=s=0\) the weighted mode equations identify the
singular spaces with the indicated angular solutions in \(L^4\). Such
solutions are smooth near the origin by local elliptic regularity
for \(a,b\) with smooth coefficients, or by iteration of the cutoff
derivative estimate of Section~\ref{sec:estimates}. Taylor expansion
and the angular indices give orders of vanishing at least \(n,n+1\),
respectively. The integral equations then show that the regular
solution spans this local solution space. At infinity, integration
gives \(H=O(r^{-2n-1})\). If \(U(\infty)=0\), the equation for \(U\)
gives exponential decay and hence an \(L^4\) pair. The converse
follows from the first component. To prove simplicity we denote
\(A\)-derivatives by dots. The same norm estimate with forcing bounds
these derivatives on the ray by \(\int_0^\infty W\,dr\), so we may
differentiate the limit. At a zero, integration of
\[
 \big[r^{2n+1}(U\dot H-H\dot U)\big]'
     = r^{2n+1} W(U^2+H^2)
\]
gives a strictly positive limit for the bracket. Since \(r^{2n+1}H\) has
a finite limit, we have \(\dot U(\infty)\ne0\). Finally, \(U(\infty)=1\)
at \(A=0\), so the sign of the limiting value determines the parity
of the number of crossings in this block.

\paragraph{Four rational calculations.}
At \(A=10\) we set \(x=r^2\), \(y=x/(2+x)\), \(V=H/r\) and \(E=e^{-x}\). In terms of
\(U,V,E\) viewed as functions of \(y\), the equations become
\[
 (1-y)^2 U_y=-10 E V,\qquad
 y(1-y)V_y+(n+1)V=5 E U,\qquad
 (1-y)^2 E_y=-2 E .
\]
Subscripts now denote Taylor coefficients. Starting with \(U_0=E_0=1\) and taking coefficients of
negative index to be zero, we obtain in order for \(0\le j\le360\)
\[
\begin{aligned}
 (n+j+1)V_j&=(j-1)V_{j-1}+5[EU]_j,\\
 (j+1)U_{j+1}&=2jU_j-(j-1)U_{j-1}-10[EV]_j,\\
 (j+1)E_{j+1}&=(2j-2)E_j-(j-1)E_{j-1}.
\end{aligned}
\]
Here \([ab]_j=\sum_{k=0}^j a_k b_{j-k}\). For \(P(a)=\sum_{j=0}^{360}a_j(5/7)^j\)
the recurrence gives the integers
\[
\begin{array}{c|rrrr}
 n&0&1&2&3\\ \hline
 \lfloor 10^4 P(U)\rfloor &-98&294&-98&-15\\
 \lfloor 10^4 P(V)\rfloor &611&21&-10&-1
\end{array}
\]
The accompanying program evaluates both rows in integer
arithmetic by storing \(j!E_j,\ j!(n+j)!U_j,\ j!(n+j+1)!V_j\)
in the recurrence.

To bound the error, we note that on \(|y|=9/10\) we have \(18/19\le|x|\le18\)
and \(\operatorname{Re} x\ge-18/19\). If \(\operatorname{Re} x<0\),
then \(|x|^2\le324/19\) by \(|x|=(9/10)|2+x|\). The Volterra estimate
along the complex radius to \(r\) gives
\[
 \max(|U|,|H|)\le
 \exp\big(10\sqrt{|x|}\exp(\max(0,-\operatorname{Re}x))\big)<e^{60}.
\]
Thus \(U,V\) are analytic in the disk and bounded there
by \(2e^{60}\). At \(y=5/7\) the ratio of radii is
less than \(4/5\), so Cauchy's estimate bounds both
remainders by \(10\cdot3^{60}(4/5)^{360}<10^{-5}\).
The table and these bounds imply
\(\|(U,H)(\sqrt5)\|<20|U(\sqrt5)|\). Finally, by
monotonicity of the Euclidean norm,
\[
 |U(\infty)-U(\sqrt5)|
 \le \|(U,H)(\sqrt5)\|\,10\int_{\sqrt5}^\infty e^{-r^2}\,dr
 \le \|(U,H)(\sqrt5)\|\sqrt5 e^{-5}<|U(\sqrt5)|.
\]
The four signs \(-,+,-,-\) have negative product. The total count
in the odd-to-even block is therefore odd, and no crossing occurs
at \(A=10\). Theorem~\ref{thm:radial} applies.

\section{Normalization and finite checks}\label{sec:checks}

We record the conversion between two conventions for the
Dirac system to clarify the normalization of the atomic
mass. For \(\zeta\in\mathbb C\) we write
\[
 \xi=(2\operatorname{Re}\zeta,-2\operatorname{Im}\zeta),\qquad
 E_\xi(X)=e^{-i(\zeta z+\bar\zeta\bar z)},\qquad
 d(\xi)=2(\zeta^2+\bar\zeta^2).
\]
For \(p=h/2\), the equations with derivatives
\(\bar\partial=a/2,\ \partial=b/2\) and coefficient \(E_\xi p\)
coincide with the original system. The corresponding Cauchy operators
are \(2G,2\bar G\), so both factors defining \(B_F\) are unchanged.
With \(u\) the normalized component in~\eqref{eq:system}, we obtain a
conjugate-linear leading Fourier term by setting
\[
 r(\zeta)=\frac{i}{\pi}\int e^{i(\zeta z+\bar\zeta\bar z)}
                  \bar p(X)u(X,\xi)\,dX
         =i\,\overline{T(h)(\xi)} .
\]
Under this change of variables \(d\xi=4\,dA(\zeta)\) for positive
area measure, and \(\Delta_\zeta=4\Delta_\xi\) on pullbacks.
In the \(p\) variable a lump has mass \(\pi\) and the equation
has cubic coefficient \(8\). Thus a polynomial pair satisfying
\(\Delta\log P=4|M/P|^2\) in these units gives the physical
profile \(2M/P\) in~\eqref{eq:profile-curv}. For example, when
\(P=1+|z|^{2l}\) and \(M=l z^{l-1}\) we have
\[
 P\Delta P-|\nabla P|^2=4l^2|z|^{2l-2},\qquad
 \int_{|z|\le R}|2M/P|^2\,dX=\frac{4\pi l R^{2l}}{1+R^{2l}} .
\]
This verifies the flux normalization without assuming that the
dynamics realize this particular polynomial.

The accompanying \texttt{verify.py} differentiates the stationary,
moving and conformally transformed fields, tests both Dirac rows
and evaluates moment integrals. In the finite matrix test of
the mixed logarithmic derivative, the use of two disjoint grids
preserves the Cauchy commutator exactly. The two factors in this
test are independent. The program also checks the first minor,
polynomial centering, the change of variables above and the rational
recurrence in Appendix~\ref{sec:gaussian}. These finite algebraic
checks cannot establish compactness, analytic continuation,
transversality or convergence of the profiles.

\section*{Author contributions and use of AI}
\phantomsection
\addcontentsline{toc}{section}{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}